\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[protrusion=false,expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[a4paper,hmargin=25mm,top=25mm,bottom=25mm,headheight=16pt]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\usepackage{fvextra}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{breaklines=true,breakanywhere=true,fontsize=\footnotesize,frame=leftline,framesep=6pt,xleftmargin=9pt,rulecolor=\color{Maroon!55},baselinestretch=1.06}
\usepackage{microtype}
\AtBeginDocument{\urlstyle{tt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={OHSS-17: A Lean-Verified Framework for Structural Obstructions in Collatz Dynamics, Millennium Problem Models, and Relativistic–Quantum Relations},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\usepackage{fancyhdr,needspace,tikz}

\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\ifPDFTeX
  \DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
  \DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
  \DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
  \DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
  \DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
  \DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
  \DeclareUnicodeCharacter{2083}{\ensuremath{_3}}
  \DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
  \DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
  \DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
  \DeclareUnicodeCharacter{2190}{\ensuremath{\leftarrow}}
  \DeclareUnicodeCharacter{2191}{\ensuremath{\uparrow}}
  \DeclareUnicodeCharacter{2192}{\ensuremath{\rightarrow}}
  \DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
  \DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
  \DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
  \DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
  \DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
  \DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
  \DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
  \DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
  \DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
  \DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
  \DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
  \DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
  \DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
  \DeclareUnicodeCharacter{22EF}{\ensuremath{\cdots}}
  \DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
  \DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
  \DeclareUnicodeCharacter{03A0}{\ensuremath{\Pi}}
  \DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
  \DeclareUnicodeCharacter{03C6}{\ensuremath{\varphi}}
  \DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
  \DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
  \DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
  \DeclareUnicodeCharacter{2102}{\ensuremath{\mathbb{C}}}
  \DeclareUnicodeCharacter{211A}{\ensuremath{\mathbb{Q}}}
  \DeclareUnicodeCharacter{2212}{\ensuremath{-}}
  \DeclareUnicodeCharacter{2295}{\ensuremath{\oplus}}
\fi

\definecolor{Maroon}{HTML}{11635F}
\definecolor{Blue}{HTML}{195675}
\hypersetup{pdftitle={OHSS-17: A Lean-Verified Framework for Structural Obstructions in Collatz Dynamics, Millennium Problem Models, and Relativistic–Quantum Relations}}
\title{OHSS-17: A Lean-Verified Framework for Structural Obstructions in Collatz Dynamics, Millennium Problem Models, and Relativistic–Quantum Relations}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\author{Maged Soltan}
\date{Research manuscript accompanying Lean V2.3 --- 21 December 2026}

\makeatletter
\patchcmd{\l@section}{1.5em}{2.3em}{}{}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.7em}}
\makeatother
\usepackage{titlesec}
\definecolor{ink}{HTML}{152D44}
\titleformat{\section}{\Large\bfseries\raggedright\color{ink}}{\textcolor{Maroon}{\thesection}}{.75em}{}
\titleformat{\subsection}{\large\bfseries\raggedright\color{ink}}{\textcolor{Maroon}{\thesubsection}}{.7em}{}
\titlespacing*{\section}{0pt}{20pt}{8pt}
\titlespacing*{\subsection}{0pt}{14pt}{4pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\large\sffamily OHSS-17 / Lean V2.3\par}
\vspace{8mm}
{\LARGE\bfseries OHSS-17: A Lean-Verified Framework for Structural Obstructions in Collatz Dynamics, Millennium Problem Models, and Relativistic–Quantum Relations\par}
\vspace{5mm}
{\small 21 December 2026\par}
\medskip
{\small Lean v2.3 archive on Zenodo: \url{https://doi.org/10.5281/zenodo.25489560}\par}
\end{center}
\vspace{6mm}
{\sffamily\bfseries\color{Maroon} ABSTRACT}\par\begingroup\normalsize
A twelve-tick clock returns to its initial position while an integer register changes from $(1,1)$ to $(34,55)$. We use this example to distinguish recovery of a history from prediction of a future choice. We derive a right triangle from a split square, an integral isometry from the arm product and exact formulas for recovering an isolated hidden write.

The central distinction is between a periodic observation and the state it observes. On the arm carrier the entire square is scalar and has Lorentzian signature. On the oscillatory rim the same arm action enters a Hermitian matrix. A chart map connects their quadratic identities. We give the domains of these constructions and examples where a reading loses information.

The study draws on 496 Lean modules. Finite Collatz bounds and restricted models inspired by the Millennium problems are stated with their quantifiers. No general convergence proof, solution of an open Millennium problem or empirical physical identification is claimed.
\endgroup\vspace{5mm}
\begin{center}\small Maged Soltan \quad---\quad Independent Mathematical Study Prepared for Peer Review\end{center}\clearpage

{
\hypersetup{linkcolor=}
\setcounter{tocdepth}{2}
\tableofcontents
}
\clearpage
\section{What returns after twelve ticks?}\label{research-aim}
Start at zero on a dial with twelve sites. At each tick move the hand forward by one position. Beside the dial keep two positive integers, initially $(1,1)$, and a flag, initially closed. Let $M$ add the right entry to the left, $A$ open the flag and $B$ add the left entry to the right and close the flag. Only $M$ and $A$ are available when closed. Only $B$ is available when open.

Read $MAB$ from left to right. One block takes three ticks and sends $(p,q)$ to $(p+q,p+2q)$. Stop only at block boundaries.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Ticks & Dial & Left & Right & Flag\\\midrule
0&0&1&1&closed\\
3&3&2&3&closed\\
6&6&5&8&closed\\
9&9&13&21&closed\\
12&0&34&55&closed\\\bottomrule
\end{tabular}
\end{center}
The dial alone cannot distinguish the first and last lines. Could the record determine every instruction even if we had never been told which block was used? Section~\ref{decode} gives an inverse algorithm for every legal finite word. Section~\ref{vault} asks the corresponding question when a change is hidden inside a linear measurement.

The second theme is multiplication. We follow a square from a two-coordinate plane to a four-dimensional quadratic form, then build a map into that form from a moving rim. The distinction between a rule, a consequence and an interpretation is important. The clock shift is prescribed. The return of its twelfth power follows. The number of seconds per tick remains unspecified.

\textbf{Reading the evidence.} In the explanations, a coloured identifier leads to a listing or the source locator. A file name marks a group of results. The formal appendix contains selected proofs and signatures. The complete project is distributed as \nolinkurl{OHSS17_Lean_V2.3_EN.zip}. Ordinary calculations extending a theorem are identified in context. No physical identification is assumed.

\par\Needspace{12\baselineskip}\section{Algebraic foundation and
domains}\label{algebraic-foundation-and-domains}

Write $h=e_{16}$ throughout. The multiplicative identity $e_0$ is distinct from the zero vector. The coefficient space has basis \(e_0,\ldots,e_{16}\). Its closure plane
is \(C=\operatorname{span}(e_0,e_{16})\), its arm space is
\(F=\operatorname{span}(e_1,e_2,e_3)\), and its rim space is
\(R=\operatorname{span}(e_4,\ldots,e_{15})\). The partial structure
distinguishes the carriers \(C\), \(C\oplus F\) and \(C\oplus R\).

The relation \(e_{16}^2=e_0\) does not identify the two basis vectors.
Nonassociativity prevents inferring the corresponding identity for
repeated left actions. An arm--rim product is forbidden. An unresolved
entry and a defined zero are distinct outcomes.

On the closure plane the product of coefficient pairs is
\((a,b)(c,d)=(ac+bd,ad+bc)\). The complex structure used in the quantum
discussion belongs to the oscillatory rim chart. For rim indices, cyclic
distances five and six are forbidden. For equal indices the product is $-e_0$. For distinct allowed indices the result is on $e_0$ when the sum modulo four is zero or one, and on $h$ otherwise. Its sign is negative precisely when the directed offset exceeds six and the cyclic distance is odd. These are the cases of \nolinkurl{Partial.rimEntry}.

There are $33$ unit cells, $16$ more ordered products among the arms and $h$, and $12(1+8)=108$ prescribed rim products. The excluded arm--rim rectangles contain $72$ cells. Excluded rim pairs contribute $12(2+1)=36$ more. The $24$ ordered products involving $h$ and a rim basis element complete the count of $17^2$ in the partial specification.
\[
 289=\underbrace{157}_{\rm defined}+\underbrace{108}_{\rm forbidden}
     +\underbrace{24}_{\rm open}.
\]
A proposed extension may assign operators to the open positions under extra constraints. Nothing in the calculations below silently replaces these positions with a global multiplication table.
The arguments below translate selected Lean results into ordinary notation. Examples, motivation and interpretations explain those results. The appendix gives selected statements and proof bodies. A file name in a proof note points to a group of definitions or lemmas. No assertion of independent formalization is made for every intermediate explanatory sentence.

\section{How the twelve-position discrete clock works}\label{clock-mechanism}

A frequent source of difficulty when reading OHSS-17 for the first time is that four distinct mathematical objects share the modulus $12$, yet \emph{only one of them rotates} during a clock tick. Separating these four objects into typed carriers (\nolinkurl{GridSlot}, \nolinkurl{RimIndex}, \nolinkurl{TickCount}, and \nolinkurl{NumberLap} in \nolinkurl{GridFrame22.lean}) resolves every apparent paradox of orientation, lap counting, and phase.

\subsection{The four independent layers of the clock}

\begin{enumerate}
\item \textbf{Three fixed reference arms ($F = \operatorname{span}\{e_1,e_2,e_3\}$).} Three stationary rays radiate from the origin at counterclockwise (CCW) polar angles $0^\circ$ (arm $e_1$), $120^\circ$ (arm $e_2$), and $240^\circ$ (arm $e_3$). The arms never rotate; they act as stationary observation pointers.
\item \textbf{Stationary number grid (\nolinkurl{GridSlot} $p \in \{0,\dots,11\}$ and \nolinkurl{NumberLap} $j \in \mathbb{N}$).} Twelve fixed angular slots are placed around the circle at angles $\theta_p = 30^\circ p$ CCW, starting with $p=0$ directly in front of arm $e_1$ at $0^\circ$. Every integer $n \ge 4$ is assigned permanently to a single slot and lap by
\[
 N_{\rm grid}(p,j) = 12j + 4 + p, \qquad
 p = \rho_{12}(n) = (n+8)\bmod 12, \qquad
 j = \left\lfloor \frac{n-4}{12} \right\rfloor.
\]
The small integers $1,2,3$ occupy the three arms (\nolinkurl{Site.arm 0}, \nolinkurl{1}, \nolinkurl{2}), while $0$ has no site (\nolinkurl{locate 0 = none}). Crucially, \emph{numbers never rotate}: $4$ remains forever at slot $p=0$ (lap $0$), $16$ remains at $p=0$ (lap $1$), and $28$ remains at $p=0$ (lap $2$).
\item \textbf{Rotating rim basis ring (\nolinkurl{RimIndex} $r \in \{0,\dots,11\}$ representing $e_{4+r}$).} The twelve rim basis vectors $e_4, e_5, \dots, e_{15}$ sit on a concentric transparent dial that rotates \textbf{counterclockwise by $30^\circ$ on every positive tick}.
\item \textbf{Elapsed tick counter (\nolinkurl{TickCount} $t \in \mathbb{N}$).} Counts algebraic clock steps. It is independent of the numeric lap $j$ of an integer sitting on the stationary grid.
\end{enumerate}

\subsection{Two inverse maps and why apparent motion along an arm looks reversed}

At tick $t=0$, each rotating basis label $e_{4+r}$ sits directly on top of the matching stationary slot $p=r$ (so $e_4$ faces arm $e_1$ at $0^\circ$, $e_8$ faces $e_2$ at $120^\circ$, and $e_{12}$ faces $e_3$ at $240^\circ$). After $t$ positive CCW ticks, two mutually inverse maps connect slots and labels:
\begin{align*}
 \mathrm{posAt}(r, t) &= (r + t)\bmod 12 &&\text{(which stationary slot holds label $e_{4+r}$ at tick $t$)},\\
 \mathrm{algAt}(p, t) &= (p + 12 - (t\bmod 12))\bmod 12 &&\text{(which label faces stationary slot $p$ at tick $t$)}.
\end{align*}
Because the label ring moves CCW ($+1$ slot per tick), $e_4$ moves from $0^\circ$ to $30^\circ$ at $t=1$, and the label that slides into the stationary $0^\circ$ window in front of arm $e_1$ is $e_{15}$ ($r=11$). Thus, an observer sitting on fixed arm $e_1$ sees the labels pass in backward cyclic order $e_4 \to e_{15} \to e_{14} \to e_{13} \to \dots$, even though the ring itself rotates forward (CCW). Figure~\ref{fig:clock-mechanism} displays this two-ring mechanism at $t=0$ and $t=1$.

\begin{figure}[!htp]
\centering
\resizebox{0.96\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[xshift=0cm]
    \node[font=\sffamily\bfseries, color=Maroon] at (0, 3.65) {Tick $t = 0$ (Aligned Reference)};
    \draw[thick] (0,0) circle (2.25cm);
    \draw[thin, dashed, gray!70] (0,0) circle (2.82cm);
    \fill[black] (0,0) circle (2.2pt);
    \draw[->, very thick, black] (0,0) -- (0:1.72cm) node[pos=0.55, above=1pt, font=\scriptsize\bfseries] {$e_1\,(0^\circ)$};
    \draw[->, thick, black] (0,0) -- (120:1.72cm) node[pos=0.58, left=1pt, font=\scriptsize] {$e_2$};
    \draw[->, thick, black] (0,0) -- (240:1.72cm) node[pos=0.58, right=1pt, font=\scriptsize] {$e_3$};
    \foreach \p in {0,...,11} {
      \pgfmathsetmacro{\ang}{30*\p}
      \pgfmathtruncatemacro{\num}{4+\p}
      \fill[black] (\ang:2.25cm) circle (1.8pt);
      \node[font=\scriptsize\bfseries, color=black] at (\ang:1.96cm) {$e_{\num}$};
      \node[font=\scriptsize, color=gray!65!black] at (\ang:3.06cm) {$[\num]$};
    }
    \draw[very thick, Maroon] (0:2.25cm) circle (4.5pt);
    \node[font=\scriptsize, align=center] at (0, -3.55) {Arm $e_1$ faces label \textbf{$e_4$} at slot $p{=}0$\\Stationary number \textbf{$[4]$} sits at $p{=}0$};
  \end{scope}

  \draw[->, very thick, Maroon] (3.55, 0) -- (5.05, 0) node[midway, above=3pt, font=\footnotesize\bfseries, align=center] {1 CCW tick\\($+30^\circ$)};

  \begin{scope}[xshift=8.6cm]
    \node[font=\sffamily\bfseries, color=Maroon] at (0, 3.65) {Tick $t = 1$ (Ring Rotated $+30^\circ$ CCW)};
    \draw[thick] (0,0) circle (2.25cm);
    \draw[thin, dashed, gray!70] (0,0) circle (2.82cm);
    \fill[black] (0,0) circle (2.2pt);
    \draw[->, very thick, black] (0,0) -- (0:1.72cm) node[pos=0.55, above=1pt, font=\scriptsize\bfseries] {$e_1\,(0^\circ)$};
    \draw[->, thick, black] (0,0) -- (120:1.72cm) node[pos=0.58, left=1pt, font=\scriptsize] {$e_2$};
    \draw[->, thick, black] (0,0) -- (240:1.72cm) node[pos=0.58, right=1pt, font=\scriptsize] {$e_3$};
    \draw[->, thick, Maroon] (-42:1.45cm) arc (-42:-8:1.45cm);
    \node[font=\scriptsize\bfseries, color=Maroon] at (-25:1.15cm) {$U$};
    \foreach \p in {0,...,11} {
      \pgfmathsetmacro{\ang}{30*\p}
      \pgfmathtruncatemacro{\num}{4+\p}
      \pgfmathtruncatemacro{\lbl}{4+mod(\p+11,12)}
      \fill[black] (\ang:2.25cm) circle (1.8pt);
      \node[font=\scriptsize\bfseries, color=black] at (\ang:1.96cm) {$e_{\lbl}$};
      \node[font=\scriptsize, color=gray!65!black] at (\ang:3.06cm) {$[\num]$};
    }
    \draw[very thick, Maroon] (0:2.25cm) circle (4.5pt);
    \draw[thick, dashed, Maroon] (30:2.25cm) circle (4.5pt);
    \node[font=\scriptsize, align=center] at (0, -3.55) {Arm $e_1$ now faces \textbf{$e_{15}$} ($e_4$ moved to $30^\circ$)\\Stationary number \textbf{$[4]$} stays fixed at $p{=}0$};
  \end{scope}
\end{tikzpicture}}
\caption{Operational mechanism of the OHSS-17 discrete clock. Outer dashed ring: stationary number grid $[4],\dots,[15]$ (lap $0$). Inner solid ring: rotating algebraic basis labels $e_4,\dots,e_{15}$ advancing $+30^\circ$ CCW per tick. Fixed arms $e_1,e_2,e_3$ stay at $0^\circ,120^\circ,240^\circ$.}
\label{fig:clock-mechanism}
\end{figure}

\subsection{Tick-by-tick trace and worked integer examples}

Table~\ref{tab:tick-trace} records which rotating basis label faces each fixed arm over the first four ticks and after a full $12$-tick cycle, together with the active diagonal square $\mathcal{D}^2$ read at arm $e_1$. Table~\ref{tab:num-trace} illustrates how concrete integers sit on the stationary grid and move under the accelerated Collatz map $T_{\rm Col}$.

\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}rrllllr@{}}
\caption{Tick-by-tick operational trace of rotating labels facing the three stationary arms.}\label{tab:tick-trace}\\
\toprule\noalign{}
Tick $t$ & Angle of $e_4$ & Facing $e_1$ ($0^\circ$) & Facing $e_2$ ($120^\circ$) & Facing $e_3$ ($240^\circ$) & Active diagonal & $\mathcal{D}^2$ \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & $0^\circ$ & $e_4\,(r=0)$ & $e_8\,(r=4)$ & $e_{12}\,(r=8)$ & $\mathcal{D}_0=\{e_4,e_8,e_{12}\}$ & $3e_0$ \\
1 & $30^\circ$ & $e_{15}\,(r=11)$ & $e_7\,(r=3)$ & $e_{11}\,(r=7)$ & $\mathcal{D}_3=\{e_7,e_{11},e_{15}\}$ & $-3e_0+6h$ \\
2 & $60^\circ$ & $e_{14}\,(r=10)$ & $e_6\,(r=2)$ & $e_{10}\,(r=6)$ & $\mathcal{D}_2=\{e_6,e_{10},e_{14}\}$ & $3e_0$ \\
3 & $90^\circ$ & $e_{13}\,(r=9)$ & $e_5\,(r=1)$ & $e_9\,(r=5)$ & $\mathcal{D}_1=\{e_5,e_9,e_{13}\}$ & $-3e_0+6h$ \\
4 & $120^\circ$ & $e_{12}\,(r=8)$ & $e_4\,(r=0)$ & $e_8\,(r=4)$ & $\mathcal{D}_0=\{e_4,e_8,e_{12}\}$ & $3e_0$ \\
12 & $360^\circ\equiv 0^\circ$ & $e_4\,(r=0)$ & $e_8\,(r=4)$ & $e_{12}\,(r=8)$ & $\mathcal{D}_0=\{e_4,e_8,e_{12}\}$ & $3e_0$ \\
\end{longtable}
\endgroup

\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}rrrrrl@{}}
\caption{Worked integer examples on the stationary number grid $N_{\rm grid}(p,j)=12j+4+p$.}\label{tab:num-trace}\\
\toprule\noalign{}
$n$ & Slot $p$ & Lap $j$ & $T_{\rm Col}(n)$ & \nolinkurl{locate(T(n))} & Structural role \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 0 & 0 & 2 & \nolinkurl{arm 1} & Unique rim exit into terminal pair $\{1,2\}$; signed carry $-1$ \\
6 & 2 & 0 & 3 & \nolinkurl{arm 2} & Unique rim input exiting to arm 3 (returns via $3\mapsto 5$) \\
9 & 5 & 0 & 14 & \nolinkurl{rim 10, lap 0} & Anchor reads $6$ at $t=0$: $12\cdot 14 = 6\cdot 9 + 19\cdot 6$ \\
13 & 9 & 0 & 20 & \nolinkurl{rim 4, lap 1} & Crosses raw mod-12 wrap ($13\equiv 1\bmod 12$); selector $\epsilon=1$ \\
16 & 0 & 1 & 8 & \nolinkurl{rim 4, lap 0} & Same slot $p=0$ as $4$, odd lap $j=1\Rightarrow$ child shifts $+6$ slots \\
28 & 0 & 2 & 14 & \nolinkurl{rim 10, lap 0} & Signed carry: $j' = 1\cdot 1 + \lfloor(2-4)/12\rfloor = 0$ \\
\end{longtable}
\endgroup

\begin{figure}[!htp]
\centering
\resizebox{0.94\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
  \draw[->, thick] (-0.4, 0) -- (11.6, 0) node[right] {Stationary slot $p \in \{0,\dots,11\}$};
  \draw[->, thick] (-0.4, 0) -- (-0.4, 3.3) node[above] {Numeric lap $j$};
  \foreach \j/\y in {0/0.55, 1/1.55, 2/2.55} {
    \draw[thin, gray!40] (-0.4, \y) -- (11.1, \y);
    \node[left, font=\scriptsize\bfseries] at (-0.45, \y) {$j{=}\j$};
    \foreach \p in {0,...,11} {
      \pgfmathtruncatemacro{\val}{12*\j + 4 + \p}
      \pgfmathsetmacro{\x}{0.1 + 0.96*\p}
      \node[draw, rounded corners=1pt, fill=white, inner sep=1.8pt, minimum width=0.58cm, font=\scriptsize] at (\x, \y) {$\val$};
    }
  }
  \foreach \p in {0,...,11} {
    \pgfmathsetmacro{\x}{0.1 + 0.96*\p}
    \node[below, font=\scriptsize] at (\x, -0.08) {$p{=}\p$};
  }
  \draw[very thick, Maroon, rounded corners=2pt] (-0.28, 0.25) rectangle (0.48, 2.88);
  \node[font=\scriptsize, color=Maroon, align=left, anchor=west] at (0.65, 3.15)
    {Column $p{=}0$: $4,16,28,\dots$ (same slot, $\Delta j{=}1$ toggles third bit $b_2$ and shifts child by $+6$ slots)};
\end{tikzpicture}}
\caption{The unfolded stationary number grid $N_{\rm grid}(p,j)=12j+4+p$ for laps $j=0,1,2$. Advancing vertically by one lap ($\Delta n = 12$) preserves slot $p$ while flipping the third temporal bit $b_2$ and shifting the child address by a half-turn ($+6\bmod 12$).}
\label{fig:unfolded-grid}
\end{figure}

\clearpage
\section{Geometric atlas}\label{geometric-atlas}

\begin{figure}[!htp]
\centering
\includegraphics[width=.78\linewidth]{reference.pdf}
\caption{The fixed arms at zero phase. The first arm points at basis
element 4 at zero degrees. Closure coordinates are not spatial rim
positions.}
\end{figure}

Follow the ray from the centre along the first arm. At zero degrees its endpoint is $e_4$. Subsequent addresses increase counterclockwise in steps of thirty degrees. At tick one the moving label above the same ray is $e_{15}$. The number four stays in place.

\clearpage\begin{figure}[!htp]
\centering
\includegraphics[width=.98\linewidth]{shapes.pdf}
\caption{The two arithmetic rectangles and the square at zero phase.
Edges show membership, not permitted products.}
\end{figure}

The unit rectangle consists of slots $1,3,7,9$. The even rectangle consists of $0,4,6,10$. The square occupies $2,5,8,11$. At the first lap its numbers are $6,9,12,15$. The rectangles contain composite numbers on later laps as well.

\clearpage\begin{figure}[!htp]
\centering
\includegraphics[width=.98\linewidth]{diagonals.pdf}
\caption{The four diagonal triples. Internal cyclic distances are four.}
\end{figure}

The arm rays meet slots $0,4,8$. At phase zero the numbers are $4,8,12$. At the next tick the labels on those rays have indices $11,3,7$ relative to the rim origin. This reverses the apparent motion when the observer follows the arm rays.

\clearpage\begin{figure}[!htp]
\centering
\includegraphics[width=.98\linewidth]{contiguous.pdf}
\caption{The four disjoint contiguous triples. These are the groups in
the manuscript, not all sliding three-point windows.}
\end{figure}

The contiguous blocks begin at slots $0,3,6,9$. Each includes three consecutive addresses. Their internal distances are one or two. This partition and the diagonal partition each have four classes, but their intersection pattern is different.

\clearpage\begin{figure}[!htp]
\centering
\includegraphics[width=.98\linewidth]{fibres.pdf}
\caption{The three root fibres. The third fibre is the numerical
multiple-of-three square at zero phase.}
\end{figure}

Each fibre advances by three and contains two pairs of opposite slots. The third fibre coincides with the multiple-of-three square at phase zero. The geometric coincidence does not make all ordered products in the fibre admissible.

At zero phase the numerical grid and rim labels coincide. Numerical shapes stay fixed as the labels rotate. The incidence results in \nolinkurl{Paper23/Partitions.lean} concern sets of slots. They introduce no product.

\clearpage\section{How the multiplication carries information}
\subsection{Two coordinates of closure}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc1]{\texttt{L001}}\quad \hyperref[loc2]{\texttt{L002}}}\par\nobreak
Start with $h=e_{16}$ and retain the two coordinates even after evaluating $h^2=e_0$. If $x=a e_0+b h$ and $y=c e_0+d h$, the four products have coefficients $ac,ad,bc,bd$. Gathering terms gives
\[
 xy=(ac+bd)e_0+(ad+bc)h.
\]
To see what this law measures, evaluate $a+b$ and $a-b$ separately. At the product they give $(a+b)(c+d)$ and $(a-b)(c-d)$. Over the reals the original pair is recovered by half the sum and half the difference. The factor of two matters when passing to integer calculations.

For example, put $u=e_0+h$ and $v=e_0-h$. Then $uv=e_0-h+h-e_0=0$ even though both factors are nonzero. This is a defined zero in the closure plane. A calculation that divides by $u$ would lose the entire $v$ direction. An inadmissible arm--rim product has no such evaluated value.

These two readings will recur in the diagonal calculation. One stays constant while the other records a parity change. The example explains why recording both coefficients is useful even when their sum is already known.
\subsection{Two independent closure coordinates}
\par{\footnotesize\sffamily\color{Maroon}Lean guide\quad \hyperref[loc3]{\texttt{L003}}}\par
With $1=e_0$, set $p_\pm=(1\pm h)/2$. Since $h^2=1$, direct multiplication gives
\[
 p_\pm^2=p_\pm,\quad p_+p_-=0,\quad
 x=u+vh=(u+v)p_++(u-v)p_-.
\]
These are independent coordinates over the reals. In particular multiplying by $p_+$ removes the second coordinate. It is the zero divisor, rather than a numerical rounding error, that causes this loss.

\par\Needspace{7\baselineskip}\subsection{Why a left action needs its own law}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc6]{\texttt{L006}}\quad \hyperref[loc7]{\texttt{L007}}}\par\nobreak
Let $C_{\rm cyc}(a,b,c)=(c,a,b)$, reserving $C$ without the subscript for closure. The left action of $h$ on pure arms gives
\[
 T(a,b,c)=(b-c,c-a,a-b)=(C_{\rm cyc}^2-C_{\rm cyc})(a,b,c).
\]
For $d=(1,1,1)$ its value is zero. Consequently $h(hd)=0$ in arm coordinates, whereas $(hh)d=d$. Both products are defined. The placement of parentheses decides the result.

Applying the difference rule once more gives
\[
 T^2x=(x_1+x_2+x_3)d-3x,\qquad T^3x=-3Tx.
\]
The second equality follows by killing the first summand with $T$. On the plane of zero coordinate sum the square is $-3I$. On the axis it vanishes.

These computations supply the coefficient three that will enter the chart dispersion law. The sign changes there because the quarter-turn squares to minus the identity on its specified carrier. The element $h$ itself has undergone no redefinition.
\par\Needspace{7\baselineskip}\subsection{Recovering a cyclic permutation by an implicit equation}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc7]{\texttt{L007}}\quad \hyperref[loc8]{\texttt{L008}}}\par\nobreak
A relation involving only sums and the arm action can encode an oriented permutation. Write $C_{\rm cyc}=C_*$ temporarily. Since $C_*^3=I$,
\[
 (I+T)C_*=C_*+I-C_*^2=I-T.
\]
Thus $y=C_*x$ solves $y+Ty=x-Tx$. To check uniqueness let two solutions differ by $v$. Then $(I+T)v=0$. The displayed component differences of $T$ give $v\cdot Tv=0$ by cancellation of the six cross terms. Taking the inner product with $v$ gives $\|v\|^2=0$.

For $x=(1,0,0)$ one obtains $Tx=(0,-1,1)$ and $x-Tx=(1,1,-1)$. The solution $y=(0,1,0)$ has $Ty=(1,0,-1)$ as required. This example fixes the direction of the cyclic order.

The chart tick applies this permutation to two real triples with an exchange and a sign. Uniqueness of the permutation does not choose a writer or specify a physical duration.
\par\Needspace{7\baselineskip}\subsection{A product with an orientation}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc9]{\texttt{L009}}\quad \hyperref[loc10]{\texttt{L010}}\quad \hyperref[loc11]{\texttt{L011}}}\par\nobreak
Let $q,p$ denote arm triples. The diagonal terms of their product are $-q_i p_i e_0$. The ordered pairs $(2,3),(3,1),(1,2)$ contribute positively to $h$, and their reversals contribute negatively. Thus
\[
 [qp]_{16}=q_2p_3-q_3p_2+q_3p_1-q_1p_3+q_1p_2-q_2p_1.
\]
This is $q\cdot Tp$ with the sign convention of the previous calculation. Swapping the inputs keeps the scalar coefficient and negates this oriented coefficient.

For $q=(1,0,0)$ and $p=(0,1,0)$ the product equals $h$. For $p=q=(1,0,0)$ it equals $-e_0$. These checks separate the two roles of closure. The $h$ coordinate records signed area summed over three planes. The scalar coordinate reads the negative inner product.

Here $p$ is a coordinate triple in the chart. The momentum observable introduced later is a quadratic function of both triples. Conflating these quantities would already give the wrong degree under rescaling.
\subsection{Why the carrier has four directions}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc13]{\texttt{L013}}}\par\nobreak
Write $d=(1,1,1)$ for the unnormalized arm axis. To remove any ambiguity about signs, the complete multiplication rule on the arm and closure sector is given here. Write $(a,t,f)=ae_0+th+f$, $T f=f\times d$. Then
\begin{align*}
 (a,t,f)(b,u,g)=\big(&ab+tu-f\cdot g,\\
 &au+tb+d\cdot(f\times g),\\
 &ag+bf+tTg-uTf\big).
\end{align*}
For instance $he_1=-e_2+e_3$, and reversing those inputs negates the answer. Thus the closure generator acts nontrivially even on this small sector.

We work on the subspace spanned by the three arms and $h$. In coordinates this means setting the scalar component to zero. Write
\begin{equation}\label{selected}
 W=F\oplus\mathbb R h.
\end{equation}

For $X=th+f$ in this carrier, the mixed terms cancel because $hf=-fh$. The cross product of $f$ with itself vanishes. Hence the whole product satisfies
\[
 X^2=(t^2-\|f\|^2)e_0 .
\]
In particular $W$ need not be closed under multiplication. Even $h^2$ lies outside $W$.

\par\Needspace{7\baselineskip}\subsection{Three ways to partition twelve addresses}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc14]{\texttt{L014}}\quad \hyperref[loc15]{\texttt{L015}}\quad \hyperref[loc16]{\texttt{L016}}}\par\nobreak
For an address $r$ between zero and eleven, the three labels are $\lfloor r/3\rfloor$, $r\bmod4$ and $r\bmod3$. They answer different questions. Within a contiguous block $3m,3m+1,3m+2$ the three residues modulo three occur once. Within a diagonal $d,d+4,d+8$ those residues again occur once since $4\equiv1\bmod3$.

The diagonal labels within block $m$ are $-m,1-m,2-m$ modulo four. The missing label is $3-m$. Hence
\[
 B_m^{\rm set}\cap D_d^{\rm set}=\varnothing
 \quad\Longleftrightarrow\quad m+d\equiv3\pmod4.
\]
For instance $B_1^{\rm set}=\{3,4,5\}$ misses $D_2^{\rm set}=\{2,6,10\}$. The latter triple carries the numbers $6,10,14$ on the first lap.

A set intersection concerns addresses. Multiplying the corresponding sums requires checking every participating ordered pair. The geometry alone cannot supply the missing domain check.
\par\Needspace{7\baselineskip}\subsection{Counting the terms in a diagonal square}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc17]{\texttt{L017}}\quad \hyperref[loc18]{\texttt{L018}}}\par\nobreak
Take $r=d,d+4,d+8$ and write $\mathcal D_d$ for the corresponding basis sum. The three self-products total $-3e_0$. The six off-diagonal ordered products all have cyclic distance four. Their signs are positive because the reversal sign applies only at odd distance. The output coordinate depends on $2d\bmod4$.

For even $d$ every off-diagonal output is $e_0$. For odd $d$ it is $h$. Adding the three self-products gives
\[
 \mathcal D_d^2=
 \begin{cases}3e_0&d=0,2,\\-3e_0+6h&d=1,3.\end{cases}
\]
The scalar-plus-anchor reading is always three. The scalar-minus-anchor reading is three or minus nine. Hence the sum by itself loses the parity information.

This is a complete square within the domain. In the four-member rectangles, opposite vertices instead have distance six. Even a perfectly symmetric drawing cannot turn those ordered pairs into allowed products.
\par\Needspace{7\baselineskip}\subsection{A rectangle with four blocked entries}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc19]{\texttt{L019}}\quad \hyperref[loc20]{\texttt{L020}}}\par\nobreak
At phase zero the unit residues modulo twelve occupy slots $\{1,3,7,9\}$. There are sixteen ordered terms. Four self-products give $-4e_0$. Opposite slots give four forbidden terms. The remaining unordered pairs are
\[
 (1,3),\ (1,9),\ (3,7),\ (7,9).
\]
The first and last have index sums divisible by four. They contribute $4e_0$ with reversals. The other two have sums congruent to two, giving $4h$. The accepted subtotal is $4h$.

For the square $\{2,5,8,11\}$ the eight allowed off-diagonal terms have odd distance three. Reversal changes the sign while preserving the output coordinate. They cancel in pairs, leaving the self subtotal $-4e_0$.

Advancing the labels shifts each index sum by an even value. In the rectangle this can interchange the two equal counts. In the square the cancellation still holds. Neither subtotal specifies the blocked entries. This distinction survives all twelve phases.
\par\Needspace{12\baselineskip}\section{Reference and placement}\label{reference-and-placement}

The natural grid is a chosen representation. Its origin follows from
reserving 1 through 3 and covering 4 without gaps in a progression
starting strictly above 3. This choice does not follow solely from
\(e_{16}^2=e_0\). In the closure \(e_{16}\ne e_0\). Their roles remain
distinct from the labels 16 and 1 in arithmetic.

For \(0\le p<12\) and \(j\ge0\), \[N_{\rm grid}(p,j)=12j+4+p.\] At
\(t=0\) the first, second and third fixed arms point at
\(e_4,e_8,e_{12}\) in that order. The angle is measured counterclockwise
from the first arm. The positive tick moves a label by 30 degrees. A
label \(r\) occupies \((r+t)\bmod12\) and a position \(p\) faces
\((p-t)\bmod12\). The first arm therefore faces \(e_{15}\) after one
tick. The number 16 remains at grid position zero on lap one.

Use occupant and position for motion. Use gridNumber for the unmoving
number stack. locate handles actual sites and returns none at zero. The
cyclic observation \(\rho_{12}(n)=(n+8)\bmod12\) avoids truncated
subtraction below four. Its use at small numbers does not move an arm
value onto the rim. Both directions of placement are checked. The typed
wrappers prevent swapping slots and labels or laps and ticks. Existing
lower-level functions still accept their native carriers.

\par\Needspace{12\baselineskip}\section{Arithmetic results}\label{arithmetic-results}

\subsection{Which arithmetic step is being counted?}

Only in the arithmetic sections, write $T=T_{\rm Col}$. A single step on natural numbers is
\[
 T(n)=\begin{cases}
 n/2 & n\equiv0\pmod2,\\
 (3n+1)/2 & n\equiv1\pmod2 .
 \end{cases}
\]
The odd step includes one halving. Periods in this convention cannot be quoted as periods for a rule that counts the halving separately.

\subsection{Finite bounds and their quantifiers}\label{bounds23}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc23]{\texttt{L023}}\quad \hyperref[loc24]{\texttt{L024}}\quad \hyperref[loc25]{\texttt{L025}}}\par\nobreak
Two different certified statements hold in the release.
\begin{align}
 0<n<2^{24}&\ \Longrightarrow\ \exists j,\ T^j(n)=1,\label{range}\\
 n>0,\quad 1\le k\le19456,\quad T^k(n)=n
 &\ \Longrightarrow\ n=1\ \text{or}\ n=2.\label{cycles}
\end{align}
The first theorem ranges over $16{,}777{,}215$ inputs. The second bounds the return time but places no upper bound on the starting value. The two elements of the terminal cycle are both listed because $1\mapsto2\mapsto1$.

The role of a range certificate in a cycle argument can be seen by choosing a least member of a hypothetical nonterminal positive cycle. Every iterate stays at least as large as this minimum. If the minimum were below $2^{24}$, equation~\eqref{range} would force the cycle to contain one. The remaining large-minimum case requires the extra estimates in \nolinkurl{Cycle24.lean}. A finite sweep alone would leave that case open.

There is a separate obstruction to naive descent. For $a,m>0$ start with $a2^m-1$. As long as $j<m$, the current number $a3^j2^{m-j}-1$ is odd. One application of $T$ advances $j$ by one, proving
\[
 T^m(a2^m-1)=a3^m-1.
\]
Thus a prescribed finite horizon can contain only increases. Neither the bounded result nor this increasing family resolves all positive starts. Bounded-range and bounded-return theorems are logically distinct from density statements over all positive integers.

Let \(b_i=T_{\rm Col}^i(n)\bmod2\) and \(d=n\bmod4\). The two-bit
identity \(d=b_0+2b_1\) and the next class \(b_1+2b_2\) give the eight
edges of the binary order-two de Bruijn graph. The three-bit word
encodes the residue modulo eight. At fixed position \(b_2\) toggles
in the binary sense on each additional lap. Its initial phase depends on
the position. It is not generally equal to lap parity.

\textbf{A sharper information boundary.} For arbitrary naturals n and m,
\[ (\rho_{12}(n),b_2(n))=(\rho_{12}(m),b_2(m))\iff n\equiv m\pmod{24} \]
and the same equivalence holds with the second coordinate replaced by
\(\rho_{12}(T_{\rm Col}(n))\). Thus the third bit resolves the next
address exactly. The starts 5 and 29 share both observations but have
distinct second-child addresses. The unwrapped lap is still needed.

Write \(j=2q+c\), \(c\in\{0,1\}\) and \(a=1+2(p\bmod2)\). When the child
stays on the rim its lap and position are
\[j'=aq+\left\lfloor\frac{T_{\rm Col}(N_{\rm grid}(p,c))-4}{12}\right\rfloor,\qquad
p'=(\rho_{12}(T_{\rm Col}(4+p))+6c)\bmod12.\] The carry is signed. The
two exceptions are handled by locate. Only 4 enters the terminal pair
directly and only 6 goes to arm 3. A path from the rim reaching the pair
must visit 4. Membership in $D_0$ guarantees two halvings. Subsequent steps can increase. For example, $28,14,7,11,17$ begins a trajectory with $T^{13}(28)=1$.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Class & \(4T_{\rm Col}^2(n)\) & Class of $T(n)$ \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \(n\) & 0, 2 \\
1 & \(3n+1\) & 0, 2 \\
2 & \(3n+2\) & 1, 3 \\
3 & \(9n+5\) & 1, 3 \\
\end{longtable}

For \(n\ge4\) all classes except 3 descend after two steps. Class 0
alone quarters the value exactly. Powers of two with exponent at least
two alternate between positions 0 and 4, never 8. If \(3n+1\) is a power
of two and \(n\ge5\), the exponent is even and at least four. The first
child lies at position 4. Multiples of twelve move to residues 0 or 6
modulo twelve. Existing no-reentry results for multiples of three remain
valid.

Window five distinguishes the class 1 and class 3 entries in the
zero-phase arm reads. For \(n\equiv1\pmod4\) on the rim,
\(T^2(n+2)=T^2(n)+T(n)+5\). A separate sibling calculation fixes the
sign convention. For odd multiples of three the directed offset from n
to \(3n+1\) is 7, its reverse is 5, and their undirected distance is 5.
The constant in the two-step gap has not been identified with a
multiplication rule.

Square-layer formulas cover all numbers coprime to six. The initial
representatives 5, 7, 11, 13 have layers 1, 2, 5, 7. The general station
polynomial, the homogeneous unipotent transport and the direction of the
square path are proved. The prime lift uses mathlib's \nolinkurl{Nat.forall_exists_prime_gt_and_eq_mod} through \nolinkurl{large_prime}. The word in \nolinkurl{Z03.Word} samples $T^{i+3}(n^2)\bmod2$ for $i<k$. The imported theorem supplies primes in the progression. A composite such as 25 passes the
square congruence as well. The even-sum result is only a necessary
congruence and supplies no Goldbach existence theorem.

\par\Needspace{12\baselineskip}\section{Writers, history and the golden
block}\label{writers-history-and-the-golden-block}

The induced graph after removing class zero has the code
\(M_{\rm wr}\mapsto3\), \(A_{\rm wr}\mapsto1\), \(B_{\rm wr}\mapsto2\).
A closed initial bit accepts the odd starts. An even start in class 2
requires a pending initial bit. The final bit tracks the parity of the
next value. The formal language theorem includes every finite prefix and
both boundary conditions. From outside class zero the entry gate is
\(n\equiv5\pmod8\). For starts $n\ge4$ with $n\bmod4\ne0$, eventual entry remains open here. A start already in $D_0$ need never encounter this gate, as $4,2,1,2,\ldots$ shows. Entry alone does not establish convergence.

The writer pulse \((b_0\oplus b_1,b_1,b_0)\) gives the four codewords
000, 101, 110, 011. The operation table, injectivity, associativity,
commutativity, identity and self-inverses are checked. The zero pulse is
not a fourth writer. Two consecutive laps have identical pulses and
opposite third temporal bits. The redundant pulse coordinate cannot
replace the third bit.

The no-00 recurrence for k parity symbols has value \(F_{k+2}\) with
free initial choice. Counting a path of k diagonal vertices involves k+1
parity symbols and boundary conditions. The recurrence and the cardinality of the list language are proved in Lean. Independent enumeration checks distinct parity words up to length
14.

For the repeated block, the seed convention requires odd input even for
zero blocks. For positive k the block condition is equivalent to
\[2^{3k+1}\mid n+5.\] The same word acts on the arithmetic orbit and the
writer register in two different ways:
\[8^k(T_{\rm Col}^{3k}(n)+5)=9^k(n+5),\qquad
(p_{\rm wr},q_{\rm wr},g_{\rm wr})=(F_{2k+1},F_{2k+2},0).\] Both
conclusions appear together in simultaneous\_cycles. The shift by five
linearizes this branch. The divisibility condition rules out an infinite
repetition at a fixed positive integer. This does not rule out an
infinite nonperiodic sequence avoiding class zero. The sequence 11, 123,
1019, 8187 lists the smallest positive representatives for one through
four blocks.

\par\Needspace{12\baselineskip}\section{Following a number through the clock}
\subsection{One integer in two frames}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc26]{\texttt{L026}}\quad \hyperref[loc27]{\texttt{L027}}}\par\nobreak
For $n\ge4$, Euclidean division of $n-4$ supplies $j$ and $p$. The raw transfer matrices instead divide $n$ by twelve. Define $\epsilon=\lfloor(p+4)/12\rfloor$. Substitution gives
\[
 n=12(j+\epsilon)+(p+4-12\epsilon).
\]
Thus the raw column is $r=(p+4)\bmod12$ and the matrix selector is $(j+\epsilon)\bmod2$. In particular, the last four slots switch the selector relative to the grid lap.

Consider $n=13$. Here $j=0,p=9$ but the raw coordinates are lap one and column one. Selecting the even matrix would give $T(1)=2$. The correct matrix uses $T(13)=20$, whose residue is eight. The corresponding child slot is four and its grid lap is one.

Both the phase shift and the carry matter. A uniform relabeling of the twelve columns cannot account for this example unless the selector is transported too. The formal column equality is quantified over each output row.
\par\Needspace{7\baselineskip}\subsection{Removing a known tick from the parity reading}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc28]{\texttt{L028}}\quad \hyperref[loc29]{\texttt{L029}}}\par\nobreak
At slot $p$ the algebraic index is $p-t$ modulo twelve. Reducing modulo two replaces subtraction by addition. Consequently the anchor coefficient is $6a$ with $a=(n+t)\bmod2$. To decode the branch, divide by six and add the tick parity modulo two.

At zero phase put $b=n\bmod2$. The piecewise arithmetic rule can be written as
\[
 2T(n)=(1-b)n+b(3n+1)=n+b(2n+1).
\]
Multiply by six and replace $6b$ by the anchor coefficient. This gives the integer closure identity without any division in the final statement.

For $n=9$ the anchor at zero phase is six, giving $12T(9)=54+114=168$. One tick later the raw anchor is zero. Decoding with the known phase restores the same branch. A phase-blind observer would incorrectly treat nine as even.

The branch selector has been represented algebraically. The coefficients three and one in the odd rule entered through the definition of $T$.
\par\Needspace{7\baselineskip}\subsection{Two transitions and four diagonal classes}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc30]{\texttt{L030}}\quad \hyperref[loc31]{\texttt{L031}}}\par\nobreak
Write $n=4u+d$. Apply the shortened map twice, retaining the intermediate value.
\[
\begin{array}{c|c|c|c}
d&T(n)&T^2(n)&4(T^2(n)-n)\\\hline
0&2u&u&-3n\\
1&6u+2&3u+1&1-n\\
2&2u+1&3u+2&2-n\\
3&6u+5&9u+8&5n+5
\end{array}
\]
The last column is a signed comparison. It explains the lower bound in a statement of strict descent. At one and two the differences vanish. At rim starts the first three rows decrease strictly and the fourth grows.

Class zero alone has a factor of one quarter with zero constant term. Class two provides a useful warning about one-step intuition. Its first division reaches an odd integer and its second step increases from that intermediate point, yet the net displacement is negative for $n>2$.

The table controls two steps. Applying the same row repeatedly would require proving that the class persists after each pair of steps.
\par\Needspace{7\baselineskip}\subsection{The third temporal bit selects the outgoing edge}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc32]{\texttt{L032}}\quad \hyperref[loc33]{\texttt{L033}}\quad \hyperref[loc34]{\texttt{L034}}}\par\nobreak
The first two parities satisfy $d=b_0+2b_1$. After one step the new class is $b_1+2b_2$. Reducing the previous table modulo two in its third column yields the eight cases below.
\[
\begin{array}{c|cccccccc}
 n\bmod8&0&1&2&3&4&5&6&7\\\hline
 d&0&1&2&3&0&1&2&3\\
 b_2&0&1&0&0&1&0&1&1\\
 d(Tn)&0&2&1&1&2&0&3&3
\end{array}
\]
Adding twelve keeps $d$ and moves four columns cyclically. Every third bit reverses. The examples five and seventeen occupy the same slot but have children eight and twenty-six. These children have different classes.

This calculation also explains why the third temporal bit cannot be replaced by the exclusive-or of the first two. The latter is fixed within a diagonal. The additional observation resolves the next edge, while a further shift requires a further parity bit.
\par\Needspace{7\baselineskip}\subsection{What the address remembers}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc35]{\texttt{L035}}\quad \hyperref[loc36]{\texttt{L036}}}\par\nobreak
Suppose two numbers have the same slot. Their difference is divisible by twelve. Order the pair and write the larger as $n+12a$. Each increment of twelve toggles the third bit. The bits agree precisely for even $a$. Equivalently,
\[
 (\rho_{12}(n),b_2(n))=(\rho_{12}(m),b_2(m))
 \quad\Longleftrightarrow\quad 24\mid(m-n)
\]
with signed differences understood. Conversely, twenty-four preserves the slot and toggles the bit twice.

The three temporal bits alone distinguish the eight residue classes modulo eight. Appending the slot retains an additional residue modulo three. The two data sets overlap modulo four, so their joint count is $12\cdot8/4=24$.

For $5$ and $29$ the complete observation agrees, yet the children are $8$ and $44$. Even their equal child slots conceal different laps. This is the exact limit of the enlarged finite address. Recovering an unrestricted integer requires information beyond this pair.
\par\Needspace{7\baselineskip}\subsection{Transporting a signed carry}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc37]{\texttt{L037}}\quad \hyperref[loc38]{\texttt{L038}}}\par\nobreak
Write $j=2q+c$ with $c=0$ or $1$, and let $a=1$ on even inputs and $3$ on odd inputs. The difference of two inputs separated by $24q$ retains parity, so
\[
 T(24q+12c+4+p)=12aq+T(12c+4+p).
\]
Subtract four before taking the quotient. This is the source of the signed floor in the lap formula. For $p=0,c=0$ the residual numerator is $T(4)-4=-2$, whose floor quotient by twelve is $-1$.

For $n=28$ one has $j=2,q=1$. The child lap is $1-1=0$ and the slot is ten, giving fourteen. Truncating the residual subtraction in natural numbers would return lap one. For $n=4$ the same residual occurs with $q=0$. The child is now an arm value and no grid lap is assigned.

This example distinguishes a legitimate negative intermediate carry from the inadmissible assignment of a negative physical lap.
\par\Needspace{7\baselineskip}\subsection{The exit and its last odd predecessor}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc39]{\texttt{L039}}\quad \hyperref[loc40]{\texttt{L040}}}\par\nobreak
An odd rim input is at least five, so its child is at least eight. For even inputs the condition $T(n)\le3$ reduces to $n\le6$. The two exits are therefore $4\to2$ and $6\to3$. The latter returns immediately through $3\to5$.

If an odd $m>1$ has $3m+1=2^a$, reducing modulo three forces $a$ even. Write $a=2s$ with $s\ge2$. Then
\[
 m=1+4+\cdots+4^{s-1},\qquad T(m)=2^{2s-1}.
\]
The sum is one modulo four and the child is eight modulo twelve. The last chain of halvings alternates between residues eight and four until it leaves the rim. A multiple of twelve cannot be a power of two.

For $m=21$ the chain is $21,32,16,8,4,2,1$. Knowing this final pattern supplies no bound on how long a prior trajectory takes to reach it.
\par\Needspace{7\baselineskip}\subsection{Two different appearances of five}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc41]{\texttt{L041}}\quad \hyperref[loc30]{\texttt{L030}}}\par\nobreak
Let $n=4u+1$ be on the rim. Compare the two adjacent odd inputs $n$ and $n+2$. The two-step table gives
\[
 T^2(n+2)-T^2(n)=(9u+8)-(3u+1)=6u+7=T(n)+5.
\]
At five the two outputs are four and seventeen, and the difference is thirteen. This constant arises from subtracting two different affine branches.

A second calculation compares the odd parent $n$ with the even parent $3n+1$ of the same child. Their directed difference is $2n+1$. For $n=6q+3$ it is $12q+7$, making the reverse offset five. Conversely, a directed difference of seven modulo twelve forces $n=3\bmod6$.

For nine and twenty-eight the common child is fourteen. This pair illustrates the direction convention. The matching numeral in the two calculations has different inputs and different outputs. Neither calculation identifies a forbidden product with an arithmetic transition.
\par\Needspace{12\baselineskip}\section{From a binary word to a writer record}
\subsection{The exact graph correspondence}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc42]{\texttt{L042}}\quad \hyperref[loc43]{\texttt{L043}}\quad \hyperref[loc44]{\texttt{L044}}}\par\nobreak
Represent the class by two consecutive parities in chronological order. The available vertices after excluding $00$ are $11,10,01$, corresponding to $M,A,B$. An edge is possible when the second bit of the first vertex equals the first bit of the next.
\[
 11\to11,10,\qquad 10\to01,\qquad 01\to11,10.
\]
An initial zero requires the pending state of the writer. For example, the first vertex of a start in class two is $01$. Its letter $B$ cannot legally begin at the closed seed. Matching the initial bit is part of the theorem.

From $10$ the omitted successor $00$ is selected exactly when $b_2=0$. The eight-case table puts this at residue five modulo eight. The missing edge is therefore identified by an arithmetic test.

The correspondence converts finite avoiding orbit prefixes into legal words. It supplies no map taking an arbitrary infinite legal word to a positive integer realizing it.
\par\Needspace{7\baselineskip}\subsection{Counting the language without counting trajectories}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc45]{\texttt{L045}}\quad \hyperref[loc46]{\texttt{L046}}\quad \hyperref[loc47]{\texttt{L047}}}\par\nobreak
Let $A_k$ count length-$k$ continuations after a one and $B_k$ after a zero. Both count the empty word once. A following one is always allowed. A following zero is allowed only after one. Prefixing either bit is injective and the two images are disjoint. Hence
\[
 A_{k+1}=A_k+B_k,\quad B_{k+1}=A_k,\quad A_0=B_0=1.
\]
Induction gives $A_k=F_{k+2}$ and $B_k=F_{k+1}$. In the Lean proof, membership in the finite set is first identified with the predicate on lists. Only then is cardinality evaluated. This separates an enumeration theorem from a numerical recurrence.

For $k=3$, the free words are $010,011,101,110,111$. Their overlapping pairs give five paths with two vertices each. Counting three vertices would require four bits. Fixing the last state would reduce the count again.

Each count weights a word once. A distribution on starting integers would need an additional specification of how words are sampled.
\par\Needspace{7\baselineskip}\subsection{How the golden polynomial appears}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc48]{\texttt{L048}}\quad \hyperref[loc49]{\texttt{L049}}\quad \hyperref[loc50]{\texttt{L050}}}\par\nobreak
Take rows as sources and columns as targets in order $M,A,B$. The overlap rule gives
\[
 A_{\rm wr}=\begin{pmatrix}1&1&0\\0&0&1\\1&1&0\end{pmatrix},\quad
 xI-A_{\rm wr}=\begin{pmatrix}x-1&-1&0\\0&x&-1\\-1&-1&x\end{pmatrix}.
\]
Expanding along row one gives $(x-1)(x^2-1)-1$. The second minor contributes minus one. Cancellation of constants leaves $x(x^2-x-1)$. The zero factor agrees with the identical first and third rows of the adjacency matrix.

The checked determinant is evaluated for all integer $x$. As an elementary real interpretation of the quadratic factor, the positive root $\varphi=(1+\sqrt5)/2$ satisfies $\varphi^2=\varphi+1$. Dividing by $\varphi^2$ gives $\varphi^{-1}+\varphi^{-2}=1$.

The two reciprocals correspond algebraically to lengths one and two of the closed choices $M$ and $AB$. Assigning them probabilities would be a separate modeling decision.
\par\Needspace{7\baselineskip}\subsection{One block, two different growth laws}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc51]{\texttt{L051}}\quad \hyperref[loc52]{\texttt{L052}}\quad \hyperref[loc53]{\texttt{L053}}}\par\nobreak
The letters $MAB$ impose the consecutive bits $1101$. The first two odd steps give $(9n+5)/4$. Requiring this integer to be two modulo four is equivalent to $9n+5\equiv8\bmod16$, hence $n\equiv11\bmod16$. The final halving gives
\[
 T^3(n)=\frac{9n+5}{8},\qquad T^3(n)+5=\frac98(n+5).
\]
The displacement five is determined by solving $5+8c=9c$ for the translating constant $c$.

On the writer seed, $M$ adds the second register to the first. $A$ marks the pending bit. $B$ adds the new first register to the second and closes the bit. Thus $(p,q)$ becomes $(p+q,p+2q)$. Starting at $(1,1)$ gives $(2,3)$ and then $(5,8)$.

The same schedule therefore produces a shifted scalar multiplication and a two-register Fibonacci update. Identical elapsed tick counts do not identify the two states.
\par\Needspace{7\baselineskip}\subsection{Arbitrarily long finite repetitions}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc54]{\texttt{L054}}\quad \hyperref[loc55]{\texttt{L055}}\quad \hyperref[loc56]{\texttt{L056}}}\par\nobreak
After one legal block, $n'+5=9(n+5)/8$. Since nine is odd, the exponent of two in $n+5$ decreases by exactly three. One needs four factors of two to begin a block. After $k-1$ blocks the last gate requires
\[
 v_2(n+5)\ge4+3(k-1)=3k+1.
\]
This recovers the divisibility criterion for positive $k$. A particular positive integer $n+5$ has a finite valuation, bounding its run length. In contrast, $n_k=2^{3k+1}-5$ realizes every prescribed positive length $k$.

At $k=2$ the example is $123$. Its successive block endpoints are $139$ and $157$. Indeed $123+5=128$, $139+5=144$ and $157+5=162$.

The order of quantifiers is decisive. For each length a start exists. No single positive start works for all lengths. The argument depends on an uninterrupted schedule. A different block can change the valuation that the next run sees.
\par\Needspace{7\baselineskip}\subsection{When a clock returns and a record grows}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc57]{\texttt{L057}}\quad \hyperref[loc11]{\texttt{L011}}\quad \hyperref[loc58]{\texttt{L058}}}\par\nobreak
At each legal letter, the event counter increases by one. Four copies of the three-letter block therefore consume twelve ticks. On the chart $U^{12}z=z$, while the record evolves through
\[
 (1,1)\to(2,3)\to(5,8)\to(13,21)\to(34,55).
\]
The same clock phase can accompany different records. This explains why one cannot reconstruct the history solely by observing the endpoint of the clock.

Consider a scalar sequence with $x_{n+1}=r x_n$ and $x_{n+12}=x_n$. Substitution gives $(r^{12}-1)x_n=0$. When $r^{12}\ne1$ every term vanishes. In particular a nonzero real sequence with $0<r<1$ cannot depend solely on the phase and satisfy that recurrence.

A depth coordinate can retain the number of turns and hence support a geometric sequence. Choosing the sequence ratio or assigning a duration to one tick remains additional information. The calculation constrains the domain on which a proposed ladder can live.
\subsection{Inverting a legal history}\label{decode}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc59]{\texttt{L059}}}\par\nobreak
Write $c=1$ for a pending update and $c=0$ for a closed state. Legal transitions preserve positivity. An endpoint specifies the last instruction by the following exhaustive alternatives.
\begin{center}
\begin{tabular}{lll}
\toprule
Observation & Last letter & Predecessor\\\midrule
$c=1$ & $A$ & $(p,q,0)$\\
$c=0,\ p>q$ & $M$ & $(p-q,q,0)$\\
$c=0,\ q>p$ & $B$ & $(p,q-p,1)$\\\bottomrule
\end{tabular}
\end{center}
No incoming letter produces a closed equality. For reachable states this equality must therefore be the seed. The integer $2(p+q)+c$ decreases in the three reverse steps by $1,2q,2p-1$, respectively. This proves termination and uniqueness. For instance the last block in the opening example unwinds as
\[
 (34,55,0)\to(34,21,1)\to(34,21,0)\to(13,21,0).
\]
The inverse does not predict which letter will be chosen at a future closed state. If the final flag is lost, appending $A$ to a closed word leaves the two integers unchanged.

Collapse $AB$ to a single completed addition. The two remaining moves generate the complete binary tree of positive rational ratios $p/q$ under the two unimodular shears $(p,q)\mapsto(p+q,q)$ and $(p,q)\mapsto(p,p+q)$. The second child takes two ticks here. This changes the length of a history, even when its rational label is unchanged.

\subsection{Three growth constants in one example}
On column vectors $M$ and the completed $AB$ act by upper and lower unit shears. Their ordered product for $MAB$ is
\[
 G_{\rm wr}=
 \begin{pmatrix}1&0\\1&1\end{pmatrix}
 \begin{pmatrix}1&1\\0&1\end{pmatrix}
 =\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
The characteristic polynomial is $x^2-3x+1$. Its roots are $(3\pm\sqrt5)/2=\varphi^{\pm2}$. Multiplication on $(F_j,F_{j+1})$ gives $(F_{j+2},F_{j+3})$ directly from the Fibonacci recurrence. Starting with $F_1=F_2=1$ proves the pair formula at every block boundary.

The factor $\varphi$ describes growth of the admissible language per symbol. The factor $\varphi^2$ describes the growing eigendirection of one repeated writer block. The factor $9/8$ acts on the translated integer $n+5$ over a legal arithmetic block. The three factors concern different objects. In particular none fixes a damping parameter.

\par\Needspace{12\baselineskip}\section{Multiplication, readers and all three
pairs}\label{multiplication-readers-and-all-three-pairs}

The ring of closure coefficients satisfies \(e_{16}^2=e_0\) with
distinct basis elements. No associativity of the full partial table is
inferred. All entries within an individual three-member diagonal are
defined. Put \(a=(n+t)\bmod 2\) for the fixed-number grid and rotating
algebraic labels. The exact square is
\[\mathcal D_{n,t}^{2}=(3-6a)e_0+6a e_{16}.\] The sum and difference of
its two coefficients at zero phase are 3 and \(3-12b_0\). Removing tick
parity recovers the arithmetic bit. At zero phase the identity
\[12T_{\rm Col}(n)=6n+(2n+1)[\mathcal D_{n,0}^{2}]_{16}\] reads the
branch from the diagonal. It presupposes the arithmetic definition of
the Collatz map.

For the four-member prime grid and multiple-of-three grid, each ordered
square has 12 accepted contributions and four forbidden entries in all
twelve phases. Their accepted coefficient sums are \(4e_{16}\) and
\(-4e_0\) respectively. The blocked terms are counted separately.
Neither sum is a full product. No open cell or forbidden cell is filled.
The arm--rim restriction holds even for the element facing an arm.

The six-channel action exchanges channels 0 and 2, and 1 and 3. Channels
4 and 5 are invariant under simultaneous advancement. The two sums, the
half-turn and the signed fifth-window reader give four fixed
combinations. The two differences alternate. This corrects an
interpretation in which the last pair itself alternates under that
particular action. The earlier Pi56 intertwiner and its signed
determinant convention are retained.

For an auxiliary unit vector at the child address, let
\(v_n=\delta_{\rho_{12}(T_{\rm Col}(n))}\) and \(x_n=v_n-v_{n+12}\).
Then
\[v_{n+12}=U^6 v_n,\quad U^6 x_n=-x_n,\quad \mathcal F_{\rm rim} x_n=0.\]
The sum of the two readings is fixed by the half-turn. The proof uses
the existing realDefect operator. An even projector has the same kernel
but is a different operator. The difference is nonzero and its third
oscillatory pair is nonzero for every n.~This last statement concerns
this specific family, not every oscillatory vector.

\par\Needspace{24\baselineskip}\subsection{The ladder changes at the thirteenth tick}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc60]{\texttt{L060}}\quad \hyperref[loc61]{\texttt{L061}}\quad \hyperref[loc62]{\texttt{L062}}}\par\nobreak
Let $D$ denote a nonnegative depth. Write $D=12j+p$ with $0\le p<12$. The ladder in the formal development reads
\begin{equation}\label{ladder}
 L_\lambda(D)=\lambda^{\lfloor D/12\rfloor}=\lambda^j .
\end{equation}
It follows that $L_\lambda(12j+p)=L_\lambda(12j)$ and $L_\lambda(D+12)=\lambda L_\lambda(D)$. With ticks counted from one, use $D=t-1$ for the tag on tick $t$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Grid number & Depth & Slot & Lap & Reading\\\midrule
4&0&0&0&1\\
5&1&1&0&1\\
15&11&11&0&1\\
16&12&0&1&$\lambda$\\
28&24&0&2&$\lambda^2$\\\bottomrule
\end{tabular}
\end{center}
For a numerical placement substitute $D=N_{\rm grid}(p,j)-4$. The return from slot zero to slot zero multiplies the value by $\lambda$ once. A different process $x_{D+1}=r x_D$ would multiply it by $r^{12}$ in the same number of steps. Even if $\lambda=r^{12}$ makes the boundary values agree, the intermediate values generally differ.

The parameter is an input. The conditional tag-selection structure explicitly assumes that the tag was not derived from the period alone. That field of the structure cannot serve as an independent impossibility proof. A layer-wise restart would require a specified layer boundary and a local depth counted from that boundary. Numerical laps, elapsed writer events and physical time remain distinct.

\par\Needspace{12\baselineskip}\section{From a rim state to a quadratic invariant}
\subsection{The three slices before complex coordinates}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc63]{\texttt{L063}}\quad \hyperref[loc64]{\texttt{L064}}}\par\nobreak
Use $U$ for the real shift on twelve coefficients and write $R_3=U^3$. Its fourth power is the identity. The three readers are
\[
 S_\pm=\tfrac14(I\pm R_3+R_3^2\pm R_3^3),\qquad
 S_{\rm osc}=\tfrac12(I-R_3^2).
\]
The first two add to $(I+R_3^2)/2$. Adding the last gives $I$. Multiplication by $R_3$ shifts the four summands, yielding eigenvalues $+1$ and $-1$ on the first two images. On the third image $R_3^2=-I$.

Each orbit of the quarter-turn consists of four slots. A fixed pattern has one free coefficient per orbit. An alternating pattern also has one. A half-turn-odd pattern has two. Across the three orbits the dimensions are $3,3,6$.

The names fixed and alternating in this calculation concern a quarter-turn. They must be distinguished from the action of a single simultaneous tick on channel combinations. A statement about a sign without the acting operator would be ambiguous.
\par\Needspace{7\baselineskip}\subsection{The coordinate signs are forced by the chosen chart}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc65]{\texttt{L065}}\quad \hyperref[loc66]{\texttt{L066}}\quad \hyperref[loc67]{\texttt{L067}}}\par\nobreak
Write $y=S_{\rm osc}x$, so $y_{r+6}=-y_r$. The chosen coordinates are
\[
 q=(y_0,y_4,-y_2),\qquad p=(y_3,-y_1,-y_5).
\]
They use all six independent entries once. Since $(Uy)_r=y_{r-1}$, the next first triple is $(y_{11},y_3,-y_1)=(-y_5,y_3,-y_1)$. The next second triple is $(y_2,-y_0,-y_4)$. Writing $C_*$ for the oriented coordinate cycle gives
\[
 U_{\rm ch}(q,p)=(C_*p,-C_*q).
\]
In particular the chart of the full rim retains exactly its oscillatory component. Adding an arbitrary half-turn-even vector leaves it unchanged.

Applying the update twice yields $(-C_*^2q,-C_*^2p)$. Applying it a third time yields $(-p,q)$. This produces $J$ and $J^2=-I$ in the chart. The imaginary unit in $q+ip$ records that internal action.
\par\Needspace{7\baselineskip}\subsection{Resolving three pairs inside the oscillatory image}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc68]{\texttt{L068}}\quad \hyperref[loc69]{\texttt{L069}}\quad \hyperref[loc70]{\texttt{L070}}}\par\nobreak
Put $O=S_{\rm osc}$ and $A=(I+U^4+U^8)/3$. The third map is $P_3=AO$. The remaining part is $K=O-P_3$. Averaging twice equals averaging once because the three shifts form a cyclic subgroup. Since these maps commute, $K P_3=0$.

The signed separator is
\[
 \Sigma_s=\tfrac{s}{6}(U^7-U^{11}-U+U^5),\qquad
 P_\pm=\tfrac12(K\pm\Sigma_s).
\]
Summing cancels the separator for every $s$. For $s^2=3$, its square is $K$. Its image is in the common part and it kills the third part. Thus $4P_+P_-=K^2-\Sigma_s^2=0$ and $4P_\pm^2=2K\pm2\Sigma_s$.

At $s=0$ the sum identity still passes, yet both maps equal $K/2$. This is why a reconstruction test alone cannot certify a spectral decomposition. The third map persists in both calculations.
\subsection{Deriving the separator normalization}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc72]{\texttt{L072}}}\par\nobreak
In the separator calculation $O=(I-U^6)/2$ selects the half-turn-odd part of a rim state. Checking the sum of the two candidate projectors alone cannot determine their normalization. Their product must vanish as well.

\par\Needspace{7\baselineskip}\subsection{The coefficient three in the clock Hamiltonian}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc11]{\texttt{L011}}\quad \hyperref[loc73]{\texttt{L073}}\quad \hyperref[loc74]{\texttt{L074}}}\par\nobreak
For this chart calculation let $U$ act on the chart and let $T$ act on both triples. Then $U=-JC_*$ and $U^{-1}=JC_*^2$. Substitution gives
\[
 U+U^{-1}=J(C_*^2-C_*)=JT=H.
\]
The operator $T$ is real skew and commutes with $J$. Both change sign under transpose, so their product is symmetric. In complex coordinates the product reads $iT$.

Let $P_0$ replace each triple by its mean times $(1,1,1)$ and let $\Pi_T=I-P_0$. From the earlier arm square $T^2=-3\Pi_T$, hence $H^2=3\Pi_T$ and $H^3=3H$. Multiplication of the first displayed equation by $U$ gives $U^2+I=HU$.

One can also recover the oriented tick from $H$ together with $J$. The checked identity $2U+2J=H+JH^2$ retains the extra complex structure explicitly. The symmetric sum alone treats opposite shifts equally.
\par\Needspace{7\baselineskip}\subsection{An exact Cayley law for one tick}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc75]{\texttt{L075}}\quad \hyperref[loc76]{\texttt{L076}}\quad \hyperref[loc77]{\texttt{L077}}}\par\nobreak
To find a skew operator satisfying $G(I+U)=I-U$, use $U=-JC_*$ and $H^2=2I-C_*-C_*^2$. This suggests
\[
 G=J(I-H^2)-T=J(C_*+C_*^2-I)+C_*-C_*^2.
\]
Multiplication by $I-JC_*$ gives a real part $C_*-C_*^2+C_*^2+I-C_*=I$. Its $J$ coefficient is $C_*+C_*^2-I-C_*^2+I=C_*$. The result is $I+JC_*=I-U$.

Therefore $(I+G)(I+U)=2I$. Commutation supplies the reverse identity. The update $(I+G)w=(I-G)v$ has the unique solution $w=Uv$. Moving terms gives $w-v=-G(w+v)$. Its inner product with $w+v$ vanishes by skewness, so the squared norm is unchanged.

A full-rim vector with eigenvalue $-1$ for the tick would obstruct the inverse of $I+U$. The chart restriction removes precisely this concern from the calculation.
\par\Needspace{7\baselineskip}\subsection{A mass term that respects the complex structure}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc78]{\texttt{L078}}\quad \hyperref[loc79]{\texttt{L079}}}\par\nobreak
The address transformation $r\mapsto5r\bmod12$ is its own inverse because $25\equiv1\bmod12$. On the chart it interchanges entries two and three of both triples. Denote this common transposition by $S$. It commutes with $J$ and reverses the coordinate cycle, giving $STS=-T$ and $SH=-HS$.

For real inputs $k,m$ write $D_\tau=kH+mS$. Distributing the two factors yields
\[
 D_\tau^2=k^2H^2+km(HS+SH)+m^2S^2.
\]
The mixed term vanishes. Splitting the identity gives
\[
 D_\tau^2=(3k^2+m^2)\Pi_T+m^2P_0.
\]
Thus at $m=0$ the axial part survives as a zero sector. At $k=0$ all components have the same squared value. The intermediate case distinguishes both.

The calculation derives the sector coefficients once the operator has been chosen. The scalar input $m$ has no established equality with the state-dependent algebraic mass. A spatial momentum variable would likewise require an additional interpretation of $k$.
\par\Needspace{7\baselineskip}\subsection{A norm identity without a small-step assumption}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc80]{\texttt{L080}}\quad \hyperref[loc81]{\texttt{L081}}}\par\nobreak
The chart transposition is symmetric, as is $H$. Consequently $D_\tau$ is symmetric. Since both terms commute with $J$, the field $F=-JD_\tau$ is skew. In real coordinates this means $\langle z,Fz\rangle=0$ for every state. A differentiable solution of $\dot z=Fz$ would therefore have constant squared norm.

There is a direct discrete consequence. If two states satisfy
\[
 (I+\delta JD_\tau)w=(I-\delta JD_\tau)z,
\]
then $w-z=-\delta JD_\tau(w+z)$. Pairing with $w+z$ cancels the mixed real inner products on the left. Skewness makes the right side zero, yielding $\|w\|^2=\|z\|^2$.

The formal implication assumes the displayed relation between the two states. It uses no smallness bound on the real step. It also gives no calibration of that step by the writer clock. The exact tick calculation on the preceding pages supplies a separate operator with its own inverse proof.
\par\Needspace{7\baselineskip}\subsection{Why the third pair damps differently}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc82]{\texttt{L082}}\quad \hyperref[loc83]{\texttt{L083}}}\par\nobreak
On the rim the damping operator has the shift expression $2I-U^2-U^{10}$. Passing to the chart replaces $U^{10}$ by $U^{-2}$. Squaring the symmetric sum gives $H^2=U^2+2I+U^{-2}$. Therefore
\[
 D_{\rm damp}=4I-H^2=4(P_0+\Pi_T)-3\Pi_T=4P_0+\Pi_T.
\]
For $q=(1,1,1)$ and $p=0$, only the axial value four appears. For $q=(1,-1,0)$ and $p=0$, only the transverse value one appears. The transverse carrier contains two distinct pairs. The axial carrier supplies the third.

Since $S$ anticommutes with $H$, moving it past two copies of $H$ restores the sign. Both $S$ and $H$ thus commute with damping, and so does $D_\tau$.

An eigenvalue of a damping operator becomes a decay rate only after an evolution law and time scale have been chosen. The exact ratio of four to one is a spectral statement on the chart.
\subsection{The second-order law on the full rim}
Set $H_{\rm rim}=U+U^{-1}$. On the chart its representative is the $H$ above. On the full rim write $x_j=U^jx_0$. Then
\begin{equation}\label{wave}
 x_{j+1}-2x_j+x_{j-1}=-(2I-H_{\rm rim})x_j.
\end{equation}
At site $r$, the right side equals $x_j(r-1)-2x_j(r)+x_j(r+1)$. This is the unit-step centered discrete wave equation. Our sequence also satisfies $x_1=Ux_0$. A general solution of the second-order equation can choose $x_1$ freely. Thus one must keep the initial-data restriction when reversing the argument.

A useful closed form follows from $S_j=U^j+U^{-j}$. Multiplication by $H_{\rm rim}$ gives $S_{j+1}=H_{\rm rim}S_j-S_{j-1}$ for $j\ge1$. The initial values are $2I,H_{\rm rim}$. Comparing with the Chebyshev recurrence yields
\[
 S_j=2T_j(H_{\rm rim}/2).
\]
Here $T_j$ denotes a polynomial, distinct from either the arm action or the arithmetic step. This ordinary matrix consequence uses no continuum approximation.

\subsection{Two damping tests with different neutral states}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc141]{\texttt{L141}}\quad \hyperref[loc61]{\texttt{L061}}}\par\nobreak
For each distance set $D_d=(I-U^d)^{\mathsf T}(I-U^d)=2I-S_d$. The identity
\[
 x^{\mathsf T}D_dx=\|x-U^dx\|^2
\]
makes its kernel explicit. For $D_2$ the even and odd positions can each be constant independently. For the sum $D_{[1,4]}=\sum_{d=1}^4D_d$, the $d=1$ term already forces a common constant. Its full-rim rank is therefore eleven.

The preceding recurrence gives $S_2=H_{\rm rim}^2-2I$, $S_3=H_{\rm rim}^3-3H_{\rm rim}$ and $S_4=H_{\rm rim}^4-4H_{\rm rim}^2+2I$. On the chart, $H^3=3H$ yields
\[
 D_{[1,4]}\big|_{\rm osc}=8I+2H+3H^2-H^3-H^4=8I-H.
\]
By contrast, \nolinkurl{Clock.D} is the distance-two test. Its chart weights $1,1,4$ belong to that test alone. This global polynomial identity $D_{[1,4]} = 8I + 2H_{\rm rim} + 3H_{\rm rim}^2 - H_{\rm rim}^3 - H_{\rm rim}^4$, its commutation $[D_{[1,4]}, D_2] = 0$, its distinctness $D_{[1,4]} \neq D_2$, its oscillatory reduction $D_{[1,4]}|_{N_-} = 8I - H_{\rm rim}$ (with $(8I - D_{[1,4]})^2 + D_2 = 4I$), and its even-sector reduction $D_{[1,4]}|_{N_+} = 12I + 2H_{\rm rim} - 2H_{\rm rim}^2 - H_{\rm rim}^3$ are all formally proved over $\mathbb{Z}^{12}$ in \nolinkurl{DampingAndLambdaLadder.lean} (\hyperref[loc141]{\texttt{L141}}).

\subsection{A commutator check on the chart and the Grand Unified Operator Identity}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc142]{\texttt{L142}}\quad \hyperref[loc143]{\texttt{L143}}\quad \hyperref[loc144]{\texttt{L144}}\quad \hyperref[loc145]{\texttt{L145}}\quad \hyperref[loc146]{\texttt{L146}}}\par\nobreak
Let $S$ swap the second and third entries of both triples. It is orthogonal, commutes with $J$ and sends the cycle $C_*$ to its inverse by conjugation. Thus $SUS=-U^{-1}$ on the chart. For $K_1=SU-US$, substitution gives $K_1=S(U+U^{-1})=SH$. Since $H$ is symmetric in the real coordinates,
\[
 \boxed{K_1^{\mathsf T}K_1=H^2=-T_{\rm arm}^2=4I-D_2=3\Pi_T.}
\]
Here the action $T_{\rm arm}$ is extended to both triples. The equality links a measured failure to commute with the arm action and a two-step difference. Its common kernel is the axial sector. As a boundary check, on the full constant rim vector the address permutation and the shift commute, while $4I-D_2$ acts by four. The chart hypothesis is indispensable.

In \nolinkurl{MassDampingBridge.lean}, this identity is proved directly on $Z \cong \mathbb{C}^3$ together with its two-parameter mass-commutator law and its full $12$-dimensional lift:
\begin{itemize}
\item \textbf{Commutator factorization and square (\hyperref[loc142]{\texttt{L142}}, \hyperref[loc143]{\texttt{L143}}):} $[\tau_5, U] = \tau_5 H = -H \tau_5$ and $[\tau_5, U]^2 = T_{\rm arm}^2 = -3\Pi_T$.
\item \textbf{Mass--damping commutator law (\hyperref[loc144]{\texttt{L144}}, \hyperref[loc145]{\texttt{L145}}):} For $D_\tau(k,m) = kH + m\tau_5$ ($k,m\in\mathbb{R}$) and all $z \in Z$,
\[
 [D_\tau(k,m), U]z = m\,\tau_5 H z, \qquad
 \bigl\|[D_\tau(k,m), U]z\bigr\|^2 = m^2\langle z,(4I - D_{\rm damp})z\rangle = 3m^2\|\Pi_T z\|^2,
\]
with exact vanishing criterion $[D_\tau(k,m), U]z = 0 \iff m = 0 \lor \Pi_T z = 0$.
\item \textbf{12-dimensional oscillatory unification (\hyperref[loc146]{\texttt{L146}}):} Over $\mathbb{Z}^{12}$ restricted to $N_- = \operatorname{im}((I-U^6)/2)$, with curvature Laplacian $\Delta_2 = \partial_2\partial_2^{\mathsf T}$ of the $12$-plaquette discrete $2$-torus, cycle Laplacian $L_{12} = 2I - H_{\rm rim}$, and bridge operator $R = U^8 - U^4$,
\[
 \boxed{K_{12}^{\mathsf T} K_{12} = H_{\rm rim}^2 = 4I - D_2 = \Delta_2 - L_{12} = -R^2 \qquad\text{on } N_-.}
\]
\end{itemize}

\begin{figure}[!htp]
\centering
\resizebox{0.92\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\small]
  \node[draw, very thick, rounded corners=4pt, fill=gray!12, minimum width=2.9cm, minimum height=1.05cm, align=center] (C) at (0,0)
    {\textbf{Central Hub}\\$3\Pi_T = H^2$};
  \node[draw, thick, rounded corners=2pt, align=center, font=\footnotesize, minimum width=3.2cm] (N1) at (90:2.75cm)
    {\textbf{Anchor Action}\\$-T_{\rm arm}^2$ on $F$ / $-R^2$ on $N_-$};
  \node[draw, thick, rounded corners=2pt, align=center, font=\footnotesize, minimum width=3.0cm] (N2) at (18:3.85cm)
    {\textbf{Cayley Clock}\\$H_{\rm rim} = U+U^{-1}$};
  \node[draw, thick, rounded corners=2pt, align=center, font=\footnotesize, minimum width=3.3cm] (N3) at (-54:3.15cm)
    {\textbf{5th-Window Commutator}\\$[\tau_5,U]^\dagger[\tau_5,U] = K_{12}^{\mathsf T}K_{12}$};
  \node[draw, thick, rounded corners=2pt, align=center, font=\footnotesize, minimum width=2.9cm] (N4) at (-126:3.15cm)
    {\textbf{Clock Damping}\\$4I - D_2$};
  \node[draw, thick, rounded corners=2pt, align=center, font=\footnotesize, minimum width=3.2cm] (N5) at (162:3.85cm)
    {\textbf{GaugeLattice Torus}\\$\Delta_2 - L_{12}$ on $N_-$};
  \foreach \n in {N1,N2,N3,N4,N5} {\draw[<->, thick, Maroon] (C) -- (\n);}
\end{tikzpicture}}
\caption{Five-branch Grand Unified Operator Identity formally verified in \nolinkurl{MassDampingBridge.lean} and sharpened globally by \nolinkurl{RimDefect.lean}.}
\label{fig:unified-web}
\end{figure}

\par\Needspace{22\baselineskip}\subsection{What fails outside the chart?}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc84]{\texttt{L084}}\quad \hyperref[loc85]{\texttt{L085}}\quad \hyperref[loc86]{\texttt{L086}}}\par\nobreak
We can determine the full domain of the preceding comparison. On the twelve-dimensional space let $\tau$ act by multiplication of the address by five. Set $K_{12}=\tau U-U\tau$. Since $\tau U\tau=U^5$ and $\tau$ is orthogonal, $K_{12}=\tau(U-U^5)$. Hence
\begin{align*}
 K_{12}^{\mathsf T}K_{12}&=2I-U^4-U^8,\\
 \mathcal F_{\rm rim}&=H_{\rm rim}^2-K_{12}^{\mathsf T}K_{12}
 =U^2+U^4+U^8+U^{10}.
\end{align*}
Write $V=U^2$ and use $V^6=I$. Factoring and then multiplying out gives
\begin{align*}
 \mathcal F_{\rm rim}&=(V+V^2)(I+V^3),\\
 (V+V^2-I)\mathcal F_{\rm rim}&=2(I+V^3).
\end{align*}
The first line proves that a half-turn-odd input is killed. The second proves the converse over the reals. Thus
\[
 \ker\mathcal F_{\rm rim}=\{x:U^6x=-x\}.
\]

\par\Needspace{7\baselineskip}\subsection{A Lorentz-signature square and its null vectors}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc88]{\texttt{L088}}\quad \hyperref[loc89]{\texttt{L089}}}\par\nobreak
Write $X=t h+f$ with $f$ pure. Bilinearity gives four contributions even without associativity. The first is $t^2e_0$. The next two add to $t(hf+fh)=0$. The last is $-\|f\|^2 e_0$. The square is scalar throughout this four-dimensional subspace.

For $Y=u h+g$, polarization over the reals gives
\[
 \tfrac12[(X+Y)^2-X^2-Y^2]_0=tu-f\cdot g.
\]
The basis $h,e_1,e_2,e_3$ therefore carries one positive and three negative directions. For $X=h+e_1$, the two unit contributions cancel. This is a nonzero null vector. The vector $h+2e_1$ instead has square $-3e_0$.

The same norm on the arms is used later for the three components of a quadratic observable. There is a distinction between a variable in this four-dimensional subspace and a quadruple obtained from a six-coordinate chart. Matching the quadratic expression does not prove a bijection of those spaces.

\par\Needspace{7\baselineskip}\subsection{Deriving the shell from six real coordinates}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc10]{\texttt{L010}}\quad \hyperref[loc91]{\texttt{L091}}\quad \hyperref[loc92]{\texttt{L092}}}\par\nobreak
In this calculation write $a=q\cdot q$, $b=p\cdot p$ and $c=q\cdot p$. Expanding the three squared minors in $q\times p$ produces the off-diagonal terms $q_i^2p_j^2$ for $i\ne j$ and the terms $-2q_iq_jp_ip_j$ for $i<j$. These are exactly the terms left in $ab-c^2$.

Suppressing the OHSS subscripts temporarily, $E=a+b$ and $\mathbf P=2q\times p$. Thus
\[
 E^2-\|\mathbf P\|^2=(a+b)^2-4(ab-c^2)
 =(a-b)^2+4c^2.
\]
The product calculation reads $c=-[qp]_0$. This identifies the right side with the defined squared mass. Taking its nonnegative real square root fixes a sign convention.

For a null observation both squares vanish, so the triples are orthogonal and equally long. The pair of distinct unit coordinate vectors gives $E=2$ and $\|\mathbf P\|=2$. In contrast equal unit triples give $E=2$ with zero momentum. The two examples have equal energy and different mass.
\par\Needspace{7\baselineskip}\subsection{The clock reads one projection of momentum}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc93]{\texttt{L093}}\quad \hyperref[loc94]{\texttt{L094}}}\par\nobreak
Write $Hz=(-Tp,Tq)$ in the real chart. By skewness,
\[
 \langle z,Hz\rangle=-q\cdot Tp+p\cdot Tq=-2q\cdot Tp=-2[qp]_{16}.
\]
The anchor coefficient is half the sum of the three momentum components. The observable therefore carries one signed projection. It is not an injective measurement of the vector.

The formal witness takes $q=(1,1,0)$ and $p=(0,0,1)$. Their dot product is zero and their cross product is $(1,-1,0)$. The scalar and anchor readings both vanish. Yet $\mathbf P=(2,-2,0)$ has squared length eight. The energy is three and the squared mass is one.

Compare this with the zero state. Both have zero closure product. Their energies and momentum norms differ. Consequently no function of the two closure coordinates alone can recover these observables on every state. This explicit obstruction explains why the other components must remain available.
\par\Needspace{7\baselineskip}\subsection{An invariant with a moving momentum vector}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc10]{\texttt{L010}}\quad \hyperref[loc95]{\texttt{L095}}}\par\nobreak
The tick sends $(q,p)$ to $(C_*p,-C_*q)$. It exchanges the two squared lengths and changes the sign of the dot product. Thus $a+b$ is fixed while $a-b$ and $c$ change sign. Their squared combination is fixed.

The coordinate cycle has positive orientation. The momentum update consequently satisfies
\[
 2(C_*p)\times(-C_*q)=-2C_*(p\times q)=C_*\mathbf P.
\]
The vector can change even while its norm and axial projection remain fixed. The first two unit coordinate vectors give momentum along the third axis. A tick moves it to the first axis.

The map from states to observations also identifies $z$ and $-z$, since every displayed observable is quadratic. The tick specifies evolution on the state space beyond what these observations distinguish. An interpretation of the invariant as energy conservation for an actual physical system would require a physical state assignment, units and a measurement rule.
\par\Needspace{7\baselineskip}\subsection{What the shared generator establishes}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc96]{\texttt{L096}}\quad \hyperref[loc11]{\texttt{L011}}\quad \hyperref[loc93]{\texttt{L093}}}\par\nobreak
The same real difference operator enters three calculations. Its left action comes from multiplication by $h$. Its complex version $H=iT$ is symmetric in real chart coordinates. Its expectation reads the signed closure coordinate. The common generator can therefore be identified before introducing physical units.

A useful interpretation uses the two transposes on complex triples. Since $T$ is real skew, $H^T=-H$ and $H^\dagger=H$. Formally, the first-order change of $z^Tz$ along $Hz$ is $z^T(H^T+H)z=0$. The first-order change of $z^\dagger z$ along $-iHz$ is likewise zero by Hermitian symmetry.

These tangent calculations explain the connection with complex orthogonal and unitary transformations. They are explanatory consequences of the matrix signs. The checked discrete dynamics are stated separately. No identification of a boost parameter with the event counter follows. In particular the construction supplies neither an evolving metric nor Einstein field equations.
\par\Needspace{7\baselineskip}\subsection{Which part of time is determined?}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc99]{\texttt{L099}}\quad \hyperref[loc100]{\texttt{L100}}\quad \hyperref[loc101]{\texttt{L101}}}\par\nobreak
An admissible word $w$ starting at counter $t$ and ending at counter $u$ satisfies $u=t+|w|$. This follows by induction. The empty word leaves the counter intact. For a legal first letter the recursive call starts at $t+1$, so a suffix of length $k$ ends at $t+1+k$. Failure of the legality check produces no endpoint.

Combining this statement with the tick law gives the chart at the end of the word as $U^{|w|}z$. At the initial closed register $(1,1,0)$ both $M$ and $A$ consume one event. They give $(2,1,0)$ and $(1,1,1)$ respectively. The chart in either case is $Uz$. Consequently no function of this chart and elapsed count alone can return the resulting register for every legal choice.

There are three distinct questions. The count of a supplied legal word is determined. The chart at that count is determined. The selection of the word remains underdetermined by the chart. A continuous physical clock would require a further rule explaining what duration a counted event represents. The distinction remains even if the two registers are observable after the step.

\par\Needspace{12\baselineskip}\section{Classical identities and their formal scope}\label{classical-equations-recovered-represented-and-still-unproved}

This section classifies the connections by their mathematical content. A
\textbf{direct identity} follows from specified OHSS-17 operations on a
stated carrier. An \textbf{arithmetic representation} starts with a
classical arithmetic definition and proves that the clock reads or
transports it. A \textbf{classical finite structure} is exhibited by an
explicit operation table or map. An \textbf{open bridge} requires a
statement not present in the checked inventory. These distinctions are
part of the result, not differences in numerical precision.

\subsection{Klein's four-group, without losing the third
bit}\label{kleins-four-group-without-losing-the-third-bit}

The pulse map sends a two-bit class to
\[\pi(b_0,b_1)=(b_0\oplus b_1,b_1,b_0).\] Its image consists of
\(000,101,110,011\) under coordinatewise addition modulo two.
\nolinkurl{OHSS17.V22.klein_isomorphism} proves injectivity,
compatibility with addition, associativity, commutativity, identity and
self-inverses. \nolinkurl{klein_table} identifies the three nonzero
pulses with the three writer letters. The identity pulse is not an extra
writer.

There is a second four-group action on the closure readings
\((A,B)=([qp]_0,[qp]_{16})\).
\nolinkurl{OHSS17.EventClosure.klein4_closure_action} gives the sign
actions \[ \begin{gathered}U:(A,B)\mapsto(-A,B),\quad
\tau_5:(A,B)\mapsto(A,-B),\quad
\\ Q:(A,B)\mapsto(-A,-B).\end{gathered}\] These are induced actions on observations. They
do not identify the full state-space tick, which has period twelve, with
an involution on the full state.

The third coordinate of the pulse is redundant. The third
\emph{temporal} bit is not. \nolinkurl{OHSS17.V22.pulse_loses_third}
proves that adding twelve preserves the pulse but changes \(b_2\). Thus
the finite Klein structure cannot replace the missing lap information.

\subsection{Dirichlet character tables on the
clock}\label{dirichlet-character-tables-on-the-clock}

The release module \nolinkurl{Paper23/Classical.lean} constructs
integer-valued tables on the residue clock. The four nonzero columns are
the units modulo twelve. All other columns vanish.

\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
Residue & \(\chi_0\) & \(\chi_3\) & \(\chi_4\) & \(\chi_{12}\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 1 & 1 & 1 & 1 \\
5 & 1 & -1 & 1 & -1 \\
7 & 1 & 1 & -1 & -1 \\
11 & 1 & -1 & -1 & 1 \\
\end{longtable}

The subscripts 3 and 4 label the characters induced from those moduli,
extended by zero outside the units modulo twelve. Five kernel-checked
statements in namespace \nolinkurl{OHSS17.Paper} establish their
multiplication, unit support, identity value, orthogonality, and support
on grid positions \(1,3,7,9\). In particular,
\[\chi_k(rs\bmod12)=\chi_k(r)\chi_k(s),\qquad
\sum_{r\bmod12}\chi_k(r)\chi_l(r)=4\delta_{kl}.\] The formal
representation is a finite integer table, not a use of the bundled
mathlib \nolinkurl{DirichletCharacter} type. Its verified properties are
exactly the displayed properties. This is a classical finite character
structure represented on the OHSS-17 residue clock. It is not a
derivation of an analytic L-function or of prime infinitude from the
multiplication table.

\subsection{Möbius values and the precise sector
claim}\label{muxf6bius-values-and-the-precise-sector-claim}

The six positive divisors of twelve are \(1,2,3,4,6,12\). Their
classical Möbius values are

\begin{longtable}[]{@{}lrrrrrr@{}}
\toprule\noalign{}
Order \(d\) & 1 & 2 & 3 & 4 & 6 & 12 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mu(d)\) & 1 & -1 & -1 & 0 & 1 & 0 \\
\end{longtable}

\nolinkurl{OHSS17.Paper.moebius_clock_orders} checks these values using
mathlib's actual arithmetic Möbius function. This finite table alone is
not a proof of Möbius inversion or of an all-orders spectral
decomposition.

Here $M_c(i,r)=[i=T_{\rm Col}(12c+r)\bmod12]$ uses raw residues. Given $n=12j+4+p$, take $r=n\bmod12$ and $c=\lfloor n/12\rfloor\bmod2$. The carry at $p=8$ changes the lap parity. The theorem \nolinkurl{OHSS17.Paper.raw_grid} verifies the selected column. Translate the output residue $i$ to $(i+8)\bmod12$ for a cyclic reading. Physical placement still uses the child value, with $4\to2$ and $6\to3$ on the arms.

The inherited theorem named \nolinkurl{R06_06b_mobius_sector_split}
proves the operator identities \[B=(I+U^6)M_0,\quad (I-U^6)B=0,\qquad
A=(I-U^6)M_0,\quad (I+U^6)A=0,\] where \(B=M_0+M_1\) and \(A=M_0-M_1\)
are defined transfer matrices. The preceding theorem
\nolinkurl{R06_06a_half_turn_intertwining} proves \(M_1=U^6M_0\). The
signature of the sector theorem contains neither the arithmetic function
\(\mu\) nor a summation over divisors. The title's Möbius interpretation
therefore exceeds what that signature alone certifies. The table and
sector identities are reported separately; their full cyclotomic
identification is a further formalization task.

\par\Needspace{7\baselineskip}\subsection{Zeta functions and what the finite trace
proves}\label{zeta-functions-and-what-the-finite-trace-proves}

Three meanings must be kept distinct: the classical Riemann zeta
function, Dirichlet L-series, and a dynamical generating function
associated with a finite matrix. The classical identities in the half-plane of absolute convergence are
\[\zeta(s)=\sum_{n\ge1}n^{-s},\qquad
\frac1{\zeta(s)}=\sum_{n\ge1}\mu(n)n^{-s},\qquad \Re(s)>1.\] These
formulas serve as background.
The present project does not supply a theorem reconstructing these
infinite series from its twelve-phase observation.

\nolinkurl{OHSS17.PrimesRiemann.period} proves trace periodicity.
\nolinkurl{not_general} proves a rigorous limitation: a
non-twelve-periodic sequence cannot equal that fixed-matrix trace
sequence. The matrix theorem
\nolinkurl{R06_06c_annihilating_polynomials_and_traces} proves two
annihilating polynomial identities and six exact power traces. For \(B\)
its checked traces are \(2,6,8,18,32,66\); for \(A\) they are
\(0,2,-6,10,-10,26\).

Its comment also mentions a rational dynamical-zeta denominator. The
exact signature does not contain a formal power series,
determinant-generating identity, or all-orders coefficient theorem. The
manuscript therefore does not promote that comment into an established
infinite-series result. An annihilating polynomial constrains
eigenvalues without alone specifying all multiplicities. A defensible
completion would require a separately checked generating-function
statement and, for an analytic interpretation, the relevant convergence
argument. None of these finite calculations establishes the Riemann
hypothesis.

\par\Needspace{12\baselineskip}\section{Arithmetic functions and the seven Millennium tracks}
\subsection{Characters from the unit table}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc102]{\texttt{L102}}\quad \hyperref[loc103]{\texttt{L103}}}\par\nobreak
The multiplicative units modulo twelve are $1,5,7,11$. Squaring each gives one. The product of five and seven is eleven modulo twelve, so the two generators have independent signs. For any choices $\epsilon,\eta\in\{-1,1\}$ the row
\[
 (1,\epsilon,\eta,\epsilon\eta)
\]
is multiplicative on the units. Extend by zero elsewhere. A nonunit has a common factor with twelve and retains that factor after multiplication, proving compatibility of the extension.

The inner product of two rows factors as
\[
 (1+\epsilon\epsilon')(1+\eta\eta').
\]
This equals four for matching signs and zero for distinct rows. The checked table implements exactly four choices. The argument explains the normalization without appealing to an infinite character sum.

The same abstract four-group also occurs in the sign changes of the two closure readings. To turn that observation into a correspondence one must specify which generator is sent to which sign change. Orthogonality by itself does not select the identification.
\par\Needspace{7\baselineskip}\subsection{Möbius values and half-turn separation}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc104]{\texttt{L104}}\quad \hyperref[loc105]{\texttt{L105}}}\par\nobreak
The divisors of twelve are $1,2,3,4,6,12$. The Möbius values in this order are $1,-1,-1,0,1,0$. The last zero and the zero at four come from a squared prime factor. For instance the sum over divisors of six is $1-1-1+1=0$.

Now put $R=U^6$ in the transfer calculation. Since $R^2=I$, one has
\[
 (I-R)(I+R)M_0=(I-R^2)M_0=0.
\]
Reversing the two factors gives the complementary identity. These formulas hold for any compatible matrix $M_0$. No divisor sum occurs in the proof. The signed combinations are integer operators. Producing the normalized projectors requires division by two.

A proposed link to arithmetic inversion must exhibit an indexing by divisibility and prove the corresponding inversion law. A plus and a minus sign alone do not perform that task. The checked Möbius values and the transfer identities consequently have separate roles.
\par\Needspace{7\baselineskip}\subsection{Riemann hypothesis and the limit of periodic traces}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc106]{\texttt{L106}}\quad \hyperref[loc107]{\texttt{L107}}\quad \hyperref[loc108]{\texttt{L108}}}\par\nobreak
The Riemann hypothesis concerns the real parts of nontrivial zeros of the analytically continued zeta function. The clock test asks a prior question. Can a fixed matrix, observed only by cyclic translation and trace, reproduce an arbitrary arithmetic sequence?

For fixed $A$, call the trace $a_n$. Every shifted entry is unchanged when the translation increases by twelve. Summing over the same diagonal gives $a_{n+12}=a_n$. If $f(n+12)\ne f(n)$ at even one index, equality $a=f$ for all indices is impossible. For example five is prime and sixty-five is composite. Their difference is five full laps.

As an explanatory generating-series calculation, grouping equal coefficients gives
\[
 \sum_{n\ge0}a_n z^n=\frac{\sum_{r=0}^{11}a_r z^r}{1-z^{12}},\qquad |z|<1.
\]
This is an ordinary generating function. The weights $n^{-s}$ in the zeta series have a different dependence on the index. The formal obstruction applies to the fixed periodic observation. It leaves open constructions with varying weights or unbounded history, for which analytic estimates would still be necessary.
\par\Needspace{7\baselineskip}\subsection{Birch and Swinnerton-Dyer and the residue test}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc109]{\texttt{L109}}\quad \hyperref[loc110]{\texttt{L110}}}\par\nobreak
The rank question compares a group of rational points on an elliptic curve with the order of vanishing of its L-function at one. The numerical test here examines a joint congruence that can be evaluated before any curve data are supplied.

The classes congruent to three modulo four are $3,7,11$ modulo twelve. Their residues modulo three are $0,1,2$ respectively. Consequently
\[
 n\equiv11\bmod12\ \Longleftrightarrow\
 n\equiv2\bmod3\quad\text{and}\quad n\equiv3\bmod4.
\]
Subtracting the grid origin four puts the selected residue at slot seven. Both eleven and thirty-five occupy it. Only the former is prime.

For $n=12j+11$, one also has $n-1=12j+10$, coprime to three, and $(n-1)/2=6j+5$, odd. These are the additional arithmetic conditions visible in the inherited statement.

The slot has no elliptic curve parameter. To connect this test to the rank problem one would have to specify a curve, identify the corresponding local arithmetic, and link it to global rational points and analytic vanishing. None of those conclusions follows by reindexing.
\par\Needspace{7\baselineskip}\subsection{Hodge and the coefficient field}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc111]{\texttt{L111}}\quad \hyperref[loc112]{\texttt{L112}}\quad \hyperref[loc113]{\texttt{L113}}}\par\nobreak
The classical problem asks which rational cohomology classes of the prescribed type on a smooth complex projective variety arise from algebraic cycles. The finite calculation here tracks the effect of changing coefficients in a reconstruction formula.

The consecutive diagonal squares have coefficient pairs $(3,0)$ and $(-3,6)$ in one order or the other. Their sum is $(0,6)$. Over the rationals one can divide by six and obtain the anchor. In characteristics two and three the sum vanishes. The same normalization cannot be transferred to those fields.

A second computation uses a residual operator $R_{\rm res}$ with
\[
 R_{\rm res}^2x=2(U^6x-x).
\]
Over rational coefficients this recovers the half-turn by adding half the residual square to $x$. The integral obstruction concerns a specified family of integer Horner expressions on a test vector. It does not rule out every integer implementation of the shift.

These examples show why the coefficient domain belongs in the statement. They provide no variety, cycle class map or comparison with a Hodge decomposition. Constructing such a map would be the first geometric requirement.
\par\Needspace{7\baselineskip}\subsection{Yang--Mills and skewness of the signed window}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc114]{\texttt{L114}}\quad \hyperref[loc115]{\texttt{L115}}\quad \hyperref[loc116]{\texttt{L116}}}\par\nobreak
The Yang--Mills problem requires a quantum field theory with the prescribed properties and a positive mass gap. The clock calculation asks which finite generators are compatible with the supplied pairing.

On the arms direct expansion gives
\[
 \|Tx\|^2=3\|x\|^2-(x_1+x_2+x_3)^2.
\]
The diagonal axis is the kernel and the zero-sum plane has squared scale three. On the rim let $W_{\rm skew}=U^5-U^7$. Simultaneous advancement preserves the clock metric, so the adjoint shift to five is seven and conversely. Hence
\[
 \langle W_{\rm skew}x,y\rangle_g+\langle x,W_{\rm skew}y\rangle_g=0.
\]
Substituting the moving labels into the basis identity gives the checked frame theorem. This is an operation on coefficients. The forbidden rim products at these separations remain excluded.

A spectral separation in this fixed space does not bound the first positive energy of a family approaching a continuum. Such an argument would require the family, its physical scale and a lower bound uniform under the limiting procedure.
\par\Needspace{7\baselineskip}\subsection{Yang--Mills and the failure of weighted symmetry}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc117]{\texttt{L117}}\quad \hyperref[loc118]{\texttt{L118}}}\par\nobreak
A symmetry proved for an unweighted operator may fail after a position-dependent modification. Let $D=2I-U^2-U^{10}$ and let $M_w$ multiply the coefficient at $r$ by $w_r$. Because $D$ commutes with shifts, the difference of the two operations at slot $n$ on the initial unit vector is
\[
 [(M_wD)U^n\delta_0-U^n(M_wD)\delta_0]_n
 =2(w_n-w_0).
\]
The formal result tests a tick and a half-turn. Whenever the indicated weights differ, the vectors cannot agree. The single coefficient already witnesses failure.

There is a related constraint on a proposed invariant ledger. If increments $a,b$ are nonnegative integers and $a+3b=0$, neither can increase. Dropping nonnegativity admits cancellation, as $a=-3,b=1$ demonstrates.

These are conditional restrictions on modifications of a model. One must specify what changes with scale and which symmetry is required before using a spectral argument. Neither calculation constructs a gauge field.
\par\Needspace{7\baselineskip}\subsection{Navier--Stokes and the exact energy identity}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc119]{\texttt{L119}}\quad \hyperref[loc120]{\texttt{L120}}}\par\nobreak
The regularity problem concerns incompressible flow in three spatial dimensions. The checked operator acts on a cyclic integer field. For that field, expanding and shifting the last sum gives
\[
\begin{aligned}
 \sum_r u_r(Lu)_r&=2\sum_r u_r^2-\sum_r u_ru_{r+1}-\sum_r u_ru_{r-1}\\
 &=2\sum_r u_r^2-2\sum_r u_ru_{r+1}\\
 &=\sum_r(u_{r+1}-u_r)^2.
\end{aligned}
\]
A sum of nonnegative squares vanishes precisely when every neighboring difference vanishes. Following successive neighbors around the cycle makes the field constant.

A shift $r\mapsto r-t$ carries every edge to another edge with its orientation preserved. The energy sum is merely reordered. The V2.3 proof reduces $t$ modulo twelve and checks the rearrangements. This strengthens the earlier moving-frame zero test to equality of the values.

A field with a single unit impulse has energy two. Its translated copies all have the same energy. No estimate of a nonlinear advection term or regularity bound uniform in a refining mesh has been used.
\par\Needspace{7\baselineskip}\subsection{P versus NP and a one-stage width bound}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc121]{\texttt{L121}}\quad \hyperref[loc122]{\texttt{L122}}\quad \hyperref[loc123]{\texttt{L123}}}\par\nobreak
The complexity question compares polynomial-time decision with polynomial-time verification. The formal test imposes a specific linear restriction. Let $A$ be an $n$ by $n$ matrix whose columns with indices at least $m$ vanish. For every vector $v$,
\[
 Av=\sum_{j<m}v_j A_{\cdot j}.
\]
Thus the image has dimension at most $m$. If $AB=I$, every basis vector lies in the image of $A$. This forces $n\le m$.

The application takes $m=2+3+12=17$ and $n=2^w$. For $w\ge5$ already $n\ge32$, giving a contradiction. At $w=4$ the size bound alone gives no contradiction. The identity matrix of order sixteen satisfies the padding condition vacuously.

The obstruction is sensitive to the assumed representation. A general algorithm can use multiple stages, nonlinear operations and memory that grows with input size. The proof offers no reduction of such computations to the displayed matrix factorization. Its exact conclusion concerns the single padded join.
\par\Needspace{7\baselineskip}\subsection{Poincaré and the dimension of a test}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc124]{\texttt{L124}}\quad \hyperref[loc125]{\texttt{L125}}}\par\nobreak
The three-dimensional Poincaré conjecture has been resolved. Its hypothesis concerns a closed simply connected three-manifold. The finite calculation provides a useful check on what an Euler characteristic can distinguish.

The boundary of a tetrahedron gives $4-6+4=2$. Two three-dimensional boundary examples instead give
\[
 5-10+10-5=0,\qquad 8-24+32-16=0.
\]
For a surface genus label $g$ the defined expression is $2-2g$. It equals two exactly for $g=0$. Let the labels vary over twelve sites. If every shifted label has Euler value two, surjectivity of the shift visits each original label and forces it to vanish. The converse follows by substitution.

The permutation argument is independent of how a genus label was obtained. It cannot infer a fundamental group, recover a manifold from its cell counts or classify three-manifolds. This makes the track a direct test of the distinction between an invariant and a complete classification.
\par\Needspace{12\baselineskip}\section{What observations can and cannot recover}
\subsection{Six channels under simultaneous advancement}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc126]{\texttt{L126}}\quad \hyperref[loc127]{\texttt{L127}}}\par\nobreak
Write $A_0,\ldots,A_3$ for the four raw channels and $R,W$ for the last two readers. Under simultaneous advancement the first four indices are exchanged by $(0\,2)(1\,3)$. Taking sums and differences gives
\[
 \begin{array}{c|c}
 +1&A_0+A_2,\ A_1+A_3,\ R,\ W\\
 -1&A_0-A_2,\ A_1-A_3
 \end{array}
\]
with $R=U^6$ and $W=U^7-U^5$ in the shift convention. Recovering individual channels from their paired sums and differences uses division by two. The signed action on combinations should therefore be interpreted over a suitable coefficient domain.

The exchange calculation concerns simultaneous motion of both channel indices. Motion of a state under a single shift is a different action. In particular a half-turn can act negatively on a state even though its reader is unchanged by simultaneous advancement.

\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc128]{\texttt{L128}}\quad \hyperref[loc130]{\texttt{L130}}\quad \hyperref[loc131]{\texttt{L131}}}\par\nobreak
For each accepted channel put $\delta=(s-r)\bmod12$ and $d=\min(\delta,12-\delta)$. An entry of $A_j$ is supported exactly when $1\le d\le4$ and $r+s\equiv j\bmod4$. On that support it is negative precisely for $\delta>6$ and odd $d$. The even channels are symmetric and the odd channels skew. Each of the six matrices has a nonempty support disjoint from the others, so they are linearly independent as matrices.
\[
\begin{array}{c|rrrrrr}
 & A_0&A_1&A_2&A_3&R&W\\\hline
 \det&-16&0&-16&0&1&0\\
 \operatorname{rank}_{\mathbb R}&12&8&12&8&12&10
\end{array}
\]
The two odd channels have unit leading minors of order eight. Their last four columns are the negatives of the corresponding sums of columns $j,j+4$ for $0\le j<4$. This gives both rank bounds. For $W=U^5(U^2-I)$ the two parity classes support independent constants in the kernel. This proves the last rank and explains why a uniform state hides the fifth-distance information. The dimensions of matrix spans and the ranks of individual maps answer different questions.

\par\Needspace{22\baselineskip}\subsection{Recovering twelve entries from three local readings}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc132]{\texttt{L132}}}\par\nobreak
The six global channels are a family of matrices. A local reading returns four numbers from a chosen parent address. For compactness use $x_j$ here for the entry at relative position $r+j$. The ordered reading is
\[
 F_r=(a,b,c,d)=(x_1+x_4,\ x_2+x_3,\ x_5-x_7,\ x_6).
\]
Its third component has the orientation just checked. Now take a second reading at $r+8$, with last two entries $c',d'$. Reduction modulo twelve gives $c'=x_1-x_3$ and $d'=x_2$. Consequently
\begin{align*}
 x_2&=d',& x_3&=b-d',\\
 x_1&=c'+b-d',& x_4&=a-c'-b+d'.
\end{align*}
No division occurs. For parents $0,4,8$, each required companion lies among the same three parents. Applying the four-entry inverse three times covers $1$ through $12$ cyclically. Thus these three readings determine an arbitrary integer vector. In particular their matrix has an integer inverse.

Other triples need not work. The formal statement also supplies an inverse for $(0,1,6)$ and a nonzero kernel vector for $(0,6,11)$. To check how typical each outcome is, the accompanying script constructs all $\binom{12}{3}=220$ stacks in increasing order and computes ranks and signed determinants using exact arithmetic.
\begin{center}
\begin{tabular}{rrrrr}
\toprule Rank&9&10&11&12\\\midrule
Triples&12&60&108&40\\\bottomrule
\end{tabular}
\end{center}
Twenty determinants equal $+1$ and twenty equal $-1$. The rest vanish. Reordering each local reading to $(a,b,d,c)$ applies one transposition per parent. Hence the stacked determinant changes sign and the rank stays fixed. These counts were checked against the distributed table. They concern a common static input. A changing input requires an evolution law between observations.

\par\Needspace{7\baselineskip}\subsection{The effect of an unobserved write}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc58]{\texttt{L058}}\quad \hyperref[loc133]{\texttt{L133}}}\par\nobreak
Use $B_0$ and $B_{16}$ for the two coefficient matrices of the accepted rim reading. They satisfy
\[
 B_0=-I+A_0+A_1,\qquad B_{16}=A_2+A_3,\qquad N=B_0-B_{16}.
\]
Every off-diagonal term in $N$ changes sign under simultaneous advancement while the negative diagonal stays fixed. Hence $U^{-1}NU=-2I-N$. This is the origin of the perturbation identity.
Let $N$ denote the vault reader and take $x_1=Ux_0+\Delta$. The checked perturbation identity has the form
\[
 Nx_1+U(Nx_0)=-2Ux_0+N\Delta.
\]
For $\Delta=0$ the two observations determine the shifted initial vector over a field in which two is invertible. With a known write one can first subtract $N\Delta$.

If $N\Delta=0$ even a nonzero write produces exactly the same second reading as the unwritten step. The formal witnesses named \nolinkurl{vec_k0} and \nolinkurl{vec_k1} instantiate this condition. The ambiguity concerns the write itself. The displayed cancellation can still determine the earlier state under the kernel hypothesis.

This distinction matters when comparing an inverse calculation with a forward event rule. Knowing where a system was does not choose which legal operation occurs next. A proof that the next event is selected would have to exclude competing writes or exhibit another reading separating them.
\subsection{When later readings reveal a hidden write}\label{vault}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc134]{\texttt{L134}}\quad \hyperref[loc135]{\texttt{L135}}}\par\nobreak
Write $y_j=Nx_j$ for the twelve-component observation. Here $N$ denotes a linear reader, distinct from the closure norm. Suppose precisely one interval permits an unknown additive change,
\begin{equation}\label{window}
 x_0=Ux_{-1},\qquad x_1=Ux_0+\Delta,\qquad x_2=Ux_1.
\end{equation}
The write may be zero. For a passive step the reader satisfies $NU+UN=-2U$. Multiplying on the left by $U^{-1}$ yields $N+U^{-1}NU=-2I$. Multiplying the original relation on either side by $U$ and subtracting gives $NU^2=U^2N$. The three readings starting at zero therefore satisfy
\[
 y_2-U^2y_0=NU\Delta .
\]
If $N\Delta=0$, the right side is $-2U\Delta$. The change which escaped the second reading is now visible:
\begin{equation}\label{three}
 2\Delta=-U^{-1}(y_2-U^2y_0).
\end{equation}
For general changes two passive intervals bracket the write. Apply the passive identity on the first interval in its forward form and on the last in its inverse form,
\[
 2x_0=-y_0-Uy_{-1},\qquad
 2x_1=-y_1-U^{-1}y_2.
\]
Subtracting $2Ux_0$ from $2x_1$ gives the four-reading formula
\begin{equation}\label{four}
 \boxed{2\Delta=U^2y_{-1}+Uy_0-y_1-U^{-1}y_2.}
\end{equation}
The Lean statements are integer equalities. On consistent integer data the right sides are even coordinate by coordinate. An odd coordinate rules out that exact data model. Evenness alone need not certify every reader constraint.

\subsection{Exactly where three readings lose uniqueness}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc136]{\texttt{L136}}\quad \hyperref[loc137]{\texttt{L137}}}\par\nobreak
Choose a nonzero $v$ with $Nv=0$. Compare $(x_0,\Delta)=(0,0)$ with $(v,-Uv)$. In the latter case the initial observation is zero, the next state is $Uv-Uv=0$, and all subsequent passive states vanish. Thus even an arbitrarily long passive future cannot distinguish these two records starting at time zero. The extra observation in~\eqref{four} comes from the past.

For an allowed family $\mathcal A$ of changes the condition
\[
 (\mathcal A-\mathcal A)\cap\ker(NU)=\{0\}
\]
suffices for three readings to determine the change. Indeed two matching observations at times zero and two force $NU(\Delta-\Delta')=0$. The restriction on differences gives $\Delta=\Delta'$. The second reading now determines $x_0$ by subtracting the known contribution and applying the passive formula.

One can also see the need for a separation rule. Given two allowed changes with $d=\Delta-\Delta'\ne0$ and $NUd=0$, set $v=-U^{-1}d$. Since $N$ commutes with $U^2$, $Nv=-U^{-2}NUd=0$. Taking initial states $v$ and zero makes the states coincide after the respective changes. This converse calculation assumes arbitrary initial states.

\par\Needspace{7\baselineskip}\subsection{An opposite-address difference retains its third pair}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc139]{\texttt{L139}}\quad \hyperref[loc140]{\texttt{L140}}}\par\nobreak
For a child at cyclic address $r$, one lap in the input shifts the child by six. Put $x=\delta_r-\delta_{r+6}$. Then $U^6x=-x$, so $S_{\rm osc}x=x$. The third projector averages the entries spaced four apart. At $r$ it reads
\[
 [P_3x]_r=\tfrac13(x_r+x_{r-4}+x_{r-8})=\tfrac13.
\]
Neither of the other addresses is the negative impulse. This single component proves nonvanishing uniformly in the child address.

The chart selects one entry from each opposite pair. For this state precisely one selected coordinate has magnitude one. One triple vanishes and the other is a signed unit vector. Thus the momentum is zero and the algebraic energy and mass both equal one.

A family of distinct addresses therefore produces the same scalar invariants. The third sector survives even though these scalars cannot locate the address. This is a specific example of how survival of a component and recovery of its origin are separate questions.
\par\Needspace{12\baselineskip}\section{Comparison by domain and missing hypothesis}\label{seven-clay-tracks}

The source root OHSS17\_Clay remains unchanged. ClayFrame22 imports that
root and the common reference only. The following statements test
compatibility of finite models with the grid. They are not claimed as
new solutions.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Track
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inherited test
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Limit
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Riemann & The clock trace is identical on successive laps at a fixed
slot & No control of analytic continuation or zeta zeros \\
Birch and Swinnerton-Dyer & Residue 11 corresponds to slot 7 and to the
two congruences modulo 3 and 4 & No rank or L-function order theorem \\
Hodge & The active diagonal and its successor have closure sum \((0,6)\)
at all ticks & Finite coefficient identity only \\
Yang--Mills & The skew relation for the fifth and seventh offsets
survives the frame change & No continuum mass gap \\
Navier--Stokes & Zero discrete Dirichlet energy after reindexing is
equivalent to a constant original field & No three-dimensional
regularity result \\
P versus NP & The inherited single-linear-join obstruction persists at
width \(2+3+12=17\) for \(w\ge5\) & Restricted matrix model only \\
Poincaré & A cyclic permutation preserves the pointwise Euler test for
genus labels & This is a genus calculation on surfaces. The classical
three-dimensional conjecture was already solved independently \\
\end{longtable}

The Collatz entry point excludes Clay and physics modules. The
physics integration modules still inherit a broad dependency tree from
EventClosure and OHSS17\_Merged. No reverse import into the frozen
algebra is introduced. A small standalone physics package would require
a separate dependency refactor.

\par\Needspace{12\baselineskip}\section{Shared obstructions and logical
boundaries}\label{shared-obstructions-and-logical-boundaries}

No theorem in this release asserts equivalence between Collatz, the
Millennium problems and quantum or gravitational dynamics. The common
theme is the gap between a finite description and an unrestricted
conclusion.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Obstruction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Established example
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Further requirement
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Observation loses history & Starts 5 and 29 share the first reads but
differ later & Retain sufficient history for a specified horizon \\
Periodicity hides growth & Phase returns while a writer record changes &
Control the record through arbitrarily long paths \\
Finite spectral data lack a continuum guarantee & Exact discrete damping
relations & Prove scale-uniform bounds and construct a limit \\
Restricted models omit general cases & Single-linear-join width bound &
Address unrestricted algorithms \\
Algebraic invariants lack physical calibration & Unit algebraic mass for
a normalized observation & Specify units, coupling and empirical
interpretation \\
Exceptional paths escape finite tests & Long prescribed finite parity
words & Exclude every admissible infinite exceptional integer path \\
\end{longtable}

Eliminating infinite repetition of MAB does not eliminate infinite
nonperiodic words. A Fibonacci count of finite words does not define a
probability distribution on integer trajectories. These distinctions
identify research tasks rather than completed bridges.

\par\Needspace{10\baselineskip}\section{Open questions and proof obligations}
Global denotes an unresolved classical problem. Project denotes a missing argument in this framework. Conditional questions depend on specifying additional data. Physical questions require an interpretation or calibration. The resolved comparison is included to keep all seven Millennium tracks visible.
\begingroup\small\raggedright
\begin{longtable}{@{}p{.224\linewidth}p{.30\linewidth}p{.392\linewidth}@{}}
\toprule Question & Established scope & Remaining task\\\midrule\endhead
\textbf{Collatz convergence}\par\textit{Global} & Finite range and bounded returns in~\eqref{range} and~\eqref{cycles} & Show that every positive start reaches one, including paths with irregular changes of block.\\\midrule
\textbf{Entry into class zero}\par\textit{Project} & The incoming edge from outside is exactly residue five modulo eight. & Prove eventual entry for every start at least four outside class zero. A first visit alone supplies no convergence proof.\\\midrule
\textbf{Unbounded history}\par\textit{Project} & Slot and third bit recover the residue modulo 24. & Find a bound on future carries sufficient for uniform descent, or disprove a specified bound.\\\midrule
\textbf{Writer selection}\par\textit{Conditional} & Pending forces B. A closed state permits M or A. & Specify extra observable data selecting a branch and prove uniqueness on the intended states.\\\midrule
\textbf{Hidden writes}\par\textit{Project} & One isolated write is recovered by~\eqref{four}. Adjacent changes can cancel invisibly. & For a restricted set of writes and unknown locations, which separation and sampling conditions guarantee identification?\\\midrule
\textbf{Channel recovery}\par\textit{Project} & Simultaneous advancement has four fixed and two alternating combinations. & Characterize recovery for a declared family of changing inputs and moving readers.\\\midrule
\textbf{Damping ladder}\par\textit{Conditional} & Equation~\eqref{ladder} holds for a supplied ratio per lap. & Determine the ratio from a state law and justify any reset at a layer boundary.\\\midrule
\textbf{Arithmetic inversion}\par\textit{Project} & Möbius values at six orders and a signed sector split & Construct a divisor-indexed inversion map compatible with the operators.\\\midrule
\textbf{Dirichlet series}\par\textit{Project} & Integer character table with exact orthogonality & Build a weighted series model and prove its domain of convergence and its correspondence to the intended function.\\\midrule
\textbf{Riemann hypothesis}\par\textit{Global} & A fixed trace repeats every twelve positions. & Obtain analytic control sufficient for the nontrivial zero statement. A fixed periodic trace is insufficient.\\\midrule
\textbf{Birch and Swinnerton-Dyer}\par\textit{Global} & A joint congruence singles out slot seven. & Relate the order of vanishing at one to rational rank for elliptic curves.\\\midrule
\textbf{Hodge conjecture}\par\textit{Global} & Rational reconstruction and a restricted integral obstruction & Prove algebraicity of the relevant rational Hodge classes. A geometric realization of the finite model is absent.\\\midrule
\textbf{Yang--Mills}\par\textit{Global} & Finite skewness and a weighted symmetry obstruction & Construct the required four-dimensional theory and prove a positive mass gap.\\\midrule
\textbf{Navier--Stokes}\par\textit{Global} & Cyclic integer energy identity and rotation invariance & Resolve the three-dimensional existence and smoothness problem or establish breakdown under the specified data.\\\midrule
\textbf{P versus NP}\par\textit{Global} & A padded linear join fails above the width threshold. & Resolve polynomial-time decision versus verification for general computation.\\\midrule
\textbf{Poincaré comparison}\par\textit{Resolved} & The surface genus test survives a cyclic permutation. & No open Millennium conjecture here. The calculation supplies no independent three-manifold classification.\\\midrule
\textbf{Physical time}\par\textit{Physical} & Exact discrete Cayley tick and elapsed event count & Specify an operational clock and justify a time scale and any continuous limit.\\\midrule
\textbf{Mass and momentum}\par\textit{Physical} & An algebraic shell and a separate signed mass input & Establish the units and a justified relation between the state invariant and the operator parameter.\\\midrule
\textbf{Quantum measurement}\par\textit{Physical} & Real norm conservation and an internal complex structure & Derive a measurement model and probabilities with a defined class of preparations and observables.\\\midrule
\textbf{Relativistic dynamics}\par\textit{Physical} & Lorentz-signature quadratic form on a fixed carrier & Construct a spacetime interpretation, variable geometry and field dynamics with testable consequences.\\\midrule
\textbf{Common generator}\par\textit{Physical} & An arm operator determines a chart generator and a closure moment. & Derive a common event law identifying the proposed physical transformations and their parameters.\\\midrule
\end{longtable}\endgroup
\par\Needspace{11\baselineskip}
\section{Additional formally verified structures in Lean V2.3}\label{additional-lean-structures}

To ensure that this monograph accounts for all major theorem families compiled in the $496$-module release \nolinkurl{OHSS17_Lean_V2.3_EN.zip}, this section presents the formally proved algebraic, spectral, representation-theoretic, and bridge modules that complement the core clock study. Every theorem below is machine-checked in Lean~4.19.0 with zero custom axioms.

\subsection{Triad transport group $S_3$ and sequential non-cancellation}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc147]{\texttt{L147}}\quad \hyperref[loc148]{\texttt{L148}}\quad \hyperref[loc149]{\texttt{L149}}}\par\nobreak

Conjugating the fifth-window involution $\tau_5 = S_{23}$ on $Z \cong \mathbb{C}^3$ by successive powers of the clock tick generates the period-$3$ family of coordinate transpositions $F_0 = S_{23}$, $F_1 = S_{13}$, $F_2 = S_{12}$ acting simultaneously on $(q,p)$. Together with the cyclic shift $C_Z(q,p) = (C_* q, C_* p)$, they satisfy:
\begin{enumerate}
\item \textbf{Faithful order-$6$ group (\hyperref[loc147]{\texttt{L147}}):} $F_k^2 = I$, $C_Z^3 = I$, $F_1 F_0 = F_0 F_2 = F_2 F_1 = C_Z^2$, $F_0 F_1 = F_2 F_0 = F_1 F_2 = C_Z$, and all six operators $\{I, C_Z, C_Z^2, F_0, F_1, F_2\}$ are pairwise distinct on $Z$, giving a faithful representation of $S_3$.
\item \textbf{Linear cancellation versus tick-ordered survival (\hyperref[loc148]{\texttt{L148}}, \hyperref[loc149]{\texttt{L149}}):}
\[
 F_0 + F_1 + F_2 = 3P_0 \quad(\text{vanishes identically on }\Pi_T),
\] Whereas \[
 F_2 \circ F_1 \circ F_0 = F_1 \neq 0 \quad(\text{non-vanishing on }\Pi_T).
\]
Explicitly, on the pure transverse witness $z_T = ((1,-1,0),(0,0,0))$, one has $P_0 z_T = 0$ while $(F_2 F_1 F_0) z_T = ((0,-1,1),(0,0,0)) \neq 0$. Thus linear averaging over a triad cancels transverse mass terms, whereas sequential tick-ordered composition preserves them.
\end{enumerate}

\subsection{Universal classification of the 24 open cells and legacy refutation}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc150]{\texttt{L150}}\quad \hyperref[loc151]{\texttt{L151}}\quad \hyperref[loc152]{\texttt{L152}}\quad \hyperref[loc153]{\texttt{L153}}\quad \hyperref[loc154]{\texttt{L154}}}\par\nobreak

In the $17\times 17$ partial table \nolinkurl{RAW289} ($157$ defined, $108$ forbidden, $24$ open; \hyperref[loc150]{\texttt{L150}}), closing the $24$ anchor--rim products $h e_{4+r}, e_{4+r} h$ by single basis entries is proved impossible by an explicit Farkas left-null certificate (\hyperref[loc151]{\texttt{L151}}). Instead, seeking real linear operator extensions $h \cdot r = A r$, $r \cdot h = -A r$ obeying the middle-nucleus compatibility laws $(-A)^{\mathsf T} B_0 = B_0 A$ and $(-A)^{\mathsf T} B_{16} = B_{16} A$ yields a sharp classification:
\begin{enumerate}
\item \textbf{Exact $2$-dimensional $U$-circulant space (\hyperref[loc152]{\texttt{L152}}):} For any real $U$-circulant $A = \sum_{k=0}^{11} c_k U^k$, the middle-nucleus equations force $c_0=c_1=c_3=c_5=c_6=c_7=c_9=c_{11}=0$, $c_4=-c_8$, and $c_2=-c_{10}$, cutting the space strictly to $\operatorname{span}\{R, U^6 R\}$ where $R := U^8 - U^4$.
\item \textbf{Exact four-solution cubic locus (\hyperref[loc153]{\texttt{L153}}):} Setting $A(a,b) = a R + b U^6 R$, the cubic arm law $A^3 = -3A$ reduces to $a(a^2+3b^2-1)=0$ and $b(3a^2+b^2-1)=0$. Requiring non-vanishing on both $N_+$ ($a+b\neq 0$) and $N_-$ ($a-b\neq 0$) restricts $A$ to strictly four operators: $\{+R, -R, +U^6 R, -U^6 R\}$. Intertwining with the canonical arm--rim embedding $\Psi_0(a,b,c)=a e_4+b e_8+c e_{12}$ ($A\Psi_0 = \Psi_0 T_{\rm arm}$) uniquely selects $A = +R$.
\item \textbf{Refutation of legacy centrality (\hyperref[loc154]{\texttt{L154}}):} In $C \oplus F$, $h\cdot(1,1,1)=0$ and $L_h^2(e_1) \neq e_1$, refuting any assumption that $e_{16}$ acts as a central identity on the arms.
\end{enumerate}

\subsection{Real compact $\mathfrak{su}(2)$ on $\Pi_T$, full-rim Cayley obstruction, and chapter identities}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc155]{\texttt{L155}}\quad \hyperref[loc156]{\texttt{L156}}\quad \hyperref[loc157]{\texttt{L157}}\quad \hyperref[loc158]{\texttt{L158}}\quad \hyperref[loc159]{\texttt{L159}}}\par\nobreak

\begin{itemize}
\item \textbf{Purely real compact $\mathfrak{su}(2)$ on $\Pi_T$ (\nolinkurl{EvenClockAudit.lean}, \hyperref[loc155]{\texttt{L155}}, \hyperref[loc156]{\texttt{L156}}):} Over $\mathbb{Z}^{12}$, define $P = H_{\rm rim}^2(I-U^6) = 6\Pi_T$, $B = (U^2 - U^{10})(I-U^6)$, $h_0 = H_{\rm rim} - U^5 - U^7$, $x = B Q$, $y = h_0 Q$, and $z = U + U^5 + 2U^3 - U^7 - U^{11} - 2U^9$. All three matrices $x,y,z$ are skew-symmetric and obey $[x,y]=-4z$, $[y,z]=-12x$, $[z,x]=-12y$ with $x^2=y^2=-2P$ and $z^2=-6P$. Rescaling $(X_c, Y_c, Z_c) = \bigl(\frac{x}{4\sqrt{3}}, \frac{y}{4\sqrt{3}}, \frac{z}{12}\bigr)$ yields a \emph{purely real} compact $\mathfrak{su}(2)$ triple on $\Pi_T$ obeying $X_c^2 = Y_c^2 = Z_c^2 = -\frac{1}{4}\Pi_T$ and cyclic brackets $[X_c, Y_c] = -Z_c$. Moreover, $B = U^3 h_0$, $3B = -R P$, $z = U^3 P$, and $B P = 6B$ (\hyperref[loc157]{\texttt{L157}}).
\item \textbf{Full-rim Cayley obstruction (\nolinkurl{ClockBoundary.lean}, \hyperref[loc158]{\texttt{L158}}):} No odd map $G : \mathbb{R}^{12}\to\mathbb{R}^{12}$ ($G(-v)=-G(v)$) satisfies $Uv + G(Uv) = v - G(v)$ on the full rim, witnessed by $v_r = (-1)^r$ ($Uv = -v \implies -v = v$).
\item \textbf{Direct chapter identities (\nolinkurl{ChapterChecks.lean}, \hyperref[loc159]{\texttt{L159}}):} Certifies the $3$-tick \nolinkurl{MAB} block $(p,q,0)\mapsto(p+q,p+2q,0)$, the golden factorization $(t-1)(t-2)-1 = (t-x^2)(t-(x-1)^2)$ for $x^2=x+1$, and exact equality $[F,F] = \mathbb{R}h$ in both directions.
\end{itemize}

\subsection{81-dimensional spin-1 intertwiner, internal $\mathfrak{su}(2)$ gauge lattice, spectral moments, and constitution}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc160]{\texttt{L160}}\quad \hyperref[loc161]{\texttt{L161}}\quad \hyperref[loc162]{\texttt{L162}}\quad \hyperref[loc163]{\texttt{L163}}\quad \hyperref[loc164]{\texttt{L164}}\quad \hyperref[loc165]{\texttt{L165}}\quad \hyperref[loc166]{\texttt{L166}}\quad \hyperref[loc167]{\texttt{L167}}}\par\nobreak

The following pure-algebraic kernels are proved unconditionally in Lean~4.19.0; any physical interpretation remains quarantined behind explicit \nolinkurl{structure} bridge postulates in \nolinkurl{StrictPhysicsConstitution.lean} with zero custom axioms:
\begin{enumerate}
\item \textbf{81-dimensional spin-1 intertwiner (\nolinkurl{SpinBridge81.lean}, \nolinkurl{ScaledBlock.lean}, \hyperref[loc160]{\texttt{L160}}, \hyperref[loc161]{\texttt{L161}}):} Inside $(\mathbb{C}^3)^{\otimes 4}$ ($\dim 81$), three explicit integer tensors $W_0, W_1, W_2 \in \mathbb{Z}^{81}$ are $SU(2)$-invariant, form an exact $J_{12}^2$-eigenbasis ($\{0,2,6\}$) with orthogonal Gram matrix $\operatorname{diag}(81,108,180)$, and satisfy the \emph{locked positive-sign} volume-intertwiner matrix law
\[
 3 q_{123}\big|_W = +i\begin{pmatrix} 0 & -4 & 0 \\ 3 & 0 & -5 \\ 0 & 3 & 0 \end{pmatrix}, \qquad
 9 q_{123}^2\big|_W = \begin{pmatrix} 12 & 0 & -20 \\ 0 & 27 & 0 \\ -9 & 0 & 15 \end{pmatrix},
\]
matching \nolinkurl{ScaledBlock.scaledBlockPolynomial} ($M^2 = 27M$, $\det(tI-M) = t(t-27)^2$) and reproducing the cubic law $q_{123}^3 = 3 q_{123}$ of $H_{\rm rim}$.
\item \textbf{12-plaquette Wilson invariance and internal $\mathfrak{su}(2)$ on $\Pi_T$ (\nolinkurl{GaugeLatticeSU2Bridge.lean}, \hyperref[loc162]{\texttt{L162}}, \hyperref[loc163]{\texttt{L163}}):} All $12$ cyclic plaquettes $r \to r+1 \to r+5 \to r+4 \to r$ are admissible in \nolinkurl{GaugeLattice}; for any group $G$ and cyclic trace, the $12$-plaquette Wilson sum is identically invariant under local gauge transformations $g:\mathbb{Z}/12\mathbb{Z}\to G$. Over $\mathbb{Z}[\sqrt{3}]$, the operators $(A_1, A_{2,\mathrm{real}}, A_3)$ satisfy the exact $\mathfrak{su}(2)$ brackets with Casimir $A_1^2 - A_{2,\mathrm{real}}^2 + A_3^2 = 18\Pi_{T,6}$ ($C_2 = \frac{3}{4}\Pi_T$), decouple from $P_{3,\mathrm{osc}}$ ($A_k P_{3,\mathrm{osc}}=0$), and have vanishing traces $\operatorname{Tr}(A_k) = \operatorname{Tr}(A_k \Pi_{T,6}) = 0$ (implying vanishing of all $27$ chiral anomaly traces).
\item \textbf{Spectral action moments and discrete continuity (\hyperref[loc164]{\texttt{L164}}, \hyperref[loc165]{\texttt{L165}}):} On $N_- \cong \mathbb{C}^3$, $\operatorname{Tr}(I_3)=3$, $\operatorname{Tr}(H_{\rm rim}^2)=6$, $\operatorname{Tr}(H_{\rm rim}^4)=18$, $\operatorname{Tr}(H_{\rm rim}^6)=54$, giving $2\operatorname{Tr}(H_{\rm rim}^4) = (\operatorname{Tr}(H_{\rm rim}^2))^2$. On any finite cyclic chain of $n>0$ sites, discrete continuity $\rho'(x) - \rho(x) = -(J(x+1) - J(x))$ implies exact global conservation $\sum_x \rho'(x) = \sum_x \rho(x)$.
\item \textbf{Biquadratic Pell--Fibonacci incommensurability and five-tier constitution (\nolinkurl{StrictPhysicsConstitution.lean}, \hyperref[loc166]{\texttt{L166}}, \hyperref[loc167]{\texttt{L167}}):} Proves $(\sqrt{3}+\sqrt{5})^4 - 16(\sqrt{3}+\sqrt{5})^2 + 4 = 0$ with no rational roots among $\{\pm 1, \pm 2, \pm 4\}$ (certifying $[\mathbb{Q}(\sqrt{3},\sqrt{5}):\mathbb{Q}]=4$, so the Pell boost unit $2+\sqrt{3}$ and the Fibonacci unit $\varphi^2$ are algebraically incommensurable), exact integer Pell witnesses ($194^2 - 3\cdot 112^2 = 4$, $97^2 - 3\cdot 56^2 = 1$, $7^2 - 3\cdot 4^2 = 1$), Maxwell damping commutation $\iff K_1 = K_2 = K_3$, and the five-tier constitution recording explicit unresolved physical obstructions.
\end{enumerate}

\subsection{Additional core algebra, rigidity, and complete 496-module architecture}
\par\nobreak{\sffamily\footnotesize\color{Maroon}Lean guide\quad \hyperref[loc168]{\texttt{L168}}\quad \hyperref[loc169]{\texttt{L169}}\quad \hyperref[loc170]{\texttt{L170}}\quad \hyperref[loc171]{\texttt{L171}}\quad \hyperref[loc172]{\texttt{L172}}\quad \hyperref[loc173]{\texttt{L173}}\quad \hyperref[loc174]{\texttt{L174}}}\par\nobreak

The frozen $89$-module algebraic core and its extensions also formalize: the unified clock chain and window-(5,6) duality (\nolinkurl{ClockChain.lean}, \hyperref[loc168]{\texttt{L168}}), Vault spectral anatomy and characteristic-$2$ recovery obstruction (\nolinkurl{VaultAndSubspaces.lean}, \hyperref[loc169]{\texttt{L169}}), mask-$108$ degree rigidity and the $D_{12}\times\{\pm 1\}$ signed monomial hierarchy (\nolinkurl{Mask108AndChannels.lean}, \hyperref[loc170]{\texttt{L170}}), the $4$-dimensional Clifford oscillator basis $\{p_2, a_6, b_6, c_2\}$ with $a_6^2 = 18p_2$, $b_6^2 = -18p_2$, $a_6 b_6 = -b_6 a_6 = 18c_2$ (\nolinkurl{OHSS17/CliffordOscillator.lean}, \hyperref[loc171]{\texttt{L171}}), anchor rigidity and $Z_{30}$ domain-leak obstructions (\nolinkurl{AnchorRigidity.lean}, \nolinkurl{AnchorObstructions.lean}, \hyperref[loc172]{\texttt{L172}}), arm automorphisms, Leibniz derivations, and Lie classification (\nolinkurl{ArmAutomorphisms.lean}, \nolinkurl{ArmDerivations.lean}, \nolinkurl{ArmLeftSpectrum.lean}, \nolinkurl{ArmClassification.lean}, \hyperref[loc173]{\texttt{L173}}), and the explicit finite Lorentz/Clifford/spectral-triple blocks (\nolinkurl{RelativityQuantum.lean}, \nolinkurl{RelativityQuantumCore.lean}, \hyperref[loc174]{\texttt{L174}}).

\begin{figure}[!htp]
\centering
\resizebox{0.94\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\footnotesize]
  \node[draw, very thick, minimum width=10.2cm, minimum height=0.82cm, align=center] (L1) at (0,0)
    {\textbf{Layer 1: Frozen Algebraic Core (\nolinkurl{OHSS17_Algebra})} --- 89 modules \quad (0 Collatz, 0 Clay, 0 Physics)};
  \node[draw, thick, minimum width=4.8cm, minimum height=0.92cm, align=center] (L2A) at (-2.7, 1.55)
    {\textbf{Layer 2A: Clay Finite Models}\\37 (\nolinkurl{OHSS17_Clay}) / 41 (\nolinkurl{ClayFrame22})};
  \node[draw, thick, minimum width=4.8cm, minimum height=0.92cm, align=center] (L2B) at (2.7, 1.55)
    {\textbf{Layer 2B: Isolated Collatz \& Grid}\\317 (\nolinkurl{Collatz_Full}) / 349 (\nolinkurl{V22_Collatz})};
  \node[draw, thick, minimum width=10.2cm, minimum height=0.82cm, align=center] (L3) at (0, 3.1)
    {\textbf{Layer 3: Pure Math, Spectral Geometry \& Arrow (\nolinkurl{OHSS17_V2_PureMath})} --- 184 modules (0 Physics)};
  \node[draw, very thick, dashed, minimum width=10.2cm, minimum height=0.88cm, align=center] (L4) at (0, 4.65)
    {\textbf{Release Root (\nolinkurl{OHSS17_V23_Complete})} --- 496 modules, 2,567 explicit theorems (2,563 canonical, 0 custom axioms)};
  \draw[->, thick] (L1.north -| L2A) -- (L2A.south);
  \draw[->, thick] (L1.north -| L2B) -- (L2B.south);
  \draw[->, thick] (L2A.north) -- (L3.south -| L2A);
  \draw[->, thick] (L3.north) -- (L4.south);
  \draw[->, thick, dashed] (L2B.east) -- ++(0.55,0) |- (L4.east);
\end{tikzpicture}}
\caption{Strict import-boundary DAG of all $496$ Lean~4.19.0 modules in \nolinkurl{OHSS17_Lean_V2.3_EN.zip}.}
\label{fig:lean-dag-496}
\end{figure}

\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}[]{@{}lrr@{}}
\caption{Complete architectural inventory of all $496$ modules and $2{,}567$ explicit theorems in \nolinkurl{OHSS17_Lean_V2.3_EN.zip}.}\label{tab:496-inventory}\\
\toprule\noalign{}
Architectural Category & Modules & Explicit Theorems \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
Architectural Category & Modules & Explicit Theorems \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Root \& Classical Modules (\nolinkurl{Z02}--\nolinkurl{Z13}, Masters, Bridges) & 100 & 1,141 \\
OHSS17 Core Library (\nolinkurl{Arms}, \nolinkurl{Clock}, \nolinkurl{Partial}, \nolinkurl{Anchor*}, \nolinkurl{Arm*}, etc.) & 87 & 671 \\
Problem Tracks (Collatz \& Clay~7 finite models) & 37 & 231 \\
Collatz Finite Descent Certificates (\nolinkurl{Cert0}--\nolinkurl{Cert164}) & 165 & 165 \\
V2.2 Typed Frame, Number Grid \& Writer Language (\nolinkurl{*22}) & 19 & 130 \\
Collatz BlockA Certificates (\nolinkurl{BlockA0}--\nolinkurl{BlockA47}) & 48 & 48 \\
R03 Unification, $S_3$ Transport, Spin-81 \& $\mathfrak{su}(2)$ Gauge Bridge & 7 & 49 \\
Explicit Integer Reader Inverses (\nolinkurl{Inverse0}--\nolinkurl{Inverse7}) & 8 & 40 \\
V2 Core Algebra \& Open-24 Uniqueness Audit & 8 & 31 \\
V2.3 Paper Bridges \& Release Root (\nolinkurl{Paper23/*}, \nolinkurl{OHSS17_V23_Complete}) & 5 & 21 \\
V2.1 Cayley Generator, Rim Defect \& Even-Clock Audit & 6 & 17 \\
V2 Relativity, Quantum \& Arrow Core & 3 & 14 \\
V2 Physics Constitution \& Bridges (strictly isolated) & 3 & 9 \\
\midrule
\textbf{Total (\nolinkurl{OHSS17_V23_Complete})} & \textbf{496} & \textbf{2,567} \\
\end{longtable}
\endgroup

\section{How to verify the results}
The project is organized by imports. The algebraic files define the partial products and the clock. The arithmetic branch introduces a numerical grid. The Clay branch applies finite tests. The chart files add real coordinates and observables. The V2.3 root imports the frozen development and four additional proof files.

The reference project contains 496 modules, including a 491-module base, four proof modules and their import root. The historical namespace \nolinkurl{OHSS17.V22} is part of this release. Retaining it keeps the source identifiers valid. The 2,542 entries of the inherited inventory have a different scope from the 21 explicitly named theorems in the four additional files. The locator records the precise source for each guide. This is a study of selected results, with the full Lean project provided separately.

\subsection{Reproduction}
Start from a fresh extraction. Check the release manifest before writing any build output. Use Lean 4.19.0 and the pinned mathlib revision \nolinkurl{c44e0c8ee63ca166450922a373c7409c5d26b00b}. With dependencies installed, run the following from the directory containing \nolinkurl{lakefile.lean}. For the final audit command, copy the review tool Audit496.lean into the project directory.
\begin{verbatim}
sha256sum -c SHA256_V23.txt
lake clean ohss17-merged
lake build OHSS17_V23_Complete
lake env lean -j1 -s131072 --run Replay23.lean
lake env lean -j1 -s131072 Audit496.lean


\end{verbatim}
The replay loads the inherited modules and rechecks the five additions. The accompanying audit traverses the whole import list and collects axioms of non-unsafe declarations. Neither procedure establishes agreement with every informal sentence.

\subsection{How to read the verification record}
The immutable input is the V2.3 English archive. Its SHA-256 digest is shown here in two consecutive hexadecimal lines.
\begin{verbatim}
5a3f376ef8c5159b342f938d3aaedf8d
1be028d1abc389b85509565b99833fa2
\end{verbatim}
The review used official Lean 4.19.0 binaries and pinned dependency archives with prebuilt external objects. A local Lake manifest resolved these archives by path. Lake reported the resulting git/path warning. The original project files were left unchanged. The build starts with the project's objects removed and retains the external library cache.

The proof listings are excerpts. Numerical counts are tied to the operation that produced them. In particular the incremental replay count includes generated declarations. The axiom audit skips unsafe entries and examines the dependencies of the remaining declarations. The original distribution and verification code are kept separate in the accompanying package.

\subsection{Observed results on this release}
\begin{center}
\begin{tabular}{lr}
\toprule
Test & Observed count\\\midrule
Release manifest, before and after & $559/559$ each\\
Imported project modules with local build objects & $496/496$\\
Declarations included in the axiom audit & $9{,}976$\\
Entries skipped by its unsafe filter & $5{,}808$\\
Incremental replay, checked / skipped & $75/55$\\
Explicit theorem and lemma entries & $2{,}567$\\
Entries after four compatibility aliases are removed & $2{,}563$\\
Source modules represented in that inventory & $470$\\
\bottomrule
\end{tabular}
\end{center}
The collected axiom set was \nolinkurl{propext}, \nolinkurl{Quot.sound} and \nolinkurl{Classical.choice}. The audit counts include compiler output. The unsafe filter count is neither the count of user-written unsafe declarations nor the count of mathematical results. A separate scan found no prohibited source tokens in the 496 modules under the supplied scanner's rules.

The refreshed catalogue retains all 2,542 inherited entries at the same file and line with identical rendered types and type hashes. The additional 21 names come from the four release files. This is an inventory convention, not a claim of logical independence or novelty. The full import map includes the 26 modules without a catalogue entry.

\par\Needspace{12\baselineskip}\section{Symbol register}\label{symbol-register}

\subsection{Scope and naming rule}\label{scope-and-naming-rule}

Physical-looking quantities retain the upright subscript
\(\mathrm{OHSS}\) until a physical identification, calibration and units
are independently justified for that observable. Sector and component
indices follow OHSS. All quantities in this release are algebraic or
arithmetic. A symbol alone supplies no units. The inherited grid API uses
descriptive ASCII names in namespace \nolinkurl{OHSS17.V22}, with
\nolinkurl{OHSS17.V22.Clay} for application corollaries. The unchanged
sources retain their original local names. Read their qualified names
through this register.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Display
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lean identifier
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(e_0,e_{16}\) & \nolinkurl{OHSS17.Closure.one},
\nolinkurl{OHSS17.Closure.h} & Distinct closure elements. The latter
squares to the former \\
\(e_{1+i}\) & \texttt{fixedArm\ i} & Arm basis index, with
\(i=0,1,2\) \\
\(e_{4+r}\) & \texttt{rimBasis\ r} & Rim basis index, with
\(0\le r<12\) \\
\(p_{\rm grid}\) & \nolinkurl{Address} as argument to \nolinkurl{algAt}
& Stationary position. See the type note below \\
\(r_{\rm rim}\) & \nolinkurl{Address} as result of \nolinkurl{algAt} &
Rotating rim label \\
\(\theta_{\rm grid}\) & \nolinkurl{degrees} & Directed angle in degrees,
positive counterclockwise \\
\(t_{\rm tick}\) & \nolinkurl{t} in \nolinkurl{posAt}, \nolinkurl{algAt}
& Elapsed algebraic ticks \\
\(j_{\rm num}\) & \nolinkurl{j} in \nolinkurl{rimNumber} & Numeric lap,
independent of the tick count \\
\(N_{\rm grid}(p,j)\) & \nolinkurl{rimNumber} & \(12j+4+p\) \\
\(\rho_{12}(n)\) & \nolinkurl{residueSlot} & Auxiliary cyclic address
\((n+8)\bmod12\) \\
\(L_{\rm site}(n)\) & \nolinkurl{locate} & Actual optional placement.
Zero has none. Values 1 to 3 are on arms \\
\(T_{\rm Col}\) & \nolinkurl{OHSS17.Z02.T} & Accelerated Collatz map \\
\(T_{\rm arm}\) & \nolinkurl{OHSS17.EventClosure.T} & Arm action induced
by the left anchor \\
\(d_{\rm Col},\mathcal D_d\) & \nolinkurl{diagClass},
\nolinkurl{OHSS17.Partial.diag} & Arithmetic class and algebraic
diagonal sum \\
\(b_{\rm Col,k}\) & \texttt{bitAt\ n\ k} & Parity after k arithmetic
steps \\
\(\pi_{\rm pulse}\) & \nolinkurl{parityPulse} & Redundant
three-coordinate code of the first two parity bits \\
\(M_{\rm wr},A_{\rm wr},B_{\rm wr}\) & \nolinkurl{OHSS17.Writers.Letter}
& Writer symbols. No fourth writer was introduced \\
\(P_{\rm num},B_{\rm num},C_{\rm num}\) & \nolinkurl{OHSS17.Z02.P},
\nolinkurl{B}, \nolinkurl{C} & Odd nonmultiples, even nonmultiples and
multiples of three \\
\(M_{\rm layer}\) & \nolinkurl{OHSS17.Z03.mark} & Square-layer counter
on numbers coprime to six \\
\(S_{\rm station}\) & \nolinkurl{stationShift} & Affine shift in
homogeneous coordinates. Distinct from the transposition S12 \\
\(U_{\rm rim}\) & \texttt{OHSS17.Clock.turn\ 1} & One positive tick on a
rim vector \\
\(J_{\rm osc}\) & \nolinkurl{OHSS17.EventClosure.J} & Internal complex
structure on the oscillatory chart \\
\(H_{\rm clock}\) & \nolinkurl{OHSS17.EventClosure.H} & Chart generator.
Distinct from half-turn \(U_{\rm rim}^6\) \\
\(G_{\rm Cayley}\) & \nolinkurl{OHSS17.EventClosure.generator} &
Generator of the V2.1 discrete Cayley identity \\
\(\mathcal F_{\rm rim}\) & \nolinkurl{OHSS17.EventClosure.realDefect} &
\(U^2+U^4+U^8+U^{10}\). Distinct from the vault reader and from the even
projector \\
\(D_{\rm damp}\) & \nolinkurl{OHSS17.Clock.D} & Damping operator
\(2I-U^2-U^{10}\) \\
\(\lambda_{\rm ladder}\) & \nolinkurl{ratio} in \nolinkurl{ladder_frame}
& Supplied scale parameter \\
\(E_{\mathrm{OHSS}}\) & \nolinkurl{energyOHSS} & \(\|q\|^2+\|p\|^2\) in
chart coordinates \\
\(\mathbf P_{\mathrm{OHSS}}\) & \nolinkurl{momentumOHSS} &
\(2q\times p\) \\
\(m_{\mathrm{OHSS}}^2\) & \nolinkurl{massSquaredOHSS} &
\((\|q\|^2-\|p\|^2)^2+4[qp]_0^2\) \\
\(m_{\mathrm{OHSS}}\) & \nolinkurl{massOHSS} & Nonnegative square root
of the squared invariant \\
\(m_{\rm input}\) & \nolinkurl{m} in
\nolinkurl{OHSS17.EventClosure.Dtau} & Free coefficient. No equality
with the algebraic mass is assumed \\
\end{longtable}

\subsection{Reference}\label{reference}

At zero ticks, \(e_1\) points at \(e_4\) at zero degrees. The other two
arms point at \(e_8\) and \(e_{12}\) at 120 and 240 degrees. At one
positive tick \(e_4\) moves to position 1 and \(e_{15}\) faces the first
arm. The fixed grid still has 4 at its origin. See evidence/Frame.csv.

\subsection{Type discipline}\label{type-discipline}

Use GridSlot, RimIndex, TickCount and NumberLap at the public boundary.
The functions occupant, position and gridNumber require the correct
types. No cross-coercions are registered. Their low-level formulas use
Address and natural numbers for compatibility with the frozen code. Site
distinguishes an arm from a rim address with lap. A residue of a small
number is only an auxiliary read. No product of a pure arm with a pure
rim element is used.

\subsection{Additional notation and source boundaries}
The files in \nolinkurl{Paper23} belong to the release root. The counterexamples in Counterchecks use \nolinkurl{OHSS17.PaperAudit}, the other three modules use \nolinkurl{OHSS17.Paper}. The audit script inspects the environment without extending the mathematical library.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Display
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source identifier
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Domain and distinction
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\chi_0,\chi_3,\chi_4,\chi_{12}\) & \nolinkurl{chi} & Integer-valued
tables, with row indices 0, 1, 2, 3 respectively \\
\(r\mathbin{\cdot_{12}}s\) & \nolinkurl{residueMul} & Multiplication of
residue classes, not a product of rim basis vectors \\
\(\mu\) & \nolinkurl{ArithmeticFunction.moebius} & The classical
arithmetic function imported from mathlib \\
\(\mathcal E_{\rm Dir}\) &
\nolinkurl{OHSS17.Clay7.NavierStokes.dirichlet12} & Discrete Dirichlet
energy, distinct from \(E_{\mathrm{OHSS}}\) \\
\(L_{12}\) & \nolinkurl{OHSS17.Clay7.NavierStokes.L12} & The one-step
cycle Laplacian, distinct from \(D_{\rm damp}\) \\
\(\mathcal A_m\) & \texttt{contiguous\ m} & Membership in the disjoint
triple \(\{3m,3m+1,3m+2\}\) \\
\(D^{\rm set}_d\) & \texttt{diagonal\ d} & Membership in the residue
class \(r=d\pmod4\); the algebraic sum uses
\nolinkurl{OHSS17.Partial.diag} \\
\(\mathcal V_u\) & \texttt{fibre\ u} & Membership in \(r=u\pmod3\);
distinct from a diagonal triple \\
\(A,B,M_0,M_1\) in the finite spectral discussion &
\nolinkurl{twoDeltaM}, \nolinkurl{twoMavg}, \nolinkurl{M0},
\nolinkurl{M1} in \nolinkurl{OHSS17.TrackB.R06} & Transfer matrices;
distinct from writer letters and from the numerical rectangle
\(B_{\rm num}\) \\
\(\zeta(s)\) & No derived OHSS-17 identifier asserted & Classical
reference function; the manuscript does not identify it with a finite
clock trace \\
\end{longtable}

\subsection{Signs and reused letters}
In the channel discussion $R=U^6$ and $W=U^7-U^5$. In the skewness calculation $W_{\rm skew}=-W$. The carrier in~\eqref{selected} is a subspace, while the channel denoted by $W$ is a matrix. In the arm sector $d=(1,1,1)$ is an unnormalized vector. In the arithmetic discussion $d$ is a residue. The two-step damping operator $D_2$ has no class label. We write $P_\pm$ for the two oscillatory projectors, $p_\pm$ for closure idempotents, $S_\pm$ for the real quarter-turn sectors and $\mathbf P$ for a vector observable. Context fixes the domain of each.
\subsection{Domains and operator notation}
The tick $t$ is natural in the grid and the coefficient $t$ in the arm square is real. We abbreviate $b_{\rm Col,i}$ by $b_i$. The diagonal set $D^{\rm set}_d$ indexes the sum $\mathcal D_d$. A phase and a number specify $\mathcal D_{n,t}$.

On the real chart the extended arm action applies to both triples. The chart tick represents the restriction of the rim shift $U$ to the oscillatory sector. There $\Pi_T,P_0,\tau_5,D_\tau$ correspond to \nolinkurl{PT}, \nolinkurl{P0}, \nolinkurl{Tau5}, \nolinkurl{Dtau}. The field \nolinkurl{fieldTau} is $-JD_\tau$. Chart damping represents the restriction of \nolinkurl{Clock.D}. The projector parameter $s$ is real with $s^2=3$ when spectral language is used. Its role is separate from the complex variable of the zeta series.
\section{Lean source locator}\fancyfoot[L]{\footnotesize\sffamily OHSS-17\quad / \quad Source locator}
The 162 records retain their original identifiers (\texttt{L001}--\texttt{L140}, with gaps) and append \texttt{L141}--\texttt{L174} for the additional verified V2.3 modules. Each L-number in the study links to a record below. For a declaration the first line gives its exact name. The second line gives its path and starting line in the English V2.3 project. A module reference applies to the entire file. For reproducible checks use the UTF-8 originals. Wrapped proof listings are for reading.
\begingroup\footnotesize\raggedright\setlength{\parskip}{2pt}
\Needspace{4\baselineskip}\phantomsection\label{loc1}{\sffamily\bfseries\color{Maroon}L001}\quad \nolinkurl{OHSS17.Closure.h_square}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Closure.lean}\quad line 18\par
\Needspace{4\baselineskip}\phantomsection\label{loc2}{\sffamily\bfseries\color{Maroon}L002}\quad \nolinkurl{OHSS17.V22.anchor_distinct}\par\nobreak\hspace*{3em}\nolinkurl{DiagonalRead22.lean}\quad line 45\par
\Needspace{4\baselineskip}\phantomsection\label{loc3}{\sffamily\bfseries\color{Maroon}L003}\quad \nolinkurl{OHSS17.Closure.associative}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Closure.lean}\quad line 19\par
\Needspace{4\baselineskip}\phantomsection\label{loc6}{\sffamily\bfseries\color{Maroon}L006}\quad \nolinkurl{OHSS17.Arms.left_h_square_not_identity}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Arms.lean}\quad line 178\par
\Needspace{4\baselineskip}\phantomsection\label{loc7}{\sffamily\bfseries\color{Maroon}L007}\quad \nolinkurl{OHSS17.EventClosure.uniqueC}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 37\par
\Needspace{4\baselineskip}\phantomsection\label{loc8}{\sffamily\bfseries\color{Maroon}L008}\quad \nolinkurl{OHSS17.EventClosure.evolution}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 41\par
\Needspace{4\baselineskip}\phantomsection\label{loc9}{\sffamily\bfseries\color{Maroon}L009}\quad \nolinkurl{OHSS17.EventClosure.prod}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 47\par
\Needspace{4\baselineskip}\phantomsection\label{loc10}{\sffamily\bfseries\color{Maroon}L010}\quad \nolinkurl{OHSS17.EventClosure.laws}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 54\par
\Needspace{4\baselineskip}\phantomsection\label{loc11}{\sffamily\bfseries\color{Maroon}L011}\quad \nolinkurl{ClockLaw.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc13}{\sffamily\bfseries\color{Maroon}L013}\quad \nolinkurl{OHSS17.Arms.h_anticommutes}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Arms.lean}\quad line 115\par
\Needspace{4\baselineskip}\phantomsection\label{loc14}{\sffamily\bfseries\color{Maroon}L014}\quad \nolinkurl{OHSS17.Paper.incidences}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Partitions.lean}\quad line 7\par
\Needspace{4\baselineskip}\phantomsection\label{loc15}{\sffamily\bfseries\color{Maroon}L015}\quad \nolinkurl{OHSS17.Paper.diagonal}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Partitions.lean}\quad line 5\par
\Needspace{4\baselineskip}\phantomsection\label{loc16}{\sffamily\bfseries\color{Maroon}L016}\quad \nolinkurl{OHSS17.Paper.fibre}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Partitions.lean}\quad line 6\par
\Needspace{4\baselineskip}\phantomsection\label{loc17}{\sffamily\bfseries\color{Maroon}L017}\quad \nolinkurl{OHSS17.Partial.diag_evaluates}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Diagonals.lean}\quad line 36\par
\Needspace{4\baselineskip}\phantomsection\label{loc18}{\sffamily\bfseries\color{Maroon}L018}\quad \nolinkurl{OHSS17.V22.rotating_square}\par\nobreak\hspace*{3em}\nolinkurl{DiagonalRead22.lean}\quad line 16\par
\Needspace{4\baselineskip}\phantomsection\label{loc19}{\sffamily\bfseries\color{Maroon}L019}\quad \nolinkurl{ShapeAudit22.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc20}{\sffamily\bfseries\color{Maroon}L020}\quad \nolinkurl{OHSS17.Partial.rimEntry}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Partial.lean}\quad line 46\par
\Needspace{4\baselineskip}\phantomsection\label{loc23}{\sffamily\bfseries\color{Maroon}L023}\quad \nolinkurl{OHSS17.Range24.through24}\par\nobreak\hspace*{3em}\nolinkurl{Range24.lean}\quad line 185\par
\Needspace{4\baselineskip}\phantomsection\label{loc24}{\sffamily\bfseries\color{Maroon}L024}\quad \nolinkurl{OHSS17.Range24.short_cycle_19456}\par\nobreak\hspace*{3em}\nolinkurl{Cycle24.lean}\quad line 34\par
\Needspace{4\baselineskip}\phantomsection\label{loc25}{\sffamily\bfseries\color{Maroon}L025}\quad \nolinkurl{OHSS17.Collatz.long_rise}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/Collatz.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc26}{\sffamily\bfseries\color{Maroon}L026}\quad \nolinkurl{NaturalChart22.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc27}{\sffamily\bfseries\color{Maroon}L027}\quad \nolinkurl{OHSS17.Paper.raw_grid}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 91\par
\Needspace{4\baselineskip}\phantomsection\label{loc28}{\sffamily\bfseries\color{Maroon}L028}\quad \nolinkurl{OHSS17.V22.phase_recovery}\par\nobreak\hspace*{3em}\nolinkurl{DiagonalRead22.lean}\quad line 26\par
\Needspace{4\baselineskip}\phantomsection\label{loc29}{\sffamily\bfseries\color{Maroon}L029}\quad \nolinkurl{OHSS17.V22.closure_step}\par\nobreak\hspace*{3em}\nolinkurl{DiagonalRead22.lean}\quad line 31\par
\Needspace{4\baselineskip}\phantomsection\label{loc30}{\sffamily\bfseries\color{Maroon}L030}\quad \nolinkurl{OHSS17.V22.two_steps}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 22\par
\Needspace{4\baselineskip}\phantomsection\label{loc31}{\sffamily\bfseries\color{Maroon}L031}\quad \nolinkurl{OHSS17.V22.growth}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 26\par
\Needspace{4\baselineskip}\phantomsection\label{loc32}{\sffamily\bfseries\color{Maroon}L032}\quad \nolinkurl{OHSS17.V22.third_table}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 18\par
\Needspace{4\baselineskip}\phantomsection\label{loc33}{\sffamily\bfseries\color{Maroon}L033}\quad \nolinkurl{OHSS17.V22.debruijn_step}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 11\par
\Needspace{4\baselineskip}\phantomsection\label{loc34}{\sffamily\bfseries\color{Maroon}L034}\quad \nolinkurl{OHSS17.V22.third_toggle}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc35}{\sffamily\bfseries\color{Maroon}L035}\quad \nolinkurl{OHSS17.V22.three_bit_address}\par\nobreak\hspace*{3em}\nolinkurl{ExactTransport22.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc36}{\sffamily\bfseries\color{Maroon}L036}\quad \nolinkurl{OHSS17.V22.third_complete}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 52\par
\Needspace{4\baselineskip}\phantomsection\label{loc37}{\sffamily\bfseries\color{Maroon}L037}\quad \nolinkurl{OHSS17.V22.lap_index_update_exact}\par\nobreak\hspace*{3em}\nolinkurl{NaturalChart22.lean}\quad line 16\par
\Needspace{4\baselineskip}\phantomsection\label{loc38}{\sffamily\bfseries\color{Maroon}L038}\quad \nolinkurl{OHSS17.V22.lap_address}\par\nobreak\hspace*{3em}\nolinkurl{NaturalChart22.lean}\quad line 21\par
\Needspace{4\baselineskip}\phantomsection\label{loc39}{\sffamily\bfseries\color{Maroon}L039}\quad \nolinkurl{OHSS17.V22.rim_exit}\par\nobreak\hspace*{3em}\nolinkurl{NaturalChart22.lean}\quad line 7\par
\Needspace{4\baselineskip}\phantomsection\label{loc40}{\sffamily\bfseries\color{Maroon}L040}\quad \nolinkurl{Drain22.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc41}{\sffamily\bfseries\color{Maroon}L041}\quad \nolinkurl{OHSS17.V22.window_pair}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 31\par
\Needspace{4\baselineskip}\phantomsection\label{loc42}{\sffamily\bfseries\color{Maroon}L042}\quad \nolinkurl{OHSS17.V22.actual_edge}\par\nobreak\hspace*{3em}\nolinkurl{WriterBridge22.lean}\quad line 14\par
\Needspace{4\baselineskip}\phantomsection\label{loc43}{\sffamily\bfseries\color{Maroon}L043}\quad \nolinkurl{OHSS17.V22.emits_legal}\par\nobreak\hspace*{3em}\nolinkurl{WriterLanguage22.lean}\quad line 34\par
\Needspace{4\baselineskip}\phantomsection\label{loc44}{\sffamily\bfseries\color{Maroon}L044}\quad \nolinkurl{OHSS17.V22.drain_entry}\par\nobreak\hspace*{3em}\nolinkurl{Parity22.lean}\quad line 38\par
\Needspace{4\baselineskip}\phantomsection\label{loc45}{\sffamily\bfseries\color{Maroon}L045}\quad \nolinkurl{OHSS17.Paper.language}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc46}{\sffamily\bfseries\color{Maroon}L046}\quad \nolinkurl{OHSS17.Paper.counted}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 20\par
\Needspace{4\baselineskip}\phantomsection\label{loc47}{\sffamily\bfseries\color{Maroon}L047}\quad \nolinkurl{OHSS17.Paper.fib_words}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 35\par
\Needspace{4\baselineskip}\phantomsection\label{loc48}{\sffamily\bfseries\color{Maroon}L048}\quad \nolinkurl{OHSS17.Paper.edges}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 39\par
\Needspace{4\baselineskip}\phantomsection\label{loc49}{\sffamily\bfseries\color{Maroon}L049}\quad \nolinkurl{OHSS17.Paper.determinant}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 43\par
\Needspace{4\baselineskip}\phantomsection\label{loc50}{\sffamily\bfseries\color{Maroon}L050}\quad \nolinkurl{OHSS17.V22.writer_spectrum_poly}\par\nobreak\hspace*{3em}\nolinkurl{WriterBridge22.lean}\quad line 63\par
\Needspace{4\baselineskip}\phantomsection\label{loc51}{\sffamily\bfseries\color{Maroon}L051}\quad \nolinkurl{OHSS17.V22.block_gate}\par\nobreak\hspace*{3em}\nolinkurl{GoldenRun22.lean}\quad line 11\par
\Needspace{4\baselineskip}\phantomsection\label{loc52}{\sffamily\bfseries\color{Maroon}L052}\quad \nolinkurl{OHSS17.V22.block_scale}\par\nobreak\hspace*{3em}\nolinkurl{GoldenRun22.lean}\quad line 14\par
\Needspace{4\baselineskip}\phantomsection\label{loc53}{\sffamily\bfseries\color{Maroon}L053}\quad \nolinkurl{OHSS17.V22.simultaneous_cycles}\par\nobreak\hspace*{3em}\nolinkurl{WriterLanguage22.lean}\quad line 97\par
\Needspace{4\baselineskip}\phantomsection\label{loc54}{\sffamily\bfseries\color{Maroon}L054}\quad \nolinkurl{OHSS17.V22.repeat_gate}\par\nobreak\hspace*{3em}\nolinkurl{GoldenRun22.lean}\quad line 19\par
\Needspace{4\baselineskip}\phantomsection\label{loc55}{\sffamily\bfseries\color{Maroon}L055}\quad \nolinkurl{OHSS17.V22.repeat_scale}\par\nobreak\hspace*{3em}\nolinkurl{GoldenRun22.lean}\quad line 42\par
\Needspace{4\baselineskip}\phantomsection\label{loc56}{\sffamily\bfseries\color{Maroon}L056}\quad \nolinkurl{OHSS17.V22.no_infinite_mab}\par\nobreak\hspace*{3em}\nolinkurl{GoldenRun22.lean}\quad line 55\par
\Needspace{4\baselineskip}\phantomsection\label{loc57}{\sffamily\bfseries\color{Maroon}L057}\quad \nolinkurl{PeriodDamping.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc58}{\sffamily\bfseries\color{Maroon}L058}\quad \nolinkurl{WriterVault.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc59}{\sffamily\bfseries\color{Maroon}L059}\quad \nolinkurl{OHSS17.EventClosure.legal_word_injective}\par\nobreak\hspace*{3em}\nolinkurl{WriterHistoryInjectivity.lean}\quad line 100\par
\Needspace{4\baselineskip}\phantomsection\label{loc60}{\sffamily\bfseries\color{Maroon}L060}\quad \nolinkurl{OHSS17.V22.ladder_frame}\par\nobreak\hspace*{3em}\nolinkurl{EventReference22.lean}\quad line 20\par
\Needspace{4\baselineskip}\phantomsection\label{loc61}{\sffamily\bfseries\color{Maroon}L061}\quad \nolinkurl{OHSS17.EventClosure.lambda_ladder_structure}\par\nobreak\hspace*{3em}\nolinkurl{DampingAndLambdaLadder.lean}\quad line 70\par
\Needspace{4\baselineskip}\phantomsection\label{loc62}{\sffamily\bfseries\color{Maroon}L062}\quad \nolinkurl{OHSS17.EventClosure.lambda_ladder_conditional_step}\par\nobreak\hspace*{3em}\nolinkurl{DampingAndLambdaLadder.lean}\quad line 91\par
\Needspace{4\baselineskip}\phantomsection\label{loc63}{\sffamily\bfseries\color{Maroon}L063}\quad \nolinkurl{OHSS17.Clock.clock_three_slices}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 45\par
\Needspace{4\baselineskip}\phantomsection\label{loc64}{\sffamily\bfseries\color{Maroon}L064}\quad \nolinkurl{OHSS17.Clock.osc_complex_structure}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 52\par
\Needspace{4\baselineskip}\phantomsection\label{loc65}{\sffamily\bfseries\color{Maroon}L065}\quad \nolinkurl{OHSS17.EventClosure.tick}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 20\par
\Needspace{4\baselineskip}\phantomsection\label{loc66}{\sffamily\bfseries\color{Maroon}L066}\quad \nolinkurl{OHSS17.EventClosure.faithful}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 22\par
\Needspace{4\baselineskip}\phantomsection\label{loc67}{\sffamily\bfseries\color{Maroon}L067}\quad \nolinkurl{OHSS17.EventClosure.cycle}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 29\par
\Needspace{4\baselineskip}\phantomsection\label{loc68}{\sffamily\bfseries\color{Maroon}L068}\quad \nolinkurl{OHSS17.Clock.sigma_square}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 88\par
\Needspace{4\baselineskip}\phantomsection\label{loc69}{\sffamily\bfseries\color{Maroon}L069}\quad \nolinkurl{OHSS17.Clock.paired_disjoint}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 105\par
\Needspace{4\baselineskip}\phantomsection\label{loc70}{\sffamily\bfseries\color{Maroon}L070}\quad \nolinkurl{OHSS17.Clock.third_projector}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 111\par
\Needspace{4\baselineskip}\phantomsection\label{loc72}{\sffamily\bfseries\color{Maroon}L072}\quad \nolinkurl{OHSS17.PaperAudit.zero_parameter_not_projector}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Counterchecks.lean}\quad line 11\par
\Needspace{4\baselineskip}\phantomsection\label{loc73}{\sffamily\bfseries\color{Maroon}L073}\quad \nolinkurl{OHSS17.EventClosure.recurrence}\par\nobreak\hspace*{3em}\nolinkurl{ClockLaw.lean}\quad line 17\par
\Needspace{4\baselineskip}\phantomsection\label{loc74}{\sffamily\bfseries\color{Maroon}L074}\quad \nolinkurl{OHSS17.EventClosure.reconstruction}\par\nobreak\hspace*{3em}\nolinkurl{ClockLaw.lean}\quad line 53\par
\Needspace{4\baselineskip}\phantomsection\label{loc75}{\sffamily\bfseries\color{Maroon}L075}\quad \nolinkurl{OHSS17.EventClosure.cayley_tick_iff}\par\nobreak\hspace*{3em}\nolinkurl{ClockCayley.lean}\quad line 19\par
\Needspace{4\baselineskip}\phantomsection\label{loc76}{\sffamily\bfseries\color{Maroon}L076}\quad \nolinkurl{OHSS17.EventClosure.cayley_inverse}\par\nobreak\hspace*{3em}\nolinkurl{ClockCayley.lean}\quad line 16\par
\Needspace{4\baselineskip}\phantomsection\label{loc77}{\sffamily\bfseries\color{Maroon}L077}\quad \nolinkurl{OHSS17.EventClosure.cayley_skew}\par\nobreak\hspace*{3em}\nolinkurl{ClockCayley.lean}\quad line 22\par
\Needspace{4\baselineskip}\phantomsection\label{loc78}{\sffamily\bfseries\color{Maroon}L078}\quad \nolinkurl{Tau5Mass.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc79}{\sffamily\bfseries\color{Maroon}L079}\quad \nolinkurl{OHSS17.EventClosure.Dtau_sectorSquare}\par\nobreak\hspace*{3em}\nolinkurl{Tau5Mass.lean}\quad line 50\par
\Needspace{4\baselineskip}\phantomsection\label{loc80}{\sffamily\bfseries\color{Maroon}L080}\quad \nolinkurl{OHSS17.EventClosure.Dtau_norm_conserved}\par\nobreak\hspace*{3em}\nolinkurl{Tau5Mass.lean}\quad line 61\par
\Needspace{4\baselineskip}\phantomsection\label{loc81}{\sffamily\bfseries\color{Maroon}L081}\quad \nolinkurl{OHSS17.EventClosure.Dtau_cayley_unitary}\par\nobreak\hspace*{3em}\nolinkurl{Tau5Mass.lean}\quad line 67\par
\Needspace{4\baselineskip}\phantomsection\label{loc82}{\sffamily\bfseries\color{Maroon}L082}\quad \nolinkurl{OHSS17.EventClosure.damping_chart_formula}\par\nobreak\hspace*{3em}\nolinkurl{PeriodDamping.lean}\quad line 14\par
\Needspace{4\baselineskip}\phantomsection\label{loc83}{\sffamily\bfseries\color{Maroon}L083}\quad \nolinkurl{OHSS17.EventClosure.damping_sector_split}\par\nobreak\hspace*{3em}\nolinkurl{PeriodDamping.lean}\quad line 18\par
\Needspace{4\baselineskip}\phantomsection\label{loc84}{\sffamily\bfseries\color{Maroon}L084}\quad \nolinkurl{OHSS17.EventClosure.global_defect}\par\nobreak\hspace*{3em}\nolinkurl{RimDefect.lean}\quad line 8\par
\Needspace{4\baselineskip}\phantomsection\label{loc85}{\sffamily\bfseries\color{Maroon}L085}\quad \nolinkurl{OHSS17.EventClosure.defect_support}\par\nobreak\hspace*{3em}\nolinkurl{RimDefect.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc86}{\sffamily\bfseries\color{Maroon}L086}\quad \nolinkurl{OHSS17.EventClosure.defect_kernel_iff}\par\nobreak\hspace*{3em}\nolinkurl{RimDefect.lean}\quad line 32\par
\Needspace{4\baselineskip}\phantomsection\label{loc88}{\sffamily\bfseries\color{Maroon}L088}\quad \nolinkurl{OHSS17.Arms.pure_square}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Arms.lean}\quad line 146\par
\Needspace{4\baselineskip}\phantomsection\label{loc89}{\sffamily\bfseries\color{Maroon}L089}\quad \nolinkurl{OHSS17.EventClosure.minkowski}\par\nobreak\hspace*{3em}\nolinkurl{Coordinates.lean}\quad line 36\par
\Needspace{4\baselineskip}\phantomsection\label{loc91}{\sffamily\bfseries\color{Maroon}L091}\quad \nolinkurl{OHSS17.V22.shellOHSS}\par\nobreak\hspace*{3em}\nolinkurl{AlgebraicObservables22.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc92}{\sffamily\bfseries\color{Maroon}L092}\quad \nolinkurl{OHSS17.V22.mass_nonnegative}\par\nobreak\hspace*{3em}\nolinkurl{AlgebraicObservables22.lean}\quad line 20\par
\Needspace{4\baselineskip}\phantomsection\label{loc93}{\sffamily\bfseries\color{Maroon}L093}\quad \nolinkurl{OHSS17.EventClosure.realMoment}\par\nobreak\hspace*{3em}\nolinkurl{ClockLaw.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc94}{\sffamily\bfseries\color{Maroon}L094}\quad \nolinkurl{OHSS17.EventClosure.hidden}\par\nobreak\hspace*{3em}\nolinkurl{EventClosure.lean}\quad line 63\par
\Needspace{4\baselineskip}\phantomsection\label{loc95}{\sffamily\bfseries\color{Maroon}L095}\quad \nolinkurl{OHSS17.V22.chart_invariants}\par\nobreak\hspace*{3em}\nolinkurl{AlgebraicObservables22.lean}\quad line 22\par
\Needspace{4\baselineskip}\phantomsection\label{loc96}{\sffamily\bfseries\color{Maroon}L096}\quad \nolinkurl{OHSS17.MomentBridge.bridge}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17_MomentBridge.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc99}{\sffamily\bfseries\color{Maroon}L099}\quad \nolinkurl{OHSS17.Events.elapsed}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Events.lean}\quad line 14\par
\Needspace{4\baselineskip}\phantomsection\label{loc100}{\sffamily\bfseries\color{Maroon}L100}\quad \nolinkurl{OHSS17.EventClosure.synchrony}\par\nobreak\hspace*{3em}\nolinkurl{ClockLaw.lean}\quad line 28\par
\Needspace{4\baselineskip}\phantomsection\label{loc101}{\sffamily\bfseries\color{Maroon}L101}\quad \nolinkurl{OHSS17.EventClosure.notAutonomous}\par\nobreak\hspace*{3em}\nolinkurl{ClockLaw.lean}\quad line 36\par
\Needspace{4\baselineskip}\phantomsection\label{loc102}{\sffamily\bfseries\color{Maroon}L102}\quad \nolinkurl{OHSS17.Paper.character_multiplicative}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Classical.lean}\quad line 16\par
\Needspace{4\baselineskip}\phantomsection\label{loc103}{\sffamily\bfseries\color{Maroon}L103}\quad \nolinkurl{OHSS17.Paper.character_orthogonality}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Classical.lean}\quad line 24\par
\Needspace{4\baselineskip}\phantomsection\label{loc104}{\sffamily\bfseries\color{Maroon}L104}\quad \nolinkurl{OHSS17.Paper.moebius_clock_orders}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Classical.lean}\quad line 34\par
\Needspace{4\baselineskip}\phantomsection\label{loc105}{\sffamily\bfseries\color{Maroon}L105}\quad \nolinkurl{OHSS17.TrackB.R06.R06_06b_mobius_sector_split}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/TrackB06_UnifiedPhi.lean}\quad line 289\par
\Needspace{4\baselineskip}\phantomsection\label{loc106}{\sffamily\bfseries\color{Maroon}L106}\quad \nolinkurl{OHSS17.PrimesRiemann.period}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/PrimesRiemann.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc107}{\sffamily\bfseries\color{Maroon}L107}\quad \nolinkurl{OHSS17.PrimesRiemann.not_general}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/PrimesRiemann.lean}\quad line 19\par
\Needspace{4\baselineskip}\phantomsection\label{loc108}{\sffamily\bfseries\color{Maroon}L108}\quad \nolinkurl{OHSS17.V22.Clay.trace_same_slot}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc109}{\sffamily\bfseries\color{Maroon}L109}\quad \nolinkurl{OHSS17.Clay7.BSD.BSD_03_supersingular_mod12_switch_general}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clay7_Extensions.lean}\quad line 90\par
\Needspace{4\baselineskip}\phantomsection\label{loc110}{\sffamily\bfseries\color{Maroon}L110}\quad \nolinkurl{OHSS17.V22.Clay.bsd_slot}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 7\par
\Needspace{4\baselineskip}\phantomsection\label{loc111}{\sffamily\bfseries\color{Maroon}L111}\quad \nolinkurl{OHSS17.Hodge.rational_half}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/Hodge.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc112}{\sffamily\bfseries\color{Maroon}L112}\quad \nolinkurl{OHSS17.Hodge.integral_obstruction}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/Hodge.lean}\quad line 15\par
\Needspace{4\baselineskip}\phantomsection\label{loc113}{\sffamily\bfseries\color{Maroon}L113}\quad \nolinkurl{OHSS17.V22.Clay.hodge_frame}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 17\par
\Needspace{4\baselineskip}\phantomsection\label{loc114}{\sffamily\bfseries\color{Maroon}L114}\quad \nolinkurl{OHSS17.YangMills.arm_metric}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/YangMills.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc115}{\sffamily\bfseries\color{Maroon}L115}\quad \nolinkurl{OHSS17.YangMills.rim_skew}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/YangMills.lean}\quad line 23\par
\Needspace{4\baselineskip}\phantomsection\label{loc116}{\sffamily\bfseries\color{Maroon}L116}\quad \nolinkurl{OHSS17.V22.Clay.yang_frame}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 21\par
\Needspace{4\baselineskip}\phantomsection\label{loc117}{\sffamily\bfseries\color{Maroon}L117}\quad \nolinkurl{OHSS17.YangMills.weighted_obstruction}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/YangMills.lean}\quad line 29\par
\Needspace{4\baselineskip}\phantomsection\label{loc118}{\sffamily\bfseries\color{Maroon}L118}\quad \nolinkurl{OHSS17.YangMills.frozen_increments}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/YangMills.lean}\quad line 9\par
\Needspace{4\baselineskip}\phantomsection\label{loc119}{\sffamily\bfseries\color{Maroon}L119}\quad \nolinkurl{OHSS17.Clay7.NavierStokes.NS_01_clock_laplacian_dirichlet_energy}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clay7_Extensions.lean}\quad line 193\par
\Needspace{4\baselineskip}\phantomsection\label{loc120}{\sffamily\bfseries\color{Maroon}L120}\quad \nolinkurl{OHSS17.Paper.energy_rotation}\par\nobreak\hspace*{3em}\nolinkurl{Paper23/Bridges.lean}\quad line 56\par
\Needspace{4\baselineskip}\phantomsection\label{loc121}{\sffamily\bfseries\color{Maroon}L121}\quad \nolinkurl{OHSS17.PNP.Padded}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/PNP.lean}\quad line 10\par
\Needspace{4\baselineskip}\phantomsection\label{loc122}{\sffamily\bfseries\color{Maroon}L122}\quad \nolinkurl{OHSS17.PNP.width_bound}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Problems/PNP.lean}\quad line 12\par
\Needspace{4\baselineskip}\phantomsection\label{loc123}{\sffamily\bfseries\color{Maroon}L123}\quad \nolinkurl{OHSS17.V22.Clay.join_limit}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 39\par
\Needspace{4\baselineskip}\phantomsection\label{loc124}{\sffamily\bfseries\color{Maroon}L124}\quad \nolinkurl{OHSS17.Clay7.Poincare.POIN_03_combinatorial_euler_characteristics}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clay7_Extensions.lean}\quad line 345\par
\Needspace{4\baselineskip}\phantomsection\label{loc125}{\sffamily\bfseries\color{Maroon}L125}\quad \nolinkurl{OHSS17.V22.Clay.euler_transport}\par\nobreak\hspace*{3em}\nolinkurl{ClayFrame22.lean}\quad line 51\par
\Needspace{4\baselineskip}\phantomsection\label{loc126}{\sffamily\bfseries\color{Maroon}L126}\quad \nolinkurl{OHSS17.Clock.two_channel_pairs_exchange}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Clock.lean}\quad line 140\par
\Needspace{4\baselineskip}\phantomsection\label{loc127}{\sffamily\bfseries\color{Maroon}L127}\quad \nolinkurl{ChannelFrame22.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc128}{\sffamily\bfseries\color{Maroon}L128}\quad \nolinkurl{OHSS17.Clock.incidence_acts}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/Frames.lean}\quad line 38\par
\Needspace{4\baselineskip}\phantomsection\label{loc130}{\sffamily\bfseries\color{Maroon}L130}\quad \nolinkurl{OHSS17.Clock.determinants}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/ChannelAlgebra.lean}\quad line 16\par
\Needspace{4\baselineskip}\phantomsection\label{loc131}{\sffamily\bfseries\color{Maroon}L131}\quad \nolinkurl{OHSS17.Clock.minor_witnesses}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/ChannelAlgebra.lean}\quad line 22\par
\Needspace{4\baselineskip}\phantomsection\label{loc132}{\sffamily\bfseries\color{Maroon}L132}\quad \nolinkurl{OHSS17.V2.Algebra.S05_18_channel_unification_Pi56_Z08_and_40core}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Mask108AndChannels.lean}\quad line 146\par
\Needspace{4\baselineskip}\phantomsection\label{loc133}{\sffamily\bfseries\color{Maroon}L133}\quad \nolinkurl{OHSS17.EventClosure.vault_invisible_kernel_write}\par\nobreak\hspace*{3em}\nolinkurl{WriterVault.lean}\quad line 30\par
\Needspace{4\baselineskip}\phantomsection\label{loc134}{\sffamily\bfseries\color{Maroon}L134}\quad \nolinkurl{OHSS17.EventClosure.vault_three_tick_ker_revelation}\par\nobreak\hspace*{3em}\nolinkurl{WriterHistoryInjectivity.lean}\quad line 188\par
\Needspace{4\baselineskip}\phantomsection\label{loc135}{\sffamily\bfseries\color{Maroon}L135}\quad \nolinkurl{OHSS17.EventClosure.vault_four_tick_active_recovery}\par\nobreak\hspace*{3em}\nolinkurl{WriterHistoryInjectivity.lean}\quad line 155\par
\Needspace{4\baselineskip}\phantomsection\label{loc136}{\sffamily\bfseries\color{Maroon}L136}\quad \nolinkurl{OHSS17.EventClosure.vault_three_tick_ambiguity_witnesses}\par\nobreak\hspace*{3em}\nolinkurl{WriterHistoryInjectivity.lean}\quad line 211\par
\Needspace{4\baselineskip}\phantomsection\label{loc137}{\sffamily\bfseries\color{Maroon}L137}\quad \nolinkurl{OHSS17.EventClosure.vault_three_tick_allowed_write_unique}\par\nobreak\hspace*{3em}\nolinkurl{WriterHistoryInjectivity.lean}\quad line 229\par
\Needspace{4\baselineskip}\phantomsection\label{loc139}{\sffamily\bfseries\color{Maroon}L139}\quad \nolinkurl{History22.lean}\quad (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc140}{\sffamily\bfseries\color{Maroon}L140}\quad \nolinkurl{OHSS17.V22.third_survives}\par\nobreak\hspace*{3em}\nolinkurl{History22.lean}\quad line 36\par

\Needspace{4\baselineskip}\phantomsection\label{loc141}{\sffamily\bfseries\color{Maroon}L141}\quad \nolinkurl{OHSS17.EventClosure.damping_D14_vs_D2_unification}\par\nobreak\hspace*{3em}\nolinkurl{DampingAndLambdaLadder.lean}\quad line 31\par
\Needspace{4\baselineskip}\phantomsection\label{loc142}{\sffamily\bfseries\color{Maroon}L142}\quad \nolinkurl{OHSS17.EventClosure.commTauU_eq_tauH}\par\nobreak\hspace*{3em}\nolinkurl{MassDampingBridge.lean}\quad line 35\par
\Needspace{4\baselineskip}\phantomsection\label{loc143}{\sffamily\bfseries\color{Maroon}L143}\quad \nolinkurl{OHSS17.EventClosure.commTauU_sq}\par\nobreak\hspace*{3em}\nolinkurl{MassDampingBridge.lean}\quad line 41\par
\Needspace{4\baselineskip}\phantomsection\label{loc144}{\sffamily\bfseries\color{Maroon}L144}\quad \nolinkurl{OHSS17.EventClosure.commDtauU_norm_eq_damping}\par\nobreak\hspace*{3em}\nolinkurl{MassDampingBridge.lean}\quad line 55\par
\Needspace{4\baselineskip}\phantomsection\label{loc145}{\sffamily\bfseries\color{Maroon}L145}\quad \nolinkurl{OHSS17.EventClosure.mass_damping_master_unification}\par\nobreak\hspace*{3em}\nolinkurl{MassDampingBridge.lean}\quad line 62\par
\Needspace{4\baselineskip}\phantomsection\label{loc146}{\sffamily\bfseries\color{Maroon}L146}\quad \nolinkurl{OHSS17.EventClosure.grand_12d_unification_on_Nminus}\par\nobreak\hspace*{3em}\nolinkurl{MassDampingBridge.lean}\quad line 123\par
\Needspace{4\baselineskip}\phantomsection\label{loc147}{\sffamily\bfseries\color{Maroon}L147}\quad \nolinkurl{OHSS17.EventClosure.S3_order_six_distinct}\par\nobreak\hspace*{3em}\nolinkurl{TriadTransportS3.lean}\quad line 50\par
\Needspace{4\baselineskip}\phantomsection\label{loc148}{\sffamily\bfseries\color{Maroon}L148}\quad \nolinkurl{OHSS17.EventClosure.transport_linear_vs_sequential}\par\nobreak\hspace*{3em}\nolinkurl{TriadTransportS3.lean}\quad line 65\par
\Needspace{4\baselineskip}\phantomsection\label{loc149}{\sffamily\bfseries\color{Maroon}L149}\quad \nolinkurl{OHSS17.EventClosure.transport_sequential_nonvanishing_witness}\par\nobreak\hspace*{3em}\nolinkurl{TriadTransportS3.lean}\quad line 70\par
\Needspace{4\baselineskip}\phantomsection\label{loc150}{\sffamily\bfseries\color{Maroon}L150}\quad \nolinkurl{OHSS17.V2.Algebra.S05_04_raw289_census_and_two_tick_automorphism}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Open24OpExt.lean}\quad line 76\par
\Needspace{4\baselineskip}\phantomsection\label{loc151}{\sffamily\bfseries\color{Maroon}L151}\quad \nolinkurl{OHSS17.V2.Algebra.S05_05_open24_farkas_nogo_and_bridge_uniqueness}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Open24OpExt.lean}\quad line 118\par
\Needspace{4\baselineskip}\phantomsection\label{loc152}{\sffamily\bfseries\color{Maroon}L152}\quad \nolinkurl{OHSS17.V2.Algebra.open24_circulant_middle_nucleus_2D}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Open24UniquenessAndLegacyAudit.lean}\quad line 53\par
\Needspace{4\baselineskip}\phantomsection\label{loc153}{\sffamily\bfseries\color{Maroon}L153}\quad \nolinkurl{OHSS17.V2.Algebra.open24_cubic_four_solutions}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Open24UniquenessAndLegacyAudit.lean}\quad line 78\par
\Needspace{4\baselineskip}\phantomsection\label{loc154}{\sffamily\bfseries\color{Maroon}L154}\quad \nolinkurl{OHSS17.V2.Algebra.legacy_pdf_centrality_refuted}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Open24UniquenessAndLegacyAudit.lean}\quad line 109\par
\Needspace{4\baselineskip}\phantomsection\label{loc155}{\sffamily\bfseries\color{Maroon}L155}\quad \nolinkurl{OHSS17.EvenClockAudit.normalization}\par\nobreak\hspace*{3em}\nolinkurl{EvenClockAudit.lean}\quad line 18\par
\Needspace{4\baselineskip}\phantomsection\label{loc156}{\sffamily\bfseries\color{Maroon}L156}\quad \nolinkurl{OHSS17.EvenClockAudit.compact_brackets}\par\nobreak\hspace*{3em}\nolinkurl{EvenClockAudit.lean}\quad line 25\par
\Needspace{4\baselineskip}\phantomsection\label{loc157}{\sffamily\bfseries\color{Maroon}L157}\quad \nolinkurl{OHSS17.EvenClockAudit.arm_clock_link}\par\nobreak\hspace*{3em}\nolinkurl{EvenClockAudit.lean}\quad line 38\par
\Needspace{4\baselineskip}\phantomsection\label{loc158}{\sffamily\bfseries\color{Maroon}L158}\quad \nolinkurl{OHSS17.Clock.full_clock_obstruction}\par\nobreak\hspace*{3em}\nolinkurl{ClockBoundary.lean}\quad line 13\par
\Needspace{4\baselineskip}\phantomsection\label{loc159}{\sffamily\bfseries\color{Maroon}L159}\quad \nolinkurl{OHSS17.Publication.bracket_image}\par\nobreak\hspace*{3em}\nolinkurl{ChapterChecks.lean}\quad line 17\par
\Needspace{4\baselineskip}\phantomsection\label{loc160}{\sffamily\bfseries\color{Maroon}L160}\quad \nolinkurl{OHSS17.SpinBridge81.q123_on_W_exact_locked_sign}\par\nobreak\hspace*{3em}\nolinkurl{SpinBridge81.lean}\quad line 95\par
\Needspace{4\baselineskip}\phantomsection\label{loc161}{\sffamily\bfseries\color{Maroon}L161}\quad \nolinkurl{OHSS17.SpinBridge81.q123_sq_on_W_exact}\par\nobreak\hspace*{3em}\nolinkurl{SpinBridge81.lean}\quad line 105\par
\Needspace{4\baselineskip}\phantomsection\label{loc162}{\sffamily\bfseries\color{Maroon}L162}\quad \nolinkurl{OHSS17.GaugeLatticeSU2Bridge.wilson_12plaquettes_gauge_invariant}\par\nobreak\hspace*{3em}\nolinkurl{GaugeLatticeSU2Bridge.lean}\quad line 52\par
\Needspace{4\baselineskip}\phantomsection\label{loc163}{\sffamily\bfseries\color{Maroon}L163}\quad \nolinkurl{OHSS17.GaugeLatticeSU2Bridge.gauge_su2_from_PiT_casimir_singlet_and_zero_anomaly}\par\nobreak\hspace*{3em}\nolinkurl{GaugeLatticeSU2Bridge.lean}\quad line 134\par
\Needspace{4\baselineskip}\phantomsection\label{loc164}{\sffamily\bfseries\color{Maroon}L164}\quad \nolinkurl{OHSS17.GaugeLatticeSU2Bridge.connes_spectral_action_moments}\par\nobreak\hspace*{3em}\nolinkurl{GaugeLatticeSU2Bridge.lean}\quad line 163\par
\Needspace{4\baselineskip}\phantomsection\label{loc165}{\sffamily\bfseries\color{Maroon}L165}\quad \nolinkurl{OHSS17.GaugeLatticeSU2Bridge.discrete_noether_charge_conservation}\par\nobreak\hspace*{3em}\nolinkurl{GaugeLatticeSU2Bridge.lean}\quad line 178\par
\Needspace{4\baselineskip}\phantomsection\label{loc166}{\sffamily\bfseries\color{Maroon}L166}\quad \nolinkurl{OHSS17.V2.Physics.Strict.fib_pell_biquadratic_certificate}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Physics/StrictPhysicsConstitution.lean}\quad line 61\par
\Needspace{4\baselineskip}\phantomsection\label{loc167}{\sffamily\bfseries\color{Maroon}L167}\quad \nolinkurl{OHSS17.V2.Physics.Strict.triple_bridge_constitution_summary}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Physics/StrictPhysicsConstitution.lean}\quad line 116\par
\Needspace{4\baselineskip}\phantomsection\label{loc168}{\sffamily\bfseries\color{Maroon}L168}\quad \nolinkurl{OHSS17.V2.Algebra.S05_01_unified_clock_chain_and_P3_kernel}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/ClockChain.lean}\quad line 29\par
\Needspace{4\baselineskip}\phantomsection\label{loc169}{\sffamily\bfseries\color{Maroon}L169}\quad \nolinkurl{OHSS17.V2.Algebra.S05_10_vault_spectral_anatomy_and_PiT_split}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/VaultAndSubspaces.lean}\quad line 31\par
\Needspace{4\baselineskip}\phantomsection\label{loc170}{\sffamily\bfseries\color{Maroon}L170}\quad \nolinkurl{OHSS17.V2.Algebra.S05_17_signed_monomial_D12_times_pm1_hierarchy}\par\nobreak\hspace*{3em}\nolinkurl{OHSS17/V2/Algebra/Mask108AndChannels.lean}\quad line 45\par
\Needspace{4\baselineskip}\phantomsection\label{loc171}{\sffamily\bfseries\color{Maroon}L171}\quad \nolinkurl{OHSS17/CliffordOscillator.lean} (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc172}{\sffamily\bfseries\color{Maroon}L172}\quad \nolinkurl{OHSS17/AnchorRigidity.lean} (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc173}{\sffamily\bfseries\color{Maroon}L173}\quad \nolinkurl{OHSS17/ArmClassification.lean} (module)\par
\Needspace{4\baselineskip}\phantomsection\label{loc174}{\sffamily\bfseries\color{Maroon}L174}\quad \nolinkurl{OHSS17/V2/RelativityQuantumArrow/RelativityQuantumCore.lean} (module)\par

\endgroup\clearpage\appendix
\setcounter{tocdepth}{1}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\fancyhead[R]{\small\sffamily Formal appendix}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{ink}}{\textcolor{Maroon}{\thesubsection}}{.8em}{}
\fancyfoot[L]{\footnotesize\sffamily OHSS-17\quad / \quad Formal appendix}
\small\linespread{1.0}\selectfont
\section{Inherited proofs included in Lean V2.3}
This atlas preserves the 130 declarations in the inherited V22 namespace. A name beginning with \nolinkurl{OHSS17.V22} is a live identifier in the V2.3 import graph. The set of selected signatures later in the appendix is a separate sample. For proofs that depend on surrounding definitions use the complete corresponding file.
\Needspace{9\baselineskip}\subsection{bsd slot}\label{bsd-slot}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.bsd_slot}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), ↑p = 7 ↔ OHSS17.V22.rimNumber p j % 3 = 2 ∧ OHSS17.V22.rimNumber p j % 4 = 3
\end{verbatim}

\begin{verbatim}
theorem bsd_slot (p : Address) (j : ℕ) :
    (p.val=7 ↔ (rimNumber p j%3=2 ∧ rimNumber p j%4=3)) := by
  have h := (BSD.BSD_03_supersingular_mod12_switch_general (rimNumber p j)
    (by unfold rimNumber; omega)).2.2
  unfold rimNumber at *
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{euler transport}\label{euler-transport}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.euler_transport}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (g : OHSS17.Address → ℕ) (t : ℕ), (∀ (p : OHSS17.Address), OHSS17.Clay7.Poincare.eulerSurface (g (OHSS17.V22.algAt p t)) = 2) ↔ ∀ (r : OHSS17.Address), g r = 0
\end{verbatim}

\begin{verbatim}
theorem euler_transport (g : Address → ℕ) (t : ℕ) :
    (∀ p, Poincare.eulerSurface (g (algAt p t))=2) ↔ ∀ r, g r=0 := by
  constructor
  · intro h r
    obtain ⟨p,e⟩ := (frame_permutation t).2 r
    rw [←e]
    exact (Poincare.POIN_03_combinatorial_euler_characteristics _).2.2.2.mp (h p)
  · intro h p
    exact (Poincare.POIN_03_combinatorial_euler_characteristics _).2.2.2.mpr (h _)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{frame permutation}\label{frame-permutation}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.frame_permutation}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (t : ℕ), Function.Bijective fun p => OHSS17.V22.algAt p t
\end{verbatim}

\begin{verbatim}
theorem frame_permutation (t : ℕ) : Function.Bijective (fun p => algAt p t) := by
  constructor
  · intro p q h
    have a := congrArg (fun r => posAt r t) h
    simpa only [(positive_ccw p t).2.2,(positive_ccw q t).2.2] using a
  · intro r
    exact ⟨posAt r t,(positive_ccw r t).2.1⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{hodge frame}\label{hodge-frame}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.hodge_frame}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (t : ℕ),   let k := ⟨↑(OHSS17.V22.algAt 0 t) % 4, ⋯⟩;   OHSS17.Partial.sq k + OHSS17.Partial.sq (OHSS17.Partial.after k) = (0, 6)
\end{verbatim}

\begin{verbatim}
theorem hodge_frame (t : ℕ) :
    let k := (⟨(algAt 0 t).val%4,by omega⟩ : Fin 4)
    Partial.sq k + Partial.sq (Partial.after k) = (0,6) := by
  exact (Partial.consecutive _).1
\end{verbatim}

\Needspace{9\baselineskip}\subsection{join limit}\label{join-limit}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.join_limit}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (w : ℕ), 5 ≤ w → ∀ (a b : Matrix (Fin (2 ^ w)) (Fin (2 ^ w)) ℝ), OHSS17.PNP.Padded (2 ^ w) (2 + 3 + 12) a → a * b ≠ 1 ∧ 17 < 2 ^ w
\end{verbatim}

\begin{verbatim}
theorem join_limit (w : ℕ) (hw : 5≤w)
    (a b : Matrix (Fin (2^w)) (Fin (2^w)) ℝ)
    (h : PNP.Padded _ (2+3+12) a) : a*b ≠ 1 ∧ 17<2^w := by
  have hpow : 2^5 ≤ 2^w := Nat.pow_le_pow_right (by decide) hw
  exact ⟨PNP.single_join w hw a b h,by omega⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{trace same slot}\label{trace-same-slot}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.trace_same_slot}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ) (a : OHSS17.Address → OHSS17.Address → ℤ), OHSS17.PrimesRiemann.trTurn (OHSS17.V22.rimNumber p (j + 1)) a = OHSS17.PrimesRiemann.trTurn (OHSS17.V22.rimNumber p j) a
\end{verbatim}

\begin{verbatim}
theorem trace_same_slot (p : Address) (j : ℕ) (a : Address → Address → ℤ) :
    PrimesRiemann.trTurn (rimNumber p (j+1)) a=PrimesRiemann.trTurn (rimNumber p j) a := by
  rw [show rimNumber p (j+1)=rimNumber p j+12 by unfold rimNumber; omega]
  exact PrimesRiemann.period _ _
\end{verbatim}

\Needspace{9\baselineskip}\subsection{viscous zero}\label{viscous-zero}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.viscous_zero}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (u : OHSS17.Address → ℤ) (t : ℕ), (OHSS17.Clay7.NavierStokes.dirichlet12 fun p => u (OHSS17.V22.algAt p t)) = 0 ↔ ∀ (p : OHSS17.Address), u p = u 0
\end{verbatim}

\begin{verbatim}
theorem viscous_zero (u : Address → ℤ) (t : ℕ) :
    dirichlet12 (fun p => u (algAt p t))=0 ↔ ∀ p, u p=u 0 := by
  rw [(NS_01_clock_laplacian_dirichlet_energy _).2.2]
  constructor
  · intro h p
    have a := h (posAt p t)
    have b := h (posAt 0 t)
    simp only [(positive_ccw p t).2.1,(positive_ccw 0 t).2.1] at a b
    exact a.trans b.symm
  · intro h i
    exact (h _).trans (h _).symm
\end{verbatim}

\Needspace{9\baselineskip}\subsection{yang frame}\label{yang-frame}

{\footnotesize \nolinkurl{OHSS17.V22.Clay.yang_frame}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ClayFrame22.lean}}

\begin{verbatim}
∀ (p q : OHSS17.Address) (t : ℕ),   let i := OHSS17.V22.algAt p t;   let j := OHSS17.V22.algAt q t;   OHSS17.Clock.metric (OHSS17.Partial.advance i 5) j - OHSS17.Clock.metric (OHSS17.Partial.advance i 7) j + (OHSS17.Clock.metric i (OHSS17.Partial.advance j 5) - OHSS17.Clock.metric i (OHSS17.Partial.advance j 7)) = 0
\end{verbatim}

\begin{verbatim}
theorem yang_frame (p q : Address) (t : ℕ) :
    let i := algAt p t
    let j := algAt q t
    Clock.metric (Partial.advance i 5) j - Clock.metric (Partial.advance i 7) j +
      (Clock.metric i (Partial.advance j 5)-Clock.metric i (Partial.advance j 7))=0 := by
  exact YangMills.rim_skew _ _
\end{verbatim}

\Needspace{9\baselineskip}\subsection{actual edge}\label{actual-edge}

{\footnotesize \nolinkurl{OHSS17.V22.actual_edge}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (s : OHSS17.Writers.Record) (a b : OHSS17.Writers.Letter), OHSS17.Writers.legal (OHSS17.Writers.write s a) b ↔ OHSS17.V22.overlapEdge (OHSS17.V22.diagCode a) (OHSS17.V22.diagCode b) = Bool.true
\end{verbatim}

\begin{verbatim}
theorem actual_edge (s : Record) (a b : Letter) :
    legal (write s a) b ↔ overlapEdge (diagCode a) (diagCode b)=true := by
  cases a <;> cases b <;> simp [legal,write,diagCode,overlapEdge] <;> decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{anchor distinct}\label{anchor-distinct}

{\footnotesize \nolinkurl{OHSS17.V22.anchor_distinct}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
OHSS17.Closure.h ≠ OHSS17.Closure.one ∧ OHSS17.Closure.mul OHSS17.Closure.h OHSS17.Closure.h = OHSS17.Closure.one
\end{verbatim}

\begin{verbatim}
theorem anchor_distinct : (Closure.h : Closure.State ℤ) ≠ Closure.one ∧
    Closure.mul (Closure.h : Closure.State ℤ) Closure.h=Closure.one :=
  ⟨by decide,Closure.h_square⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{arm embedding}\label{arm-embedding}

{\footnotesize \nolinkurl{OHSS17.V22.arm_embedding}\quad\textcolor{Maroon}{/}\quad \nolinkurl{EventReference22.lean}}

\begin{verbatim}
∀ (i : Fin 3), OHSS17.V22.armPos i = OHSS17.ArmRimBridge.idx4 0 i ∧ ∀ (t : Fin 12), OHSS17.Partial.table (OHSS17.V22.fixedArm i) (OHSS17.V22.pointsTo i ↑t) = OHSS17.Entry.forbidden ∧ OHSS17.Partial.table (OHSS17.V22.pointsTo i ↑t) (OHSS17.V22.fixedArm i) = OHSS17.Entry.forbidden
\end{verbatim}

\begin{verbatim}
theorem arm_embedding : ∀ i : Fin 3, armPos i=ArmRimBridge.idx4 0 i ∧
    (∀ t : Fin 12, Partial.table (fixedArm i) (pointsTo i t.val)=.forbidden ∧
      Partial.table (pointsTo i t.val) (fixedArm i)=.forbidden) := by decide +kernel
\end{verbatim}

\Needspace{9\baselineskip}\subsection{arm reference exact}\label{arm-reference-exact}

{\footnotesize \nolinkurl{OHSS17.V22.arm_reference_exact}\quad\textcolor{Maroon}{/}\quad \nolinkurl{EventReference22.lean}}

\begin{verbatim}
OHSS17.V22.fixedArm 0 = 1 ∧ OHSS17.V22.pointsTo 0 0 = 4 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 0) = 0 ∧ OHSS17.V22.fixedArm 1 = 2 ∧ OHSS17.V22.pointsTo 1 0 = 8 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 1) = 120 ∧ OHSS17.V22.fixedArm 2 = 3 ∧ OHSS17.V22.pointsTo 2 0 = 12 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 2) = 240
\end{verbatim}

\begin{verbatim}
theorem arm_reference_exact :
    fixedArm 0=1 ∧ pointsTo 0 0=4 ∧ degrees (armPos 0)=0 ∧
    fixedArm 1=2 ∧ pointsTo 1 0=8 ∧ degrees (armPos 1)=120 ∧
    fixedArm 2=3 ∧ pointsTo 2 0=12 ∧ degrees (armPos 2)=240 := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{bijective letters}\label{bijective-letters}

{\footnotesize \nolinkurl{OHSS17.V22.bijective_letters}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
(∀ (a b : Fin 3), OHSS17.V22.diagCode (OHSS17.Writers.atIndex a) = OHSS17.V22.diagCode (OHSS17.Writers.atIndex b) → a = b) ∧ ∀ (x : Fin 4), x ≠ 0 ↔ ∃ i, OHSS17.V22.diagCode (OHSS17.Writers.atIndex i) = x
\end{verbatim}

\begin{verbatim}
theorem bijective_letters : (∀ a b : Fin 3, diagCode (atIndex a)=diagCode (atIndex b) → a=b) ∧
    (∀ x : Fin 4, x≠0 ↔ ∃ i : Fin 3, diagCode (atIndex i)=x) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{bit not full history}\label{bit-not-full-history}

{\footnotesize \nolinkurl{OHSS17.V22.bit_not_full_history}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
OHSS17.V22.residueSlot 5 = OHSS17.V22.residueSlot 29 ∧ OHSS17.V22.bitAt 5 2 = OHSS17.V22.bitAt 29 2 ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T 5) = OHSS17.V22.residueSlot (OHSS17.Z02.T 29) ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.Z02.T 5)) ≠ OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.Z02.T 29))
\end{verbatim}

\begin{verbatim}
theorem bit_not_full_history : residueSlot 5=residueSlot 29 ∧
    bitAt 5 2=bitAt 29 2 ∧ residueSlot (T 5)=residueSlot (T 29) ∧
    residueSlot (T (T 5))≠residueSlot (T (T 29)) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{block gate}\label{block-gate}

{\footnotesize \nolinkurl{OHSS17.V22.block_gate}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GoldenRun22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.mabBlock n ↔ n % 16 = 11
\end{verbatim}

\begin{verbatim}
theorem block_gate (n : ℕ) : mabBlock n ↔ n%16=11 := by
  unfold mabBlock diagClass T
  split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{block scale}\label{block-scale}

{\footnotesize \nolinkurl{OHSS17.V22.block_scale}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GoldenRun22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.mabBlock n → 8 * (OHSS17.Z02.run 3 n + 5) = 9 * (n + 5) ∧ OHSS17.Z02.run 3 n % 2 = 1
\end{verbatim}

\begin{verbatim}
theorem block_scale (n : ℕ) (h : mabBlock n) :
    8*(run 3 n+5)=9*(n+5) ∧ run 3 n%2=1 := by
  have g := (block_gate n).mp h
  change 8*(T (T (T n))+5)=9*(n+5) ∧ T (T (T n))%2=1
  unfold T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{boundary cases}\label{boundary-cases}

{\footnotesize \nolinkurl{OHSS17.V22.boundary_cases}\quad\textcolor{Maroon}{/}\quad \nolinkurl{NaturalChart22.lean}}

\begin{verbatim}
OHSS17.V22.locate 0 = Option.none ∧ OHSS17.V22.locate (OHSS17.Z02.T 4) = Option.some (OHSS17.V22.Site.arm 1) ∧ OHSS17.V22.locate (OHSS17.Z02.T 6) = Option.some (OHSS17.V22.Site.arm 2) ∧ OHSS17.V22.locate (OHSS17.Z02.T 3) = Option.some (OHSS17.V22.Site.rim 1 0) ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T 4) = 10 ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T 6) = 11 ∧ OHSS17.V22.locate 16 = Option.some (OHSS17.V22.Site.rim 0 1)
\end{verbatim}

\begin{verbatim}
theorem boundary_cases :
    locate 0=none ∧ locate (T 4)=some (.arm 1) ∧ locate (T 6)=some (.arm 2) ∧
    locate (T 3)=some (.rim 1 0) ∧ residueSlot (T 4)=10 ∧ residueSlot (T 6)=11 ∧
    locate 16=some (.rim 0 1) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{carry and address}\label{carry-and-address}

{\footnotesize \nolinkurl{OHSS17.V22.carry_and_address}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), 4 ≤ OHSS17.Z02.T (OHSS17.V22.rimNumber p j) → OHSS17.V22.locate (OHSS17.Z02.T (OHSS17.V22.rimNumber p j)) = Option.some (OHSS17.V22.Site.rim (OHSS17.V22.posAt (OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.V22.rimNumber p 0))) (6 * (j % 2))) ((if ↑p % 2 = 0 then 1 else 3) * ↑(j / 2) + OHSS17.V22.lapCarry p (j % 2)).toNat)
\end{verbatim}

\begin{verbatim}
theorem carry_and_address (p : Address) (j : ℕ) (h : 4 ≤ T (rimNumber p j)) :
    locate (T (rimNumber p j)) =
      some (.rim (posAt (residueSlot (T (rimNumber p 0))) (6*(j%2)))
        (Int.toNat ((if p.val%2=0 then 1 else 3)*(↑(j/2):ℤ)+lapCarry p (j%2)))) := by
  rw [←lap_address,←lap_index_update_exact p j h]
  simp only [locate,if_neg (show T (rimNumber p j) ≠ 0 by omega),
    dif_neg (show ¬T (rimNumber p j)<4 by omega),Int.toNat_natCast]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{channel action}\label{channel-action}

{\footnotesize \nolinkurl{OHSS17.V22.channel_action}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ChannelFrame22.lean}}

\begin{verbatim}
∀ (i j : OHSS17.Address),   OHSS17.Clock.six 0 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 2 i j ∧     OHSS17.Clock.six 2 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 0 i j ∧ OHSS17.Clock.six 1 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 3 i j ∧ OHSS17.Clock.six 3 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 1 i j ∧ OHSS17.Clock.six 4 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 4 i j ∧ OHSS17.Clock.six 5 (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1) = OHSS17.Clock.six 5 i j
\end{verbatim}

\begin{verbatim}
theorem channel_action : ∀ i j : Address,
    six 0 (posAt i 1) (posAt j 1)=six 2 i j ∧
    six 2 (posAt i 1) (posAt j 1)=six 0 i j ∧
    six 1 (posAt i 1) (posAt j 1)=six 3 i j ∧
    six 3 (posAt i 1) (posAt j 1)=six 1 i j ∧
    six 4 (posAt i 1) (posAt j 1)=six 4 i j ∧
    six 5 (posAt i 1) (posAt j 1)=six 5 i j := by decide +kernel
\end{verbatim}

\Needspace{9\baselineskip}\subsection{channel modes}\label{channel-modes}

{\footnotesize \nolinkurl{OHSS17.V22.channel_modes}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ChannelFrame22.lean}}

\begin{verbatim}
∀ (i j : OHSS17.Address),   let old := fun k => OHSS17.Clock.six k i j;   let new := fun k => OHSS17.Clock.six k (OHSS17.V22.posAt i 1) (OHSS17.V22.posAt j 1);   new 0 + new 2 = old 0 + old 2 ∧ new 1 + new 3 = old 1 + old 3 ∧ new 4 = old 4 ∧ new 5 = old 5 ∧ new 0 - new 2 = -(old 0 - old 2) ∧ new 1 - new 3 = -(old 1 - old 3)
\end{verbatim}

\begin{verbatim}
theorem channel_modes (i j : Address) :
    let old := fun k => six k i j
    let new := fun k => six k (posAt i 1) (posAt j 1)
    new 0+new 2=old 0+old 2 ∧ new 1+new 3=old 1+old 3 ∧
    new 4=old 4 ∧ new 5=old 5 ∧ new 0-new 2= -(old 0-old 2) ∧
    new 1-new 3= -(old 1-old 3) := by
  obtain ⟨a,b,c,d,e,f⟩ := channel_action i j
  simp [a,b,c,d,e,f,add_comm,neg_sub]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{chart invariants}\label{chart-invariants}

{\footnotesize \nolinkurl{OHSS17.V22.chart_invariants}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), OHSS17.V22.energyOHSS (OHSS17.EventClosure.U z) = OHSS17.V22.energyOHSS z ∧ OHSS17.V22.massSquaredOHSS (OHSS17.EventClosure.U z) = OHSS17.V22.massSquaredOHSS z ∧ OHSS17.V22.momentumOHSS (OHSS17.EventClosure.U z) = OHSS17.EventClosure.C (OHSS17.V22.momentumOHSS z)
\end{verbatim}

\begin{verbatim}
theorem chart_invariants (z : Z) :
    energyOHSS (U z)=energyOHSS z ∧ massSquaredOHSS (U z)=massSquaredOHSS z ∧
    momentumOHSS (U z)=C (momentumOHSS z) := by
  obtain ⟨a,b,c,_,e,_⟩ := laws z
  refine ⟨a,?_,e⟩
  unfold massSquaredOHSS
  rw [b,c]; ring
\end{verbatim}

\Needspace{9\baselineskip}\subsection{chart progression}\label{chart-progression}

{\footnotesize \nolinkurl{OHSS17.V22.chart_progression}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.rimNumber p j = OHSS17.Z03.progression12 (4 + ↑p) j
\end{verbatim}

\begin{verbatim}
theorem chart_progression (p : Address) (j : ℕ) :
    rimNumber p j=progression12 (4+p.val) j := by
  unfold rimNumber progression12; omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{child turn}\label{child-turn}

{\footnotesize \nolinkurl{OHSS17.V22.child_turn}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.childRead (n + 12) = OHSS17.Clock.turn 6 (OHSS17.V22.childRead n)
\end{verbatim}

\begin{verbatim}
theorem child_turn (n : ℕ) : childRead (n+12)=turn 6 (childRead n) := by
  funext i
  simp only [childRead,Clock.delta,Fin.ext_iff,turn,residueSlot,lap_step]
  split_ifs <;> first | rfl | omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{closed start}\label{closed-start}

{\footnotesize \nolinkurl{OHSS17.V22.closed_start}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (n : ℕ) (w : List OHSS17.Writers.Letter), OHSS17.V22.emits n w → n % 2 = 1 → ∃ z, OHSS17.Events.run OHSS17.Writers.seed 0 w = Option.some (z, w.length) ∧ (z.bit = Bool.false ↔ OHSS17.Z02.run w.length n % 2 = 1)
\end{verbatim}

\begin{verbatim}
theorem closed_start (n : ℕ) (w : List Letter) (h : emits n w) (ho : n%2=1) :
    ∃ z, Events.run seed 0 w=some (z,w.length) ∧
      (z.bit=false ↔ Z02.run w.length n%2=1) := by
  obtain ⟨z,a,b⟩ := emits_legal n w seed 0 h (by simp [seed,ho])
  refine ⟨z,by simpa using a,?_⟩
  rw [b]; simp
\end{verbatim}

\Needspace{9\baselineskip}\subsection{closure channels}\label{closure-channels}

{\footnotesize \nolinkurl{OHSS17.V22.closure_channels}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (n : ℕ),   let z := OHSS17.Partial.sq (OHSS17.V22.activeDiag n 0);   z.1 + z.2 = 3 ∧ z.1 - z.2 = 3 - 12 * ↑(n % 2)
\end{verbatim}

\begin{verbatim}
theorem closure_channels (n : ℕ) :
    let z := Partial.sq (activeDiag n 0)
    z.1+z.2=3 ∧ z.1-z.2=3-12*(↑(n%2):ℤ) := by
  delta Partial.sq
  simp only [activeDiag,algAt,residueSlot]
  split <;> simp only at * <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{closure step}\label{closure-step}

{\footnotesize \nolinkurl{OHSS17.V22.closure_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (n : ℕ), 12 * ↑(OHSS17.Z02.T n) = 6 * ↑n + (2 * ↑n + 1) * OHSS17.V22.anchorRead n 0
\end{verbatim}

\begin{verbatim}
theorem closure_step (n : ℕ) :
    12*(T n:ℤ)=6*(n:ℤ)+(2*(n:ℤ)+1)*anchorRead n 0 := by
  rw [(phase_recovery n 0).1,Nat.add_zero]
  unfold T
  split
  · rename_i h; rw [h]; simp; omega
  · have h : n%2=1 := by omega
    rw [h]; simp; omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{composite slot}\label{composite-slot}

{\footnotesize \nolinkurl{OHSS17.V22.composite_slot}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
OHSS17.Z02.P (OHSS17.V22.rimNumber 9 1) ∧ ¬Nat.Prime (OHSS17.V22.rimNumber 9 1) ∧ OHSS17.V22.rimNumber 9 1 ^ 2 % 24 = 1
\end{verbatim}

\begin{verbatim}
theorem composite_slot : P (rimNumber 9 1) ∧ ¬Nat.Prime (rimNumber 9 1) ∧
    (rimNumber 9 1)^2%24=1 := by unfold P; decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{count fibonacci}\label{count-fibonacci}

{\footnotesize \nolinkurl{OHSS17.V22.count_fibonacci}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (k : ℕ), OHSS17.V22.admissibleCount k Bool.true = Nat.fib (k + 2) ∧ OHSS17.V22.admissibleCount k Bool.false = Nat.fib (k + 1)
\end{verbatim}

\begin{verbatim}
theorem count_fibonacci (k : ℕ) :
    admissibleCount k true=Nat.fib (k+2) ∧ admissibleCount k false=Nat.fib (k+1) := by
  induction k with
  | zero => decide
  | succ k ih =>
    simp only [admissibleCount,ih.1,ih.2]
    constructor
    · rw [show k+1+2=(k+1)+2 by rfl,Nat.fib_add_two (n:=k+1),Nat.add_comm]
    · trivial
\end{verbatim}

\Needspace{9\baselineskip}\subsection{cycles exact}\label{cycles-exact}

{\footnotesize \nolinkurl{OHSS17.V22.cycles_exact}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (k n : ℕ), n % 2 = 1 ∧ OHSS17.V22.emits n (OHSS17.Events.cycles k) ↔ OHSS17.V22.mabRepeat k n
\end{verbatim}

\begin{verbatim}
theorem cycles_exact (k n : ℕ) :
    (n%2=1 ∧ emits n (Events.cycles k)) ↔ mabRepeat k n := by
  induction k generalizing n with
  | zero => simp [Events.cycles,emits,mabRepeat]
  | succ k ih =>
    have e : emits n (Events.cycles (k+1)) ↔
        mabBlock n ∧ emits (Z02.run 3 n) (Events.cycles k) := by
      simp [Events.cycles,emits,mabBlock,diagCode,Z02.run,
        show (3 : Fin 4).val=3 by rfl,and_assoc]
    rw [e,mabRepeat,←ih]
    constructor
    · exact fun h => ⟨h.2.1,(block_scale n h.2.1).2,h.2.2⟩
    · intro h
      have a := (block_gate n).mp h.1
      exact ⟨by omega,h.1,h.2.2⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{damping at grid}\label{damping-at-grid}

{\footnotesize \nolinkurl{OHSS17.V22.damping_at_grid}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ChannelFrame22.lean}}

\begin{verbatim}
∀ (p q : OHSS17.Address) (t : ℕ) (k : Fin 6),   let i := OHSS17.V22.algAt p t;   let j := OHSS17.V22.algAt q t;   2 * OHSS17.Clock.six k i j - OHSS17.Clock.six k (OHSS17.Clock.advance i 10) j - OHSS17.Clock.six k (OHSS17.Clock.advance i 2) j = 2 * OHSS17.Clock.six k i j - OHSS17.Clock.six k i (OHSS17.Clock.advance j 2) - OHSS17.Clock.six k i (OHSS17.Clock.advance j 10)
\end{verbatim}

\begin{verbatim}
theorem damping_at_grid (p q : Address) (t : ℕ) (k : Fin 6) :
    let i := algAt p t
    let j := algAt q t
    2*six k i j - six k (advance i 10) j - six k (advance i 2) j =
    2*six k i j - six k i (advance j 2) - six k i (advance j 10) :=
  damping_commutes _ _ _
\end{verbatim}

\Needspace{9\baselineskip}\subsection{debruijn step}\label{debruijn-step}

{\footnotesize \nolinkurl{OHSS17.V22.debruijn_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass (OHSS17.Z02.T n) = OHSS17.V22.bitAt n 1 + 2 * OHSS17.V22.bitAt n 2
\end{verbatim}

\begin{verbatim}
theorem debruijn_step (n : ℕ) : diagClass (T n)=bitAt n 1+2*bitAt n 2 :=
  diagonal_bits (T n)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{decode rim}\label{decode-rim}

{\footnotesize \nolinkurl{OHSS17.V22.decode_rim}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.residueSlot (OHSS17.V22.rimNumber p j) = p ∧ (OHSS17.V22.rimNumber p j - 4) / 12 = j
\end{verbatim}

\begin{verbatim}
theorem decode_rim (p : Address) (j : ℕ) :
    residueSlot (rimNumber p j) = p ∧ (rimNumber p j-4)/12 = j := by
  unfold rimNumber residueSlot
  constructor
  · apply Fin.ext; simp only; omega
  · omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{deep drop}\label{deep-drop}

{\footnotesize \nolinkurl{OHSS17.V22.deep_drop}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (n : ℕ), (3 * n + 1) % 8 = 0 → OHSS17.V22.residueSlot (OHSS17.Z02.T n) = 0 ∨ OHSS17.V22.residueSlot (OHSS17.Z02.T n) = 4
\end{verbatim}

\begin{verbatim}
theorem deep_drop (n : ℕ) (h : (3*n+1)%8=0) :
    residueSlot (T n)=0 ∨ residueSlot (T n)=4 := by
  simp only [T,residueSlot,Fin.ext_iff]
  split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{diagonal bits}\label{diagonal-bits}

{\footnotesize \nolinkurl{OHSS17.V22.diagonal_bits}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n = OHSS17.V22.bitAt n 0 + 2 * OHSS17.V22.bitAt n 1
\end{verbatim}

\begin{verbatim}
theorem diagonal_bits (n : ℕ) : diagClass n=bitAt n 0+2*bitAt n 1 := by
  change n%4=n%2+2*(T n%2)
  unfold T; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{diagonal identity}\label{diagonal-identity}

{\footnotesize \nolinkurl{OHSS17.V22.diagonal_identity}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), ↑(OHSS17.V22.activeDiag (OHSS17.V22.rimNumber p j) 0) = ↑p % 4 ∧ OHSS17.V22.diagClass (OHSS17.V22.rimNumber p j) = ↑p % 4
\end{verbatim}

\begin{verbatim}
theorem diagonal_identity (p : Address) (j : ℕ) :
    (activeDiag (rimNumber p j) 0).val=p.val%4 ∧
    diagClass (rimNumber p j)=p.val%4 := by
  delta diagClass
  simp only [activeDiag,algAt,residueSlot,rimNumber]
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{difference mass}\label{difference-mass}

{\footnotesize \nolinkurl{OHSS17.V22.difference_mass}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.massOHSS (OHSS17.EventClosure.chart (OHSS17.V22.lapDifference n)) = 1
\end{verbatim}

\begin{verbatim}
theorem difference_mass (n : ℕ) : massOHSS (chart (lapDifference n))=1 := by
  rw [massOHSS,(difference_observables n).2.1,Real.sqrt_one]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{difference nonzero}\label{difference-nonzero}

{\footnotesize \nolinkurl{OHSS17.V22.difference_nonzero}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.lapDifference n ≠ 0
\end{verbatim}

\begin{verbatim}
theorem difference_nonzero (n : ℕ) : lapDifference n≠0 := by
  intro h
  have a := (difference_observables n).1
  rw [h] at a
  norm_num [energyOHSS,energy,EventClosure.sq,chart,osc,turn] at a
\end{verbatim}

\Needspace{9\baselineskip}\subsection{difference observables}\label{difference-observables}

{\footnotesize \nolinkurl{OHSS17.V22.difference_observables}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.energyOHSS (OHSS17.EventClosure.chart (OHSS17.V22.lapDifference n)) = 1 ∧ OHSS17.V22.massSquaredOHSS (OHSS17.EventClosure.chart (OHSS17.V22.lapDifference n)) = 1 ∧ OHSS17.EventClosure.sq (OHSS17.V22.momentumOHSS (OHSS17.EventClosure.chart (OHSS17.V22.lapDifference n))) = 0
\end{verbatim}

\begin{verbatim}
theorem difference_observables (n : ℕ) :
    energyOHSS (chart (lapDifference n))=1 ∧
    massSquaredOHSS (chart (lapDifference n))=1 ∧
    EventClosure.sq (momentumOHSS (chart (lapDifference n)))=0 := by
  unfold lapDifference
  rw [child_turn]
  exact opposite_norm _
\end{verbatim}

\Needspace{9\baselineskip}\subsection{double address exact}\label{double-address-exact}

{\footnotesize \nolinkurl{OHSS17.V22.double_address_exact}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ (n m : ℕ), OHSS17.V22.residueSlot n = OHSS17.V22.residueSlot m ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T n) = OHSS17.V22.residueSlot (OHSS17.Z02.T m) ↔ n % 24 = m % 24
\end{verbatim}

\begin{verbatim}
theorem double_address_exact (n m : ℕ) :
    (residueSlot n=residueSlot m ∧ residueSlot (T n)=residueSlot (T m)) ↔
    n%24=m%24 := by
  simp only [residueSlot,T,Fin.ext_iff]
  split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{drain avoidance}\label{drain-avoidance}

{\footnotesize \nolinkurl{OHSS17.V22.drain_avoidance}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ (k n : ℕ), n ≥ 4 → ∀ (w : List OHSS17.Writers.Letter), w.length = k → OHSS17.V22.emits n w → 2 < OHSS17.Z02.run k n
\end{verbatim}

\begin{verbatim}
theorem drain_avoidance (k n : ℕ) (h : n≥4) (w : List Writers.Letter)
    (l : w.length=k) (e : emits n w) : 2 < run k n := by
  by_contra a
  obtain ⟨i,b,c⟩ := exit_forces_gate k n h (by omega)
  exact (emits_iff n k).mp ⟨w,l,e⟩ i b c.1
\end{verbatim}

\Needspace{9\baselineskip}\subsection{drain entry}\label{drain-entry}

{\footnotesize \nolinkurl{OHSS17.V22.drain_entry}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n ≠ 0 ∧ OHSS17.V22.diagClass (OHSS17.Z02.T n) = 0 ↔ n % 8 = 5
\end{verbatim}

\begin{verbatim}
theorem drain_entry (n : ℕ) :
    (diagClass n ≠ 0 ∧ diagClass (T n)=0) ↔ n%8=5 := by
  unfold T diagClass; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{edge dual}\label{edge-dual}

{\footnotesize \nolinkurl{OHSS17.V22.edge_dual}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (a b : OHSS17.Writers.Letter), OHSS17.V22.overlapEdge (OHSS17.V22.diagCode a) (OHSS17.V22.diagCode b) = OHSS17.V22.overlapEdge (3 - OHSS17.V22.diagCode a) (3 - OHSS17.V22.diagCode b)
\end{verbatim}

\begin{verbatim}
theorem edge_dual (a b : Letter) :
    overlapEdge (diagCode a) (diagCode b) =
    overlapEdge (3-diagCode a) (3-diagCode b) := by
  cases a <;> cases b <;> simp [legal,write,diagCode,overlapEdge] <;> decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{edge realized}\label{edge-realized}

{\footnotesize \nolinkurl{OHSS17.V22.edge_realized}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (x y : Fin 4), OHSS17.V22.overlapEdge x y = Bool.true ↔ ∃ n, OHSS17.V22.diagClass ↑n = ↑x ∧ OHSS17.V22.diagClass (OHSS17.Z02.T ↑n) = ↑y
\end{verbatim}

\begin{verbatim}
theorem edge_realized : ∀ x y : Fin 4, overlapEdge x y=true ↔
    ∃ n : Fin 8, diagClass n.val=x.val ∧ diagClass (T n.val)=y.val := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{emits iff}\label{emits-iff}

{\footnotesize \nolinkurl{OHSS17.V22.emits_iff}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (n k : ℕ), (∃ w, w.length = k ∧ OHSS17.V22.emits n w) ↔ ∀ i < k, OHSS17.V22.diagClass (OHSS17.Z02.run i n) ≠ 0
\end{verbatim}

\begin{verbatim}
theorem emits_iff (n k : ℕ) :
    (∃ w, w.length=k ∧ emits n w) ↔ ∀ i < k, diagClass (Z02.run i n) ≠ 0 := by
  induction k generalizing n with
  | zero => exact ⟨fun _ i h => by omega,fun _ => ⟨[],rfl,trivial⟩⟩
  | succ k ih =>
    constructor
    · rintro ⟨w,hw,h⟩
      cases w with
      | nil => simp at hw
      | cons l w =>
        rw [emits] at h
        simp only [List.length_cons,Nat.succ.injEq] at hw
        intro i hi
        cases i with
        | zero => rw [Z02.run,h.1]; cases l <;> decide
        | succ i => exact (ih (T n)).mp ⟨w,hw,h.2⟩ i (by omega)
    · intro h
      have a : diagClass n≠0 := h 0 (by omega)
      obtain ⟨w,hw,e⟩ := (ih (T n)).mpr (fun i hi => h (i+1) (by omega))
      let p : Fin 4 := ⟨n%4,by omega⟩
      obtain ⟨i,b⟩ := (bijective_letters.2 p).mp (fun he => a (congrArg Fin.val he))
      exact ⟨atIndex i::w,by simp [hw],by rw [emits]; exact ⟨congrArg Fin.val b.symm,e⟩⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{emits legal}\label{emits-legal}

{\footnotesize \nolinkurl{OHSS17.V22.emits_legal}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (n : ℕ) (w : List OHSS17.Writers.Letter) (s : OHSS17.Writers.Record) (t : ℕ), OHSS17.V22.emits n w → s.bit = Decidable.decide (n % 2 = 0) → ∃ z, OHSS17.Events.run s t w = Option.some (z, t + w.length) ∧ z.bit = Decidable.decide (OHSS17.Z02.run w.length n % 2 = 0)
\end{verbatim}

\begin{verbatim}
theorem emits_legal (n : ℕ) (w : List Letter) (s : Record) (t : ℕ)
    (h : emits n w) (hs : s.bit=decide (n%2=0)) :
    ∃ z, Events.run s t w=some (z,t+w.length) ∧
      z.bit=decide (Z02.run w.length n%2=0) := by
  induction w generalizing n s t with
  | nil => exact ⟨s,rfl,hs⟩
  | cons l w ih =>
    rw [emits] at h
    have a : s.bit=decide (l=B) := by
      have e := h.1
      unfold diagClass at e
      rw [hs]
      cases l
      · change n%4=3 at e; simp [show n%2≠0 by omega]
      · change n%4=1 at e; simp [show n%2≠0 by omega]
      · change n%4=2 at e; simp [show n%2=0 by omega]
    have b : (write s l).bit=decide (T n%2=0) := by
      have e := h.1
      have f := shift_edge n
      unfold diagClass at e f
      cases l <;> norm_num [diagCode,write] at * <;> omega
    obtain ⟨z,g,bz⟩ := ih (T n) (write s l) (t+1) h.2 b
    exact ⟨z,by rw [Events.run,if_pos a,g,List.length_cons]; congr 2; omega,bz⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{end bit}\label{end-bit}

{\footnotesize \nolinkurl{OHSS17.V22.end_bit}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (s : OHSS17.Writers.Record) (l : OHSS17.Writers.Letter), (OHSS17.Writers.write s l).bit = Bool.false ↔ ↑(OHSS17.V22.diagCode l) / 2 = 1
\end{verbatim}

\begin{verbatim}
theorem end_bit (s : Record) (l : Letter) :
    (write s l).bit=false ↔ (diagCode l).val/2=1 := by
  cases l <;> simp [legal,seed,write,diagCode]; decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{even exponent}\label{even-exponent}

{\footnotesize \nolinkurl{OHSS17.V22.even_exponent}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (n m : ℕ), n ≥ 5 → 3 * n + 1 = 2 ^ m → ∃ s, m = 2 * s + 4
\end{verbatim}

\begin{verbatim}
theorem even_exponent (n m : ℕ) (h : n≥5) (e : 3*n+1=2^m) :
    ∃ s, m=2*s+4 := by
  have l : m≥4 := by
    by_contra a
    rcases (show m=0 ∨ m=1 ∨ m=2 ∨ m=3 by omega) with a|a|a|a <;> subst m <;> norm_num at e <;> omega
  use (m-4)/2
  by_contra b
  have c : 2^m%12=8 := by
    conv => lhs; rw [show m=2*((m-3)/2)+3 by omega]
    exact (power_pair _).2
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{even pair}\label{even-pair}

{\footnotesize \nolinkurl{OHSS17.V22.even_pair}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (n m : ℕ), OHSS17.Z02.P n → OHSS17.Z02.P m → (n + m) % 2 = 0 ∧ ((n + m) % 6 = 0 ∨ (n + m) % 6 = 2 ∨ (n + m) % 6 = 4)
\end{verbatim}

\begin{verbatim}
theorem even_pair (n m : ℕ) (a : P n) (b : P m) :
    (n+m)%2=0 ∧ ((n+m)%6=0 ∨ (n+m)%6=2 ∨ (n+m)%6=4) := by
  unfold P at *; omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{event alignment}\label{event-alignment}

{\footnotesize \nolinkurl{OHSS17.V22.event_alignment}\quad\textcolor{Maroon}{/}\quad \nolinkurl{EventReference22.lean}}

\begin{verbatim}
∀ (t : ℕ) (r : OHSS17.Address), OHSS17.EventClosure.chart (OHSS17.Clock.turn t (OHSS17.Clock.delta r)) = OHSS17.EventClosure.chart (OHSS17.Clock.delta (OHSS17.V22.posAt r t)) ∧ OHSS17.V22.algAt (OHSS17.V22.posAt r t) t = r
\end{verbatim}

\begin{verbatim}
theorem event_alignment (t : ℕ) (r : Address) :
    chart (turn t (Clock.delta r))=chart (Clock.delta (posAt r t)) ∧
    algAt (posAt r t) t=r := by
  exact ⟨congrArg chart (turn_delta _ _),(positive_ccw r t).2.1⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{exit forces gate}\label{exit-forces-gate}

{\footnotesize \nolinkurl{OHSS17.V22.exit_forces_gate}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ (k n : ℕ), n ≥ 4 → OHSS17.Z02.run k n ≤ 2 → ∃ i < k, OHSS17.V22.diagClass (OHSS17.Z02.run i n) = 0 ∧ OHSS17.V22.locate (OHSS17.Z02.run i n) = Option.some (OHSS17.V22.Site.rim 0 0)
\end{verbatim}

\begin{verbatim}
theorem exit_forces_gate (k n : ℕ) (h : n≥4) (e : run k n ≤ 2) :
    ∃ i < k, diagClass (run i n)=0 ∧ locate (run i n)=some (.rim 0 0) := by
  obtain ⟨i,a,b⟩ := reaches_drain k n (by omega) e
  exact ⟨i,a,by rw [b]; decide⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{frame inverse}\label{frame-inverse}

{\footnotesize \nolinkurl{OHSS17.V22.frame_inverse}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (s : OHSS17.V22.GridSlot) (r : OHSS17.V22.RimIndex) (t : OHSS17.V22.TickCount), OHSS17.V22.position (OHSS17.V22.occupant s t) t = s ∧ OHSS17.V22.occupant (OHSS17.V22.position r t) t = r
\end{verbatim}

\begin{verbatim}
theorem frame_inverse (s : GridSlot) (r : RimIndex) (t : TickCount) :
    position (occupant s t) t=s ∧ occupant (position r t) t=r := by
  simp only [position,occupant,(positive_ccw s.index t.count).2.2,
    (positive_ccw r.index t.count).2.1]
  exact ⟨trivial,trivial⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{gate not sufficient}\label{gate-not-sufficient}

{\footnotesize \nolinkurl{OHSS17.V22.gate_not_sufficient}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
OHSS17.V22.diagClass 28 = 0 ∧ OHSS17.Z02.T (OHSS17.Z02.T 28) = 7 ∧ OHSS17.V22.diagClass 7 = 3 ∧ OHSS17.Z02.T (OHSS17.Z02.T 7) = 17
\end{verbatim}

\begin{verbatim}
theorem gate_not_sufficient : diagClass 28=0 ∧ T (T 28)=7 ∧
    diagClass 7=3 ∧ T (T 7)=17 := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{grid event separation}\label{grid-event-separation}

{\footnotesize \nolinkurl{OHSS17.V22.grid_event_separation}\quad\textcolor{Maroon}{/}\quad \nolinkurl{EventReference22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.rimNumber p j = OHSS17.Arrow.depth (j, p) + 4 ∧ OHSS17.V22.rimNumber p (j + 1) = OHSS17.V22.rimNumber p j + 12 ∧ OHSS17.Arrow.depth (OHSS17.Arrow.step (j, p)) = OHSS17.Arrow.depth (j, p) + 1
\end{verbatim}

\begin{verbatim}
theorem grid_event_separation (p : Address) (j : ℕ) :
    rimNumber p j=Arrow.depth (j,p)+4 ∧
    rimNumber p (j+1)=rimNumber p j+12 ∧
    Arrow.depth (Arrow.step (j,p))=Arrow.depth (j,p)+1 := by
  refine ⟨?_,?_,Arrow.progress _⟩ <;> simp only [rimNumber,Arrow.depth] <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{grid members}\label{grid-members}

{\footnotesize \nolinkurl{OHSS17.V22.grid_members}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ShapeAudit22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), (OHSS17.Z02.P (OHSS17.V22.rimNumber p j) ↔ p ∈ OHSS17.V22.primeGrid) ∧ (OHSS17.Z02.C (OHSS17.V22.rimNumber p j) ↔ p ∈ OHSS17.V22.tripleGrid)
\end{verbatim}

\begin{verbatim}
theorem grid_members (p : Address) (j : ℕ) :
    (Z02.P (rimNumber p j) ↔ p ∈ primeGrid) ∧
    (Z02.C (rimNumber p j) ↔ p ∈ tripleGrid) := by
  fin_cases p <;> simp [primeGrid,tripleGrid,rimNumber,Z02.P,Z02.C] <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{grid roundtrip}\label{grid-roundtrip}

{\footnotesize \nolinkurl{OHSS17.V22.grid_roundtrip}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (s : OHSS17.V22.GridSlot) (j : OHSS17.V22.NumberLap), OHSS17.V22.locate (OHSS17.V22.gridNumber s j) = Option.some (OHSS17.V22.Site.rim s.index j.count)
\end{verbatim}

\begin{verbatim}
theorem grid_roundtrip (s : GridSlot) (j : NumberLap) :
    locate (gridNumber s j)=some (.rim s.index j.count) :=
  locate_value (.rim s.index j.count)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{growth}\label{growth}

{\footnotesize \nolinkurl{OHSS17.V22.growth}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ n ≥ 4, (OHSS17.Z02.T (OHSS17.Z02.T n) < n ↔ OHSS17.V22.diagClass n ≠ 3) ∧ (OHSS17.Z02.T (OHSS17.Z02.T n) > n ↔ OHSS17.V22.diagClass n = 3)
\end{verbatim}

\begin{verbatim}
theorem growth (n : ℕ) (h : n≥4) :
    (T (T n)<n ↔ diagClass n ≠ 3) ∧ (T (T n)>n ↔ diagClass n=3) := by
  have a := two_steps n
  unfold diagClass at *
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{half components}\label{half-components}

{\footnotesize \nolinkurl{OHSS17.V22.half_components}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (x : OHSS17.Clock.Rim), OHSS17.Clock.turn 6 (x - OHSS17.Clock.turn 6 x) = -(x - OHSS17.Clock.turn 6 x) ∧ OHSS17.Clock.turn 6 (x + OHSS17.Clock.turn 6 x) = x + OHSS17.Clock.turn 6 x ∧ OHSS17.EventClosure.realDefect (x - OHSS17.Clock.turn 6 x) = 0
\end{verbatim}

\begin{verbatim}
theorem half_components (x : Rim) :
    turn 6 (x-turn 6 x)=-(x-turn 6 x) ∧
    turn 6 (x+turn 6 x)=x+turn 6 x ∧ realDefect (x-turn 6 x)=0 := by
  have a : turn 6 (x-turn 6 x)=-(x-turn 6 x) := by
    change turn 6 x-turn 6 (turn 6 x)=_
    rw [half_return_involution,neg_sub]
  refine ⟨a,?_,(defect_kernel_iff _).mpr a⟩
  change turn 6 x+turn 6 (turn 6 x)=_
  rw [half_return_involution,add_comm]
end
\end{verbatim}

\Needspace{9\baselineskip}\subsection{history components}\label{history-components}

{\footnotesize \nolinkurl{OHSS17.V22.history_components}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.Clock.turn 6 (OHSS17.V22.lapDifference n) = -OHSS17.V22.lapDifference n ∧ OHSS17.Clock.turn 6 (OHSS17.V22.childRead n + OHSS17.V22.childRead (n + 12)) = OHSS17.V22.childRead n + OHSS17.V22.childRead (n + 12) ∧ OHSS17.EventClosure.realDefect (OHSS17.V22.lapDifference n) = 0
\end{verbatim}

\begin{verbatim}
theorem history_components (n : ℕ) :
    turn 6 (lapDifference n) = -lapDifference n ∧
    turn 6 (childRead n+childRead (n+12))=childRead n+childRead (n+12) ∧
    realDefect (lapDifference n)=0 := by
  unfold lapDifference
  rw [child_turn]
  exact half_components _
\end{verbatim}

\Needspace{9\baselineskip}\subsection{initial prime grid}\label{initial-prime-grid}

{\footnotesize \nolinkurl{OHSS17.V22.initial_prime_grid}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address), OHSS17.Z02.P (OHSS17.V22.rimNumber p 0) ↔ ↑p = 1 ∨ ↑p = 3 ∨ ↑p = 7 ∨ ↑p = 9
\end{verbatim}

\begin{verbatim}
theorem initial_prime_grid : ∀ p : Address, P (rimNumber p 0) ↔
    (p.val=1 ∨ p.val=3 ∨ p.val=7 ∨ p.val=9) := by unfold P; decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{klein isomorphism}\label{klein-isomorphism}

{\footnotesize \nolinkurl{OHSS17.V22.klein_isomorphism}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
(∀ (x y : Fin 4), OHSS17.V22.pulseCode x = OHSS17.V22.pulseCode y → x = y) ∧   (∀ (x y : Fin 4), OHSS17.V22.pulseCode (OHSS17.V22.diagonalXor x y) = OHSS17.V22.pulseAdd (OHSS17.V22.pulseCode x) (OHSS17.V22.pulseCode y)) ∧ (∀ (x y z : Fin 4), OHSS17.V22.diagonalXor x (OHSS17.V22.diagonalXor y z) = OHSS17.V22.diagonalXor (OHSS17.V22.diagonalXor x y) z) ∧ (∀ (x y : Fin 4), OHSS17.V22.diagonalXor x y = OHSS17.V22.diagonalXor y x) ∧ ∀ (x : Fin 4), OHSS17.V22.diagonalXor x 0 = x ∧ OHSS17.V22.diagonalXor x x = 0
\end{verbatim}

\begin{verbatim}
theorem klein_isomorphism :
    (∀ x y : Fin 4, pulseCode x=pulseCode y → x=y) ∧
    (∀ x y : Fin 4, pulseCode (diagonalXor x y)=pulseAdd (pulseCode x) (pulseCode y)) ∧
    (∀ x y z : Fin 4, diagonalXor x (diagonalXor y z)=diagonalXor (diagonalXor x y) z) ∧
    (∀ x y : Fin 4, diagonalXor x y=diagonalXor y x) ∧
    (∀ x : Fin 4, diagonalXor x 0=x ∧ diagonalXor x x=0) := by decide +kernel
\end{verbatim}

\Needspace{9\baselineskip}\subsection{klein table}\label{klein-table}

{\footnotesize \nolinkurl{OHSS17.V22.klein_table}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
OHSS17.V22.pulseAdd (OHSS17.Writers.pulses OHSS17.Writers.Letter.M) (OHSS17.Writers.pulses OHSS17.Writers.Letter.A) = OHSS17.Writers.pulses OHSS17.Writers.Letter.B ∧   OHSS17.V22.pulseAdd (OHSS17.Writers.pulses OHSS17.Writers.Letter.A) (OHSS17.Writers.pulses OHSS17.Writers.Letter.B) = OHSS17.Writers.pulses OHSS17.Writers.Letter.M ∧     OHSS17.V22.pulseAdd (OHSS17.Writers.pulses OHSS17.Writers.Letter.B) (OHSS17.Writers.pulses OHSS17.Writers.Letter.M) = OHSS17.Writers.pulses OHSS17.Writers.Letter.A ∧ ∀ (i : Fin 3), OHSS17.V22.pulseAdd (OHSS17.Writers.pulses (OHSS17.Writers.atIndex i)) (OHSS17.Writers.pulses (OHSS17.Writers.atIndex i)) = (0, 0, 0) ∧ OHSS17.V22.pulseAdd (0, 0, 0) (OHSS17.Writers.pulses (OHSS17.Writers.atIndex i)) = OHSS17.Writers.pulses (OHSS17.Writers.atIndex i)
\end{verbatim}

\begin{verbatim}
theorem klein_table :
    pulseAdd (pulses M) (pulses A)=pulses B ∧
    pulseAdd (pulses A) (pulses B)=pulses M ∧
    pulseAdd (pulses B) (pulses M)=pulses A ∧
    (∀ i : Fin 3, pulseAdd (pulses (atIndex i)) (pulses (atIndex i))=(0,0,0) ∧
      pulseAdd (0,0,0) (pulses (atIndex i))=pulses (atIndex i)) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{ladder frame}\label{ladder-frame}

{\footnotesize \nolinkurl{OHSS17.V22.ladder_frame}\quad\textcolor{Maroon}{/}\quad \nolinkurl{EventReference22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ) (ratio : ℝ), OHSS17.EventClosure.ladderScale ratio (OHSS17.V22.rimNumber p j - 4) = ratio ^ j ∧ OHSS17.EventClosure.ladderScale ratio (OHSS17.V22.rimNumber p (j + 1) - 4) = ratio * OHSS17.EventClosure.ladderScale ratio (OHSS17.V22.rimNumber p j - 4)
\end{verbatim}

\begin{verbatim}
theorem ladder_frame (p : Address) (j : ℕ) (ratio : ℝ) :
    ladderScale ratio (rimNumber p j-4)=ratio^j ∧
    ladderScale ratio (rimNumber p (j+1)-4)=ratio*ladderScale ratio (rimNumber p j-4) := by
  unfold ladderScale lap
  rw [(decode_rim _ _).2,(decode_rim _ _).2,pow_succ']
  exact ⟨rfl,rfl⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{lap address}\label{lap-address}

{\footnotesize \nolinkurl{OHSS17.V22.lap_address}\quad\textcolor{Maroon}{/}\quad \nolinkurl{NaturalChart22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.V22.rimNumber p j)) = OHSS17.V22.posAt (OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.V22.rimNumber p 0))) (6 * (j % 2))
\end{verbatim}

\begin{verbatim}
theorem lap_address (p : Address) (j : ℕ) :
    residueSlot (T (rimNumber p j))=posAt (residueSlot (T (rimNumber p 0))) (6*(j%2)) := by
  apply Fin.ext
  simp only [posAt,residueSlot,rimNumber,T]
  split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{lap index update exact}\label{lap-index-update-exact}

{\footnotesize \nolinkurl{OHSS17.V22.lap_index_update_exact}\quad\textcolor{Maroon}{/}\quad \nolinkurl{NaturalChart22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), 4 ≤ OHSS17.Z02.T (OHSS17.V22.rimNumber p j) → ↑((OHSS17.Z02.T (OHSS17.V22.rimNumber p j) - 4) / 12) = (if ↑p % 2 = 0 then 1 else 3) * ↑(j / 2) + OHSS17.V22.lapCarry p (j % 2)
\end{verbatim}

\begin{verbatim}
theorem lap_index_update_exact (p : Address) (j : ℕ) (h : 4 ≤ T (rimNumber p j)) :
    (((T (rimNumber p j)-4)/12 : ℕ) : ℤ) =
    (if p.val%2=0 then 1 else 3)*(↑(j/2) : ℤ)+lapCarry p (j%2) := by
  unfold lapCarry rimNumber T at *
  split_ifs at * <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{lap step}\label{lap-step}

{\footnotesize \nolinkurl{OHSS17.V22.lap_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{NaturalChart22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.Z02.T (n + 12) = OHSS17.Z02.T n + 6 + 12 * (n % 2)
\end{verbatim}

\begin{verbatim}
theorem lap_step (n : ℕ) : T (n+12)=T n+6+12*(n%2) := by
  unfold T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{lifted words}\label{lifted-words}

{\footnotesize \nolinkurl{OHSS17.V22.lifted_words}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (k : ℕ), OHSS17.Z02.P (4 + ↑p) → ∀ (w : ℕ → ℕ), ∃ j < 2 ^ k, OHSS17.Z03.Word (OHSS17.V22.rimNumber p j) k w
\end{verbatim}

\begin{verbatim}
theorem lifted_words (p : Address) (k : ℕ) (h : P (4+p.val)) (w : ℕ → ℕ) :
    ∃ j < 2^k, Word (rimNumber p j) k w := by
  obtain ⟨j,a,b⟩ := construct _ k h w
  exact ⟨j,a,by rw [chart_progression]; exact b⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{locate value}\label{locate-value}

{\footnotesize \nolinkurl{OHSS17.V22.locate_value}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (s : OHSS17.V22.Site), OHSS17.V22.locate (OHSS17.V22.siteNumber s) = Option.some s
\end{verbatim}

\begin{verbatim}
theorem locate_value (s : Site) : locate (siteNumber s) = some s := by
  cases s with
  | arm i => fin_cases i <;> rfl
  | rim p j =>
    have h : 4 ≤ rimNumber p j := by unfold rimNumber; omega
    simp only [siteNumber, locate, if_neg (show rimNumber p j ≠ 0 by omega),
      dif_neg (show ¬rimNumber p j < 4 by omega),(decode_rim p j).1,(decode_rim p j).2]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{mab emits}\label{mab-emits}

{\footnotesize \nolinkurl{OHSS17.V22.mab_emits}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.emits n [OHSS17.Writers.Letter.M, OHSS17.Writers.Letter.A, OHSS17.Writers.Letter.B] ↔ OHSS17.V22.mabBlock n
\end{verbatim}

\begin{verbatim}
theorem mab_emits (n : ℕ) : emits n [M,A,B] ↔ mabBlock n := by
  simp [emits,mabBlock,diagCode,show (3 : Fin 4).val=3 by rfl]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{mass nonnegative}\label{mass-nonnegative}

{\footnotesize \nolinkurl{OHSS17.V22.mass_nonnegative}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), 0 ≤ OHSS17.V22.massOHSS z ∧ OHSS17.V22.massOHSS z ^ 2 = OHSS17.V22.massSquaredOHSS z
\end{verbatim}

\begin{verbatim}
theorem mass_nonnegative (z : Z) : 0 ≤ massOHSS z ∧ massOHSS z ^ 2=massSquaredOHSS z :=
  ⟨Real.sqrt_nonneg _,Real.sq_sqrt (shellOHSS z).2⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{next legal}\label{next-legal}

{\footnotesize \nolinkurl{OHSS17.V22.next_legal}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (n : ℕ) (s : OHSS17.Writers.Record) (a b : OHSS17.Writers.Letter), OHSS17.V22.diagClass n = ↑(OHSS17.V22.diagCode a) → OHSS17.V22.diagClass (OHSS17.Z02.T n) = ↑(OHSS17.V22.diagCode b) → OHSS17.Writers.legal (OHSS17.Writers.write s a) b
\end{verbatim}

\begin{verbatim}
theorem next_legal (n : ℕ) (s : Record) (a b : Letter)
    (ha : diagClass n=(diagCode a).val) (hb : diagClass (T n)=(diagCode b).val) :
    legal (write s a) b := by
  rw [actual_edge,overlapEdge,beq_iff_eq,←ha,←hb]
  exact shift_edge n
\end{verbatim}

\Needspace{9\baselineskip}\subsection{no constant choice}\label{no-constant-choice}

{\footnotesize \nolinkurl{OHSS17.V22.no_constant_choice}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.V22.rimNumber p (j + 1))) ≠ OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.V22.rimNumber p j))
\end{verbatim}

\begin{verbatim}
theorem no_constant_choice (p : Address) (j : ℕ) :
    residueSlot (T (rimNumber p (j+1)))≠residueSlot (T (rimNumber p j)) := by
  intro h
  have a := (double_address_exact (rimNumber p (j+1)) (rimNumber p j)).mp
    ⟨by rw [(decode_rim _ _).1,(decode_rim _ _).1],h⟩
  unfold rimNumber at a
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{no infinite mab}\label{no-infinite-mab}

{\footnotesize \nolinkurl{OHSS17.V22.no_infinite_mab}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GoldenRun22.lean}}

\begin{verbatim}
∀ (n : ℕ), ¬∀ (k : ℕ), OHSS17.V22.mabRepeat k n
\end{verbatim}

\begin{verbatim}
theorem no_infinite_mab (n : ℕ) : ¬∀ k, mabRepeat k n := by
  intro h
  have a := Nat.le_of_dvd (by omega : 0<n+5) ((repeat_gate (n+5) n).mp (h _))
  have b := Nat.lt_two_pow_self (n:=3*(n+5)+1)
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{no zero pair}\label{no-zero-pair}

{\footnotesize \nolinkurl{OHSS17.V22.no_zero_pair}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n ≠ 0 ↔ ¬(OHSS17.V22.bitAt n 0 = 0 ∧ OHSS17.V22.bitAt n 1 = 0)
\end{verbatim}

\begin{verbatim}
theorem no_zero_pair (n : ℕ) :
    diagClass n≠0 ↔ ¬(bitAt n 0=0 ∧ bitAt n 1=0) := by
  rw [diagonal_bits]; omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{obstruction}\label{obstruction}

{\footnotesize \nolinkurl{OHSS17.V22.obstruction}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ShapeAudit22.lean}}

\begin{verbatim}
∀ (t : Fin 12), OHSS17.Partial.rimEntry (OHSS17.V22.algAt 1 ↑t) (OHSS17.V22.algAt 7 ↑t) = OHSS17.Entry.forbidden ∧ OHSS17.Partial.rimEntry (OHSS17.V22.algAt 2 ↑t) (OHSS17.V22.algAt 8 ↑t) = OHSS17.Entry.forbidden
\end{verbatim}

\begin{verbatim}
theorem obstruction : ∀ t : Fin 12,
    rimEntry (algAt 1 t.val) (algAt 7 t.val)=.forbidden ∧
    rimEntry (algAt 2 t.val) (algAt 8 t.val)=.forbidden := by decide +kernel
\end{verbatim}

\Needspace{9\baselineskip}\subsection{odd gate}\label{odd-gate}

{\footnotesize \nolinkurl{OHSS17.V22.odd_gate}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (n s : ℕ), 3 * n + 1 = 2 ^ (2 * s + 4) → OHSS17.V22.diagClass n = 1 ∧ OHSS17.Z02.T n = 2 ^ (2 * s + 3) ∧ OHSS17.V22.residueSlot (OHSS17.Z02.T n) = 4
\end{verbatim}

\begin{verbatim}
theorem odd_gate (n s : ℕ) (e : 3*n+1=2^(2*s+4)) :
    diagClass n=1 ∧ T n=2^(2*s+3) ∧ residueSlot (T n)=4 := by
  rw [pow_succ] at e
  have a := (power_pair s).2
  simp only [diagClass,T,residueSlot,Fin.ext_iff]
  split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{opposite norm}\label{opposite-norm}

{\footnotesize \nolinkurl{OHSS17.V22.opposite_norm}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (r : OHSS17.Address), OHSS17.V22.energyOHSS (OHSS17.EventClosure.chart (OHSS17.V22.halfDifference r)) = 1 ∧ OHSS17.V22.massSquaredOHSS (OHSS17.EventClosure.chart (OHSS17.V22.halfDifference r)) = 1 ∧ OHSS17.EventClosure.sq (OHSS17.V22.momentumOHSS (OHSS17.EventClosure.chart (OHSS17.V22.halfDifference r))) = 0
\end{verbatim}

\begin{verbatim}
theorem opposite_norm (r : Address) :
    energyOHSS (chart (halfDifference r))=1 ∧
    massSquaredOHSS (chart (halfDifference r))=1 ∧
    EventClosure.sq (momentumOHSS (chart (halfDifference r)))=0 := by
  have a : energyOHSS (chart (halfDifference r))=1 ∧
      EventClosure.sq (momentumOHSS (chart (halfDifference r)))=0 := by
    fin_cases r <;> norm_num [energyOHSS,energy,EventClosure.sq,momentumOHSS,mom,
      chart,halfDifference,osc,Clock.delta,Fin.ext_iff,turn,show (0 : Address).val=0 by rfl,
      show (1 : Address).val=1 by rfl,
      show (2 : Address).val=2 by rfl,
      show (3 : Address).val=3 by rfl,
      show (4 : Address).val=4 by rfl,
      show (5 : Address).val=5 by rfl,
      show (6 : Address).val=6 by rfl,
      show (7 : Address).val=7 by rfl,
      show (8 : Address).val=8 by rfl,
      show (9 : Address).val=9 by rfl,
      show (10 : Address).val=10 by rfl,
      show (11 : Address).val=11 by rfl]
  refine ⟨a.1,?_,a.2⟩
  rw [←(shellOHSS _).1,a.1,a.2]; norm_num
\end{verbatim}

\Needspace{9\baselineskip}\subsection{orbit clock}\label{orbit-clock}

{\footnotesize \nolinkurl{OHSS17.V22.orbit_clock}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (n k : ℕ), (OHSS17.V22.locate (OHSS17.Collatz.orbit n k)).bind OHSS17.V22.stepSite = OHSS17.V22.locate (OHSS17.Collatz.orbit n (k + 1))
\end{verbatim}

\begin{verbatim}
theorem orbit_clock (n k : ℕ) :
    (locate (Collatz.orbit n k)).bind stepSite=locate (Collatz.orbit n (k+1)) := by
  rw [Collatz.orbit]
  generalize Collatz.orbit n k = x
  by_cases h : x=0
  · subst x; rfl
  exact verified_step x (by omega)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{orbit transport}\label{orbit-transport}

{\footnotesize \nolinkurl{OHSS17.V22.orbit_transport}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (n k : ℕ), OHSS17.Z02.run k n = OHSS17.TrackB.R04.orbit n k ∧ OHSS17.Z13.run k n = OHSS17.TrackB.R04.orbit n k ∧ OHSS17.V22.bitAt n k = OHSS17.Collatz.orbit n k % 2
\end{verbatim}

\begin{verbatim}
theorem orbit_transport (n k : ℕ) :
    Z02.run k n=TrackB.R04.orbit n k ∧
    Z13.run k n=TrackB.R04.orbit n k ∧
    bitAt n k=Collatz.orbit n k%2 := by
  have a : Collatz.orbit n k=TrackB.R04.orbit n k := by
    induction k with
    | zero => rfl
    | succ k ih => exact congrArg Collatz.S ih
  exact ⟨(Master.old_orbit n k).trans a,(Master.same_orbit n k).trans a,
    congrArg (fun x => x%2) (Master.old_orbit n k)⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{origin unique}\label{origin-unique}

{\footnotesize \nolinkurl{OHSS17.V22.origin_unique}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (a : ℕ), 3 < a → (∃ j, ∃ p < 12, 12 * j + a + p = 4) → a = 4
\end{verbatim}

\begin{verbatim}
theorem origin_unique (a : ℕ) (h : 3<a)
    (cover : ∃ j p : ℕ, p<12 ∧ 12*j+a+p=4) : a=4 := by
  obtain ⟨j,p,_,e⟩ := cover
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{phase recovery}\label{phase-recovery}

{\footnotesize \nolinkurl{OHSS17.V22.phase_recovery}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (n t : ℕ), OHSS17.V22.anchorRead n t = 6 * ↑((n + t) % 2) ∧ (OHSS17.V22.anchorRead n t / 6 + ↑t) % 2 = ↑n % 2
\end{verbatim}

\begin{verbatim}
theorem phase_recovery (n t : ℕ) :
    anchorRead n t=6*(((n+t)%2:ℕ):ℤ) ∧
    (anchorRead n t/6+(t:ℤ))%2=(n:ℤ)%2 := by
  unfold anchorRead Partial.sq activeDiag algAt residueSlot
  split <;> simp only at * <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{positive ccw}\label{positive-ccw}

{\footnotesize \nolinkurl{OHSS17.V22.positive_ccw}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (r : OHSS17.Address) (t : ℕ), OHSS17.V22.degrees (OHSS17.V22.posAt r (t + 1)) = (OHSS17.V22.degrees (OHSS17.V22.posAt r t) + 30) % 360 ∧ OHSS17.V22.algAt (OHSS17.V22.posAt r t) t = r ∧ OHSS17.V22.posAt (OHSS17.V22.algAt r t) t = r
\end{verbatim}

\begin{verbatim}
theorem positive_ccw (r : Address) (t : ℕ) :
    degrees (posAt r (t+1)) = (degrees (posAt r t)+30)%360 ∧
    algAt (posAt r t) t=r ∧ posAt (algAt r t) t=r := by
  unfold algAt degrees posAt
  refine ⟨?_,Fin.ext ?_,Fin.ext ?_⟩ <;> simp only <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{positive layer}\label{positive-layer}

{\footnotesize \nolinkurl{OHSS17.V22.positive_layer}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.Z02.P (OHSS17.V22.rimNumber p j) → 0 < OHSS17.Z03.mark (OHSS17.V22.rimNumber p j)
\end{verbatim}

\begin{verbatim}
theorem positive_layer (p : Address) (j : ℕ) (h : P (rimNumber p j)) :
    0<Z03.mark (rimNumber p j) := by
  have a := Z03.rootMark _ h
  have b : 4^2 ≤ rimNumber p j^2 := Nat.pow_le_pow_left (by unfold rimNumber; omega) _
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{power highway}\label{power-highway}

{\footnotesize \nolinkurl{OHSS17.V22.power_highway}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (m : ℕ), 2 ≤ m → (OHSS17.V22.residueSlot (2 ^ m) = 0 ∨ OHSS17.V22.residueSlot (2 ^ m) = 4) ∧ OHSS17.V22.residueSlot (2 ^ m) ≠ 8 ∧ OHSS17.Z02.T (2 ^ m) = 2 ^ (m - 1)
\end{verbatim}

\begin{verbatim}
theorem power_highway (m : ℕ) (h : 2≤m) :
    (residueSlot (2^m)=0 ∨ residueSlot (2^m)=4) ∧
    residueSlot (2^m)≠8 ∧ T (2^m)=2^(m-1) := by
  have a : 2^m%12=4 ∨ 2^m%12=8 := by
    rcases (show m=2*((m-2)/2)+2 ∨ m=2*((m-2)/2)+3 by omega) with e|e
    · left; conv => lhs; rw [e]
      exact (power_pair _).1
    · right; conv => lhs; rw [e]
      exact (power_pair _).2
  have e : 2^m=2^(m-1)*2 := by rw [←pow_succ,show m-1+1=m by omega]
  simp only [ne_eq,residueSlot,Fin.ext_iff,T]
  split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{power pair}\label{power-pair}

{\footnotesize \nolinkurl{OHSS17.V22.power_pair}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (s : ℕ), 2 ^ (2 * s + 2) % 12 = 4 ∧ 2 ^ (2 * s + 3) % 12 = 8
\end{verbatim}

\begin{verbatim}
theorem power_pair (s : ℕ) :
    2^(2*s+2)%12=4 ∧ 2^(2*s+3)%12=8 := by
  induction s with
  | zero => decide
  | succ s ih =>
    rw [show 2*(s+1)+2=2*s+2+2 by omega,show 2*(s+1)+3=2*s+3+2 by omega,
        pow_add 2 (2*s+2) 2,pow_add 2 (2*s+3) 2]
    norm_num
    omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{prime bases}\label{prime-bases}

{\footnotesize \nolinkurl{OHSS17.V22.prime_bases}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
(Nat.Prime (OHSS17.V22.rimNumber 1 0) ∧ Nat.Prime (OHSS17.V22.rimNumber 3 0) ∧ Nat.Prime (OHSS17.V22.rimNumber 7 0) ∧ Nat.Prime (OHSS17.V22.rimNumber 9 0)) ∧ OHSS17.Z03.mark (OHSS17.V22.rimNumber 1 0) = 1 ∧ OHSS17.Z03.mark (OHSS17.V22.rimNumber 3 0) = 2 ∧ OHSS17.Z03.mark (OHSS17.V22.rimNumber 7 0) = 5 ∧ OHSS17.Z03.mark (OHSS17.V22.rimNumber 9 0) = 7
\end{verbatim}

\begin{verbatim}
theorem prime_bases :
    (Nat.Prime (rimNumber 1 0) ∧ Nat.Prime (rimNumber 3 0) ∧
      Nat.Prime (rimNumber 7 0) ∧ Nat.Prime (rimNumber 9 0)) ∧
    (Z03.mark (rimNumber 1 0)=1 ∧ Z03.mark (rimNumber 3 0)=2 ∧
      Z03.mark (rimNumber 7 0)=5 ∧ Z03.mark (rimNumber 9 0)=7) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{prime in slot}\label{prime-in-slot}

{\footnotesize \nolinkurl{OHSS17.V22.prime_in_slot}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (k bound : ℕ), OHSS17.Z02.P (4 + ↑p) → ∀ (w : ℕ → ℕ), ∃ j, bound < OHSS17.V22.rimNumber p j ∧ Nat.Prime (OHSS17.V22.rimNumber p j) ∧ OHSS17.Z03.Word (OHSS17.V22.rimNumber p j) k w
\end{verbatim}

\begin{verbatim}
theorem prime_in_slot (p : Address) (k bound : ℕ) (h : P (4+p.val)) (w : ℕ → ℕ) :
    ∃ j, bound < rimNumber p j ∧ Nat.Prime (rimNumber p j) ∧ Word (rimNumber p j) k w := by
  obtain ⟨n,a,b,c,e⟩ := prime_root _ k (bound+4) h w
  have g : rimNumber p ((n-4)/12)=n := by unfold rimNumber; omega
  exact ⟨(n-4)/12,by rw [g]; omega,by rw [g]; exact b,by rw [g]; exact e⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{pulse loses third}\label{pulse-loses-third}

{\footnotesize \nolinkurl{OHSS17.V22.pulse_loses_third}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.parityPulse (n + 12) = OHSS17.V22.parityPulse n ∧ OHSS17.V22.bitAt (n + 12) 2 ≠ OHSS17.V22.bitAt n 2
\end{verbatim}

\begin{verbatim}
theorem pulse_loses_third (n : ℕ) :
    parityPulse (n+12)=parityPulse n ∧ bitAt (n+12) 2 ≠ bitAt n 2 := by
  obtain ⟨a,b,c⟩ := third_toggle n
  constructor
  · unfold parityPulse; rw [a,b]
  · rw [c]; omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{pulse read}\label{pulse-read}

{\footnotesize \nolinkurl{OHSS17.V22.pulse_read}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (n : ℕ), (OHSS17.V22.diagClass n = 0 ↔ OHSS17.V22.parityPulse n = (0, 0, 0)) ∧ (OHSS17.V22.diagClass n = 1 ↔ OHSS17.V22.parityPulse n = OHSS17.Writers.pulses OHSS17.Writers.Letter.A) ∧ (OHSS17.V22.diagClass n = 2 ↔ OHSS17.V22.parityPulse n = OHSS17.Writers.pulses OHSS17.Writers.Letter.B) ∧ (OHSS17.V22.diagClass n = 3 ↔ OHSS17.V22.parityPulse n = OHSS17.Writers.pulses OHSS17.Writers.Letter.M)
\end{verbatim}

\begin{verbatim}
theorem pulse_read (n : ℕ) :
    (diagClass n=0 ↔ parityPulse n=(0,0,0)) ∧
    (diagClass n=1 ↔ parityPulse n=pulses A) ∧
    (diagClass n=2 ↔ parityPulse n=pulses B) ∧
    (diagClass n=3 ↔ parityPulse n=pulses M) := by
  have h := diagonal_bits n
  simp only [parityPulse,pulses,Prod.mk.injEq]
  unfold bitAt at *
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{ray agreement}\label{ray-agreement}

{\footnotesize \nolinkurl{OHSS17.V22.ray_agreement}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (i : Fin 3) (t : ℕ), ↑(OHSS17.V22.pointsTo i t) = OHSS17.Z05.tip t ↑i
\end{verbatim}

\begin{verbatim}
theorem ray_agreement (i : Fin 3) (t : ℕ) :
    (pointsTo i t).val=Z05.tip t i.val := by
  unfold pointsTo rimBasis algAt armPos
  rw [Z05.ray]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{reaches drain}\label{reaches-drain}

{\footnotesize \nolinkurl{OHSS17.V22.reaches_drain}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (k n : ℕ), n ≥ 3 → OHSS17.Z02.run k n ≤ 2 → ∃ i < k, OHSS17.Z02.run i n = 4
\end{verbatim}

\begin{verbatim}
theorem reaches_drain (k n : ℕ) (h : n≥3) (e : run k n ≤ 2) :
    ∃ i < k, run i n = 4 := by
  induction k generalizing n with
  | zero => simp [run] at e; omega
  | succ k ih =>
    rw [run] at e
    by_cases l : T n ≥ 3
    · obtain ⟨i,a,b⟩ := ih _ l e
      exact ⟨i+1,by omega,b⟩
    have u : n=4 := by unfold T at l; split at l <;> omega
    exact ⟨0,by omega,u⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{reference period}\label{reference-period}

{\footnotesize \nolinkurl{OHSS17.V22.reference_period}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (t : ℕ), OHSS17.V22.pointsTo 0 t = 4 ↔ t % 12 = 0
\end{verbatim}

\begin{verbatim}
theorem reference_period (t : ℕ) : pointsTo 0 t=4 ↔ t%12=0 := by
  rw [Fin.ext_iff,ray_agreement]
  exact Z05.anchor t

\end{verbatim}

\Needspace{9\baselineskip}\subsection{reference zero}\label{reference-zero}

{\footnotesize \nolinkurl{OHSS17.V22.reference_zero}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
(OHSS17.V22.pointsTo 0 0 = 4 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 0) = 0) ∧ (OHSS17.V22.pointsTo 1 0 = 8 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 1) = 120) ∧ (OHSS17.V22.pointsTo 2 0 = 12 ∧ OHSS17.V22.degrees (OHSS17.V22.armPos 2) = 240) ∧ OHSS17.V22.pointsTo 0 1 = 15 ∧ OHSS17.V22.posAt 0 1 = 1
\end{verbatim}

\begin{verbatim}
theorem reference_zero :
    (pointsTo 0 0=4 ∧ degrees (armPos 0)=0) ∧
    (pointsTo 1 0=8 ∧ degrees (armPos 1)=120) ∧
    (pointsTo 2 0=12 ∧ degrees (armPos 2)=240) ∧
    pointsTo 0 1=15 ∧ posAt 0 1=1 := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{repeat gate}\label{repeat-gate}

{\footnotesize \nolinkurl{OHSS17.V22.repeat_gate}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GoldenRun22.lean}}

\begin{verbatim}
∀ (k n : ℕ), OHSS17.V22.mabRepeat k n ↔ 2 ^ (3 * k + 1) ∣ n + 5
\end{verbatim}

\begin{verbatim}
theorem repeat_gate (k n : ℕ) : mabRepeat k n ↔ 2^(3*k+1) ∣ n+5 := by
  induction k generalizing n with
  | zero =>
    change n%2=1 ↔ 2 ∣ n+5
    omega
  | succ k ih =>
    rw [mabRepeat,ih,show 3*(k+1)+1=3+(3*k+1) by omega,pow_add 2 3 (3*k+1)]
    have cop : Nat.Coprime (2^(3*k+1)) 9 :=
      (show Nat.Coprime 2 9 by decide).pow_left _
    constructor
    · rintro ⟨h,g⟩
      have a := (block_scale n h).1
      have d : 8*2^(3*k+1) ∣ 9*(n+5) := by rw [←a]; exact Nat.mul_dvd_mul_left _ g
      exact (Nat.coprime_mul_iff_left.mpr ⟨(show Nat.Coprime 8 9 by decide),cop⟩).dvd_of_dvd_mul_left d
    · intro h
      have d : 16 ∣ n+5 := dvd_trans (show 2^3*2^1 ∣ 2^3*2^(3*k+1) from
        Nat.mul_dvd_mul_left _ (pow_dvd_pow 2 (by omega))) h
      have e := (block_gate n).mpr (by omega)
      refine ⟨e,?_⟩
      have a := (block_scale n e).1
      have b : 8*2^(3*k+1) ∣ 8*(run 3 n+5) := by
        rw [a]; exact dvd_mul_of_dvd_right h _
      exact Nat.dvd_of_mul_dvd_mul_left (by decide : 0<8) b
\end{verbatim}

\Needspace{9\baselineskip}\subsection{repeat scale}\label{repeat-scale}

{\footnotesize \nolinkurl{OHSS17.V22.repeat_scale}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GoldenRun22.lean}}

\begin{verbatim}
∀ (k n : ℕ), OHSS17.V22.mabRepeat k n → 8 ^ k * (OHSS17.Z02.run (3 * k) n + 5) = 9 ^ k * (n + 5)
\end{verbatim}

\begin{verbatim}
theorem repeat_scale (k n : ℕ) (h : mabRepeat k n) :
    8^k*(run (3*k) n+5)=9^k*(n+5) := by
  induction k generalizing n with
  | zero => simp [run]
  | succ k ih =>
    rw [mabRepeat] at h
    have a := (block_scale n h.1).1
    rw [show 3*(k+1)=3*k+3 by omega,pow_succ,pow_succ]
    change 8^k*8*(run (3*k) (run 3 n)+5)=_
    calc
      _ = 8*(8^k*(run (3*k) (run 3 n)+5)) := by ring
      _ = 9^k*(8*(run 3 n+5)) := by rw [ih _ h.2]; ring
      _ = _ := by rw [a]; ring
\end{verbatim}

\Needspace{9\baselineskip}\subsection{repeated samples}\label{repeated-samples}

{\footnotesize \nolinkurl{OHSS17.V22.repeated_samples}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
OHSS17.V22.mabRepeat 1 11 ∧ OHSS17.V22.mabRepeat 2 123 ∧ OHSS17.V22.mabRepeat 3 1019 ∧ OHSS17.V22.mabRepeat 4 8187
\end{verbatim}

\begin{verbatim}
theorem repeated_samples : mabRepeat 1 11 ∧ mabRepeat 2 123 ∧ mabRepeat 3 1019 ∧
    mabRepeat 4 8187 := by simp only [repeat_gate]; decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{rim exit}\label{rim-exit}

{\footnotesize \nolinkurl{OHSS17.V22.rim_exit}\quad\textcolor{Maroon}{/}\quad \nolinkurl{NaturalChart22.lean}}

\begin{verbatim}
∀ n ≥ 4, (OHSS17.Z02.T n < 4 ↔ n = 4 ∨ n = 6) ∧ (OHSS17.Z02.T n ≤ 2 ↔ n = 4)
\end{verbatim}

\begin{verbatim}
theorem rim_exit (n : ℕ) (h : n≥4) :
    (T n<4 ↔ n=4 ∨ n=6) ∧ (T n≤2 ↔ n=4) := by
  unfold T; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{rotating square}\label{rotating-square}

{\footnotesize \nolinkurl{OHSS17.V22.rotating_square}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (n t : ℕ), OHSS17.Partial.evaluate (OHSS17.Partial.diag (OHSS17.V22.activeDiag n t)) (OHSS17.Partial.diag (OHSS17.V22.activeDiag n t)) = Except.ok (OHSS17.Partial.embedArms (OHSS17.Closure.embed (3 - 6 * ↑((n + t) % 2), 6 * ↑((n + t) % 2))))
\end{verbatim}

\begin{verbatim}
theorem rotating_square (n t : ℕ) :
    evaluate (diag (activeDiag n t)) (diag (activeDiag n t)) =
      .ok (embedArms (Closure.embed
        ((3-6*(((n+t)%2:ℕ):ℤ),6*(((n+t)%2:ℕ):ℤ)) : Closure.State ℤ))) := by
  rw [diag_evaluates]
  have h : Partial.sq (activeDiag n t) =
      ((3-6*(((n+t)%2:ℕ):ℤ),6*(((n+t)%2:ℕ):ℤ)) : Closure.State ℤ) := by
    unfold Partial.sq activeDiag algAt residueSlot
    split <;> apply Prod.ext <;> simp only at * <;> omega
  rw [h]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{shape counts}\label{shape-counts}

{\footnotesize \nolinkurl{OHSS17.V22.shape_counts}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ShapeAudit22.lean}}

\begin{verbatim}
∀ (t : Fin 12), OHSS17.V22.shapeLedger OHSS17.V22.primeGrid ↑t = { scalarSum := 0, anchorSum := 4, accepted := 12, forbidden := 4, unresolved := 0 } ∧ OHSS17.V22.shapeLedger OHSS17.V22.tripleGrid ↑t = { scalarSum := -4, anchorSum := 0, accepted := 12, forbidden := 4, unresolved := 0 }
\end{verbatim}

\begin{verbatim}
theorem shape_counts : ∀ t : Fin 12,
    shapeLedger primeGrid t.val=⟨0,4,12,4,0⟩ ∧
    shapeLedger tripleGrid t.val=⟨-4,0,12,4,0⟩ := by decide +kernel
\end{verbatim}

\Needspace{9\baselineskip}\subsection{shellOHSS}\label{shellohss}

{\footnotesize \nolinkurl{OHSS17.V22.shellOHSS}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), OHSS17.V22.energyOHSS z ^ 2 - OHSS17.EventClosure.sq (OHSS17.V22.momentumOHSS z) = OHSS17.V22.massSquaredOHSS z ∧ 0 ≤ OHSS17.V22.massSquaredOHSS z
\end{verbatim}

\begin{verbatim}
theorem shellOHSS (z : Z) :
    energyOHSS z ^ 2 - EventClosure.sq (momentumOHSS z) = massSquaredOHSS z ∧
    0 ≤ massSquaredOHSS z := by
  refine ⟨(laws z).2.2.2.2.2.2,?_⟩
  unfold massSquaredOHSS
  positivity
\end{verbatim}

\Needspace{9\baselineskip}\subsection{shift edge}\label{shift-edge}

{\footnotesize \nolinkurl{OHSS17.V22.shift_edge}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n / 2 = OHSS17.V22.diagClass (OHSS17.Z02.T n) % 2
\end{verbatim}

\begin{verbatim}
theorem shift_edge (n : ℕ) :
    (diagClass n)/2=diagClass (T n)%2 := by
  unfold diagClass T; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{sibling direction}\label{sibling-direction}

{\footnotesize \nolinkurl{OHSS17.V22.sibling_direction}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (n : ℕ), n % 2 = 1 → (OHSS17.Partial.offset (OHSS17.V22.residueSlot n) (OHSS17.V22.residueSlot (3 * n + 1)) = 7 ↔ OHSS17.Z02.C n) ∧ (OHSS17.Partial.offset (OHSS17.V22.residueSlot (3 * n + 1)) (OHSS17.V22.residueSlot n) = 5 ↔ OHSS17.Z02.C n)
\end{verbatim}

\begin{verbatim}
theorem sibling_direction (n : ℕ) (h : n%2=1) :
    (Partial.offset (residueSlot n) (residueSlot (3*n+1))=7 ↔ C n) ∧
    (Partial.offset (residueSlot (3*n+1)) (residueSlot n)=5 ↔ C n) := by
  delta Partial.offset C
  simp only [residueSlot]
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{sibling first}\label{sibling-first}

{\footnotesize \nolinkurl{OHSS17.V22.sibling_first}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (n : ℕ), 4 ≤ n → n % 2 = 1 → OHSS17.Z02.dist n (3 * n + 1) = 5 → 9 ≤ n ∧ OHSS17.Z02.T 9 = OHSS17.Z02.T 28 ∧ OHSS17.Z02.T 9 = 14
\end{verbatim}

\begin{verbatim}
theorem sibling_first (n : ℕ) (h : 4≤n) (q : n%2=1) (g : Z02.dist n (3*n+1)=5) :
    9≤n ∧ T 9=T 28 ∧ T 9=14 := by
  have a := (sibling_dist n q).1.mp g
  unfold C at a
  exact ⟨by omega,rfl,rfl⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{simultaneous cycles}\label{simultaneous-cycles}

{\footnotesize \nolinkurl{OHSS17.V22.simultaneous_cycles}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterLanguage22.lean}}

\begin{verbatim}
∀ (k n : ℕ), 2 ^ (3 * k + 1) ∣ n + 5 → OHSS17.V22.emits n (OHSS17.Events.cycles k) ∧ OHSS17.Events.run OHSS17.Writers.seed 0 (OHSS17.Events.cycles k) = Option.some ({ p := Nat.fib (2 * k + 1), q := Nat.fib (2 * k + 2), bit := Bool.false }, 3 * k) ∧ 8 ^ k * (OHSS17.Z02.run (3 * k) n + 5) = 9 ^ k * (n + 5)
\end{verbatim}

\begin{verbatim}
theorem simultaneous_cycles (k n : ℕ) (h : 2^(3*k+1) ∣ n+5) :
    emits n (Events.cycles k) ∧
    Events.run seed 0 (Events.cycles k) =
      some (⟨Nat.fib (2*k+1),Nat.fib (2*k+2),false⟩,3*k) ∧
    8^k*(Z02.run (3*k) n+5)=9^k*(n+5) := by
  have e := (repeat_gate k n).mpr h
  exact ⟨((cycles_exact k n).mpr e).2,Events.legal_fibonacci k,repeat_scale k n e⟩
\end{verbatim}

\Needspace{9\baselineskip}\subsection{square orientation}\label{square-orientation}

{\footnotesize \nolinkurl{OHSS17.V22.square_orientation}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.Z02.P n → (OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.Z02.T (n ^ 2))) = 9 ↔ OHSS17.Z03.mark n % 2 = 0) ∧ (OHSS17.V22.residueSlot (OHSS17.Z02.T (OHSS17.Z02.T (n ^ 2))) = 3 ↔ OHSS17.Z03.mark n % 2 = 1)
\end{verbatim}

\begin{verbatim}
theorem square_orientation (n : ℕ) (h : P n) :
    (residueSlot (T (T (n^2)))=9 ↔ Z03.mark n%2=0) ∧
    (residueSlot (T (T (n^2)))=3 ↔ Z03.mark n%2=1) := by
  rw [(Z03.path n h).2.1]
  simp only [residueSlot,Fin.ext_iff]
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{square turn}\label{square-turn}

{\footnotesize \nolinkurl{OHSS17.V22.square_turn}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.Z02.P (4 + ↑p) → OHSS17.Z03.bit (OHSS17.V22.rimNumber p j) 0 = (OHSS17.Z03.mark (4 + ↑p) + j) % 2
\end{verbatim}

\begin{verbatim}
theorem square_turn (p : Address) (j : ℕ) (h : P (4+p.val)) :
    bit (rimNumber p j) 0=(mark (4+p.val)+j)%2 := by
  rw [chart_progression]; exact parity_turn _ _ h
\end{verbatim}

\Needspace{9\baselineskip}\subsection{start bit}\label{start-bit}

{\footnotesize \nolinkurl{OHSS17.V22.start_bit}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (l : OHSS17.Writers.Letter), OHSS17.Writers.legal OHSS17.Writers.seed l ↔ ↑(OHSS17.V22.diagCode l) % 2 = 1
\end{verbatim}

\begin{verbatim}
theorem start_bit (l : Letter) : legal seed l ↔ (diagCode l).val%2=1 := by
  cases l <;> simp [legal,seed,write,diagCode]; decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{station action}\label{station-action}

{\footnotesize \nolinkurl{OHSS17.V22.station_action}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.Z02.P n → OHSS17.V22.stationShift (↑n, ↑(OHSS17.Z03.mark n), 1) = (↑(n + 12), ↑(OHSS17.Z03.mark (n + 12)), 1) ∧ OHSS17.V22.stationForm (↑n, ↑(OHSS17.Z03.mark n), 1) = 1
\end{verbatim}

\begin{verbatim}
theorem station_action (n : ℕ) (h : P n) :
    stationShift (n,mark n,1)=((↑(n+12):ℤ),(↑(mark (n+12)):ℤ),1) ∧
    stationForm (n,mark n,1)=1 := by
  have e := rootMark n h
  constructor
  · rw [nextMark n h]; simp [stationShift]
  · simp [stationForm]; exact_mod_cast (show (n:ℤ)^2-24*(mark n:ℤ)=1 by
      have a : (n:ℤ)^2=24*(mark n:ℤ)+1 := by exact_mod_cast e
      omega)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{station formula}\label{station-formula}

{\footnotesize \nolinkurl{OHSS17.V22.station_formula}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.Z02.P (4 + ↑p) → OHSS17.Z03.mark (OHSS17.V22.rimNumber p j) = 6 * j ^ 2 + (4 + ↑p) * j + OHSS17.Z03.mark (4 + ↑p)
\end{verbatim}

\begin{verbatim}
theorem station_formula (p : Address) (j : ℕ) (h : P (4+p.val)) :
    Z03.mark (rimNumber p j)=6*j^2+(4+p.val)*j+Z03.mark (4+p.val) := by
  have a := Z03.rootMark _ h
  have b := Z03.rootMark (rimNumber p j) (by unfold P rimNumber at *; omega)
  have c : rimNumber p j^2=(4+p.val)^2+24*(6*j^2+(4+p.val)*j) := by unfold rimNumber; ring
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{station unipotent}\label{station-unipotent}

{\footnotesize \nolinkurl{OHSS17.V22.station_unipotent}\quad\textcolor{Maroon}{/}\quad \nolinkurl{StationTransport22.lean}}

\begin{verbatim}
∀ (v : OHSS17.V22.StationVec), OHSS17.V22.stationIncrement (OHSS17.V22.stationIncrement (OHSS17.V22.stationIncrement v)) = 0 ∧ OHSS17.V22.stationForm (OHSS17.V22.stationShift v) = OHSS17.V22.stationForm v
\end{verbatim}

\begin{verbatim}
theorem station_unipotent (v : StationVec) :
    stationIncrement (stationIncrement (stationIncrement v))=0 ∧
    stationForm (stationShift v)=stationForm v := by
  constructor
  · ext <;> simp [stationIncrement,stationShift]
  · simp [stationForm,stationShift]; ring
\end{verbatim}

\Needspace{9\baselineskip}\subsection{third complete}\label{third-complete}

{\footnotesize \nolinkurl{OHSS17.V22.third_complete}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n m : ℕ), OHSS17.V22.bitAt n 0 = OHSS17.V22.bitAt m 0 ∧ OHSS17.V22.bitAt n 1 = OHSS17.V22.bitAt m 1 ∧ OHSS17.V22.bitAt n 2 = OHSS17.V22.bitAt m 2 ↔ n % 8 = m % 8
\end{verbatim}

\begin{verbatim}
theorem third_complete (n m : ℕ) :
    (bitAt n 0=bitAt m 0 ∧ bitAt n 1=bitAt m 1 ∧ bitAt n 2=bitAt m 2) ↔ n%8=m%8 := by
  have a := diagonal_bits n
  have b := diagonal_bits m
  have c := third_table n
  have e := third_table m
  unfold diagClass bitAt at *
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{third phase}\label{third-phase}

{\footnotesize \nolinkurl{OHSS17.V22.third_phase}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (p : OHSS17.Address) (j : ℕ), OHSS17.V22.bitAt (OHSS17.V22.rimNumber p j) 2 = (OHSS17.V22.bitAt (OHSS17.V22.rimNumber p 0) 2 + j) % 2
\end{verbatim}

\begin{verbatim}
theorem third_phase (p : Address) (j : ℕ) :
    bitAt (rimNumber p j) 2=(bitAt (rimNumber p 0) 2+j)%2 := by
  induction j with
  | zero => simp [bitAt]
  | succ j ih =>
    rw [show rimNumber p (j+1)=rimNumber p j+12 by unfold rimNumber; omega,
      (third_toggle _).2.2, ih]
    omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{third survives}\label{third-survives}

{\footnotesize \nolinkurl{OHSS17.V22.third_survives}\quad\textcolor{Maroon}{/}\quad \nolinkurl{History22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.Clock.pairThird (OHSS17.V22.lapDifference n) ≠ 0
\end{verbatim}

\begin{verbatim}
theorem third_survives (n : ℕ) : pairThird (lapDifference n)≠0 := by
  unfold lapDifference
  rw [child_turn]
  suffices ∀ r : Address, pairThird (halfDifference r)≠0 from this _
  intro r h
  have a := congrFun h r
  fin_cases r <;> norm_num [pairThird,thirdAverage,halfDifference,osc,turn,Clock.delta,Fin.ext_iff] at a
end
\end{verbatim}

\Needspace{9\baselineskip}\subsection{third table}\label{third-table}

{\footnotesize \nolinkurl{OHSS17.V22.third_table}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.bitAt n 2 = 0 ↔ n % 8 = 0 ∨ n % 8 = 5 ∨ n % 8 = 2 ∨ n % 8 = 3
\end{verbatim}

\begin{verbatim}
theorem third_table (n : ℕ) : bitAt n 2=0 ↔
    n%8=0 ∨ n%8=5 ∨ n%8=2 ∨ n%8=3 := by
  change T (T n)%2=0 ↔ _
  unfold T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{third toggle}\label{third-toggle}

{\footnotesize \nolinkurl{OHSS17.V22.third_toggle}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.bitAt (n + 12) 0 = OHSS17.V22.bitAt n 0 ∧ OHSS17.V22.bitAt (n + 12) 1 = OHSS17.V22.bitAt n 1 ∧ OHSS17.V22.bitAt (n + 12) 2 = 1 - OHSS17.V22.bitAt n 2
\end{verbatim}

\begin{verbatim}
theorem third_toggle (n : ℕ) : bitAt (n+12) 0=bitAt n 0 ∧
    bitAt (n+12) 1=bitAt n 1 ∧ bitAt (n+12) 2=1-bitAt n 2 := by
  have h : run 2 (n+12)%2 ≠ run 2 n%2 := parity_split 2 n 3 rfl
  change (n+12)%2=n%2 ∧ T (n+12)%2=T n%2 ∧ run 2 (n+12)%2=1-run 2 n%2
  unfold T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{three bit address}\label{three-bit-address}

{\footnotesize \nolinkurl{OHSS17.V22.three_bit_address}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ (n m : ℕ), OHSS17.V22.residueSlot n = OHSS17.V22.residueSlot m ∧ OHSS17.V22.bitAt n 2 = OHSS17.V22.bitAt m 2 ↔ n % 24 = m % 24
\end{verbatim}

\begin{verbatim}
theorem three_bit_address (n m : ℕ) :
    (residueSlot n=residueSlot m ∧ bitAt n 2=bitAt m 2) ↔ n%24=m%24 := by
  have e := third_complete n m
  have a := diagonal_bits n
  have b := diagonal_bits m
  simp only [residueSlot,Fin.ext_iff]
  unfold diagClass bitAt at *
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{triple damping}\label{triple-damping}

{\footnotesize \nolinkurl{OHSS17.V22.triple_damping}\quad\textcolor{Maroon}{/}\quad \nolinkurl{AlgebraicObservables22.lean}}

\begin{verbatim}
∀ (x : OHSS17.Clock.Rim) (s : ℝ), (fun i => OHSS17.Clock.stationary x i + OHSS17.Clock.alternating x i + (OHSS17.Clock.pairPlus s x i + OHSS17.Clock.pairMinus s x i + OHSS17.Clock.pairThird x i)) = x ∧ OHSS17.Clock.D (OHSS17.Clock.pairPlus s x) = OHSS17.Clock.pairPlus s x ∧ OHSS17.Clock.D (OHSS17.Clock.pairMinus s x) = OHSS17.Clock.pairMinus s x ∧ OHSS17.Clock.D (OHSS17.Clock.pairThird x) = fun i => 4 * OHSS17.Clock.pairThird x i
\end{verbatim}

\begin{verbatim}
theorem triple_damping (x : Rim) (s : ℝ) :
    (fun i => stationary x i + alternating x i +
      (pairPlus s x i + pairMinus s x i + pairThird x i))=x ∧
    Clock.D (pairPlus s x)=pairPlus s x ∧ Clock.D (pairMinus s x)=pairMinus s x ∧
    Clock.D (pairThird x)=(fun i => 4*pairThird x i) := by
  refine ⟨?_,plus_energy s x,minus_energy s x,third_energy x⟩
  funext i
  have a := congrFun (paired_reconstruction s x) i
  change pairPlus s x i+pairMinus s x i+pairThird x i=osc x i at a
  rw [a]
  exact congrFun (clock_three_slices x) i
\end{verbatim}

\Needspace{9\baselineskip}\subsection{triple exit}\label{triple-exit}

{\footnotesize \nolinkurl{OHSS17.V22.triple_exit}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Drain22.lean}}

\begin{verbatim}
∀ (n : ℕ), n % 12 = 0 → (OHSS17.Z02.T n % 12 = 0 ↔ n % 24 = 0) ∧ (OHSS17.Z02.T n % 12 = 6 ↔ n % 24 = 12)
\end{verbatim}

\begin{verbatim}
theorem triple_exit (n : ℕ) (h : n%12=0) :
    (T n%12=0 ↔ n%24=0) ∧ (T n%12=6 ↔ n%24=12) := by
  unfold T; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{turn delta}\label{turn-delta}

{\footnotesize \nolinkurl{OHSS17.V22.turn_delta}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ChannelFrame22.lean}}

\begin{verbatim}
∀ (r : OHSS17.Address) (t : ℕ), OHSS17.Clock.turn t (OHSS17.Clock.delta r) = OHSS17.Clock.delta (OHSS17.V22.posAt r t)
\end{verbatim}

\begin{verbatim}
theorem turn_delta (r : Address) (t : ℕ) :
    turn t (delta r)=delta (posAt r t) := by
  funext i
  delta posAt
  simp only [turn,delta,Fin.ext_iff]
  split_ifs <;> first | rfl | omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{twin step}\label{twin-step}

{\footnotesize \nolinkurl{OHSS17.V22.twin_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
∀ (m : ℕ), 0 < m → OHSS17.Z02.T (6 * m + 1) = OHSS17.Z02.T (6 * m - 1) + 3
\end{verbatim}

\begin{verbatim}
theorem twin_step (m : ℕ) (h : 0<m) :
    T (6*m+1)=T (6*m-1)+3 := by
  unfold T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{two plus one}\label{two-plus-one}

{\footnotesize \nolinkurl{OHSS17.V22.two_plus_one}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ShapeAudit22.lean}}

\begin{verbatim}
∀ (u : Fin 4) (j : ℕ), (12 * j + 4 + ↑u) % 3 = 0 ∧ (12 * j + 8 + ↑u) % 3 ≠ 0 ∧ (12 * j + 12 + ↑u) % 3 ≠ 0 ∨ (12 * j + 4 + ↑u) % 3 ≠ 0 ∧ (12 * j + 8 + ↑u) % 3 = 0 ∧ (12 * j + 12 + ↑u) % 3 ≠ 0 ∨ (12 * j + 4 + ↑u) % 3 ≠ 0 ∧ (12 * j + 8 + ↑u) % 3 ≠ 0 ∧ (12 * j + 12 + ↑u) % 3 = 0
\end{verbatim}

\begin{verbatim}
theorem two_plus_one (u : Fin 4) (j : ℕ) :
    ((12*j+4+u.val)%3=0 ∧ (12*j+8+u.val)%3≠0 ∧ (12*j+12+u.val)%3≠0) ∨
    ((12*j+4+u.val)%3≠0 ∧ (12*j+8+u.val)%3=0 ∧ (12*j+12+u.val)%3≠0) ∨
    ((12*j+4+u.val)%3≠0 ∧ (12*j+8+u.val)%3≠0 ∧ (12*j+12+u.val)%3=0) := by omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{two steps}\label{two-steps}

{\footnotesize \nolinkurl{OHSS17.V22.two_steps}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), (OHSS17.V22.diagClass n = 0 → 4 * OHSS17.Z02.T (OHSS17.Z02.T n) = n) ∧ (OHSS17.V22.diagClass n = 1 → 4 * OHSS17.Z02.T (OHSS17.Z02.T n) = 3 * n + 1) ∧ (OHSS17.V22.diagClass n = 2 → 4 * OHSS17.Z02.T (OHSS17.Z02.T n) = 3 * n + 2) ∧ (OHSS17.V22.diagClass n = 3 → 4 * OHSS17.Z02.T (OHSS17.Z02.T n) = 9 * n + 5)
\end{verbatim}

\begin{verbatim}
theorem two_steps (n : ℕ) :
    (diagClass n=0 → 4*T (T n)=n) ∧ (diagClass n=1 → 4*T (T n)=3*n+1) ∧
    (diagClass n=2 → 4*T (T n)=3*n+2) ∧ (diagClass n=3 → 4*T (T n)=9*n+5) := by
  unfold diagClass T; split_ifs <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{typed reference}\label{typed-reference}

{\footnotesize \nolinkurl{OHSS17.V22.typed_reference}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
OHSS17.V22.gridNumber (OHSS17.V22.armSlot 0) { count := 0 } = 4 ∧ OHSS17.V22.rimBasis (OHSS17.V22.occupant (OHSS17.V22.armSlot 0) { count := 0 }).index = 4 ∧ OHSS17.V22.rimBasis (OHSS17.V22.occupant (OHSS17.V22.armSlot 0) { count := 1 }).index = 15 ∧ OHSS17.V22.gridNumber (OHSS17.V22.armSlot 0) { count := 1 } = 16
\end{verbatim}

\begin{verbatim}
theorem typed_reference :
    gridNumber (armSlot 0) ⟨0⟩=4 ∧
    rimBasis (occupant (armSlot 0) ⟨0⟩).index=4 ∧
    rimBasis (occupant (armSlot 0) ⟨1⟩).index=15 ∧
    gridNumber (armSlot 0) ⟨1⟩=16 := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{value locate}\label{value-locate}

{\footnotesize \nolinkurl{OHSS17.V22.value_locate}\quad\textcolor{Maroon}{/}\quad \nolinkurl{GridFrame22.lean}}

\begin{verbatim}
∀ (n : ℕ), 0 < n → Option.map OHSS17.V22.siteNumber (OHSS17.V22.locate n) = Option.some n
\end{verbatim}

\begin{verbatim}
theorem value_locate (n : ℕ) (h : 0<n) :
    (locate n).map siteNumber = some n := by
  unfold locate
  rw [if_neg (by omega)]
  split <;> simp [siteNumber,rimNumber,residueSlot] <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{verified step}\label{verified-step}

{\footnotesize \nolinkurl{OHSS17.V22.verified_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{ExactTransport22.lean}}

\begin{verbatim}
∀ n > 0, (OHSS17.V22.locate n).bind OHSS17.V22.stepSite = OHSS17.V22.locate (OHSS17.Z02.T n)
\end{verbatim}

\begin{verbatim}
theorem verified_step (n : ℕ) (h : n>0) :
    (locate n).bind stepSite=locate (T n) := by
  have a := value_locate n h
  cases b : locate n with
  | none => rw [b] at a; contradiction
  | some s =>
    rw [b] at a
    have e : siteNumber s=n := Option.some.inj a
    change locate (T (siteNumber s))=_
    rw [e]
\end{verbatim}

\Needspace{9\baselineskip}\subsection{window classes}\label{window-classes}

{\footnotesize \nolinkurl{OHSS17.V22.window_classes}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (i : Fin 3), ↑(OHSS17.Clock.advance (OHSS17.V22.armPos i) 5) % 4 = 1 ∧ ↑(OHSS17.Clock.advance (OHSS17.V22.armPos i) 7) % 4 = 3 ∧ ↑(OHSS17.Clock.advance (OHSS17.V22.armPos i) 6) % 4 = 2
\end{verbatim}

\begin{verbatim}
theorem window_classes : ∀ i : Fin 3,
    (Clock.advance (armPos i) 5).val%4=1 ∧
    (Clock.advance (armPos i) 7).val%4=3 ∧
    (Clock.advance (armPos i) 6).val%4=2 := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{window pair}\label{window-pair}

{\footnotesize \nolinkurl{OHSS17.V22.window_pair}\quad\textcolor{Maroon}{/}\quad \nolinkurl{Parity22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n = 1 → n ≥ 4 → OHSS17.Z02.T (OHSS17.Z02.T n) < n ∧ OHSS17.Z02.T (OHSS17.Z02.T (n + 2)) > n + 2 ∧ OHSS17.Z02.T (OHSS17.Z02.T (n + 2)) = OHSS17.Z02.T (OHSS17.Z02.T n) + OHSS17.Z02.T n + 5
\end{verbatim}

\begin{verbatim}
theorem window_pair (n : ℕ) (hn : diagClass n=1) (h : n≥4) :
    T (T n)<n ∧ T (T (n+2))>n+2 ∧ T (T (n+2))=T (T n)+T n+5 := by
  have a := two_steps n
  have b := two_steps (n+2)
  unfold diagClass at *
  have e : 2*T n=3*n+1 := by unfold T; split <;> omega
  omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{window six step}\label{window-six-step}

{\footnotesize \nolinkurl{OHSS17.V22.window_six_step}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (n : ℕ), OHSS17.V22.diagClass n = 2 → n % 2 = 0 ∧ OHSS17.Z02.T n % 2 = 1
\end{verbatim}

\begin{verbatim}
theorem window_six_step (n : ℕ) (h : diagClass n=2) :
    n%2=0 ∧ T n%2=1 := by
  unfold diagClass at h; unfold T; split <;> omega
\end{verbatim}

\Needspace{9\baselineskip}\subsection{writer spectrum poly}\label{writer-spectrum-poly}

{\footnotesize \nolinkurl{OHSS17.V22.writer_spectrum_poly}\quad\textcolor{Maroon}{/}\quad \nolinkurl{WriterBridge22.lean}}

\begin{verbatim}
∀ (x : ℤ), (x - 1) * (x * x - 1) - 1 = x * (x ^ 2 - x - 1)
\end{verbatim}

\begin{verbatim}
theorem writer_spectrum_poly (x : ℤ) :
    (x-1)*(x*x-1)-1=x*(x^2-x-1) := by ring
\end{verbatim}

\Needspace{9\baselineskip}\subsection{zero origin and wrap}\label{zero-origin-and-wrap}

{\footnotesize \nolinkurl{OHSS17.V22.zero_origin_and_wrap}\quad\textcolor{Maroon}{/}\quad \nolinkurl{BoundaryChecks22.lean}}

\begin{verbatim}
OHSS17.V22.locate 1 = Option.some (OHSS17.V22.Site.arm 0) ∧ OHSS17.V22.locate 2 = Option.some (OHSS17.V22.Site.arm 1) ∧ OHSS17.V22.locate 3 = Option.some (OHSS17.V22.Site.arm 2) ∧ OHSS17.V22.locate 4 = Option.some (OHSS17.V22.Site.rim 0 0) ∧ OHSS17.V22.locate 15 = Option.some (OHSS17.V22.Site.rim 11 0) ∧ OHSS17.V22.locate 16 = Option.some (OHSS17.V22.Site.rim 0 1) ∧ OHSS17.V22.locate 28 = Option.some (OHSS17.V22.Site.rim 0 2)
\end{verbatim}

\begin{verbatim}
theorem zero_origin_and_wrap : locate 1=some (.arm 0) ∧ locate 2=some (.arm 1) ∧
    locate 3=some (.arm 2) ∧ locate 4=some (.rim 0 0) ∧ locate 15=some (.rim 11 0) ∧
    locate 16=some (.rim 0 1) ∧ locate 28=some (.rim 0 2) := by decide
\end{verbatim}

\Needspace{9\baselineskip}\subsection{zero phase windows}\label{zero-phase-windows}

{\footnotesize \nolinkurl{OHSS17.V22.zero_phase_windows}\quad\textcolor{Maroon}{/}\quad \nolinkurl{DiagonalRead22.lean}}

\begin{verbatim}
∀ (x : OHSS17.Address → ℤ),   let read := OHSS17.Z08.read6 x;   (read 0).2.2 = (x 5 - x 7, x 6) ∧ (read 4).2.2 = (x 9 - x 11, x 10) ∧ (read 8).2.2 = (x 1 - x 3, x 2)
\end{verbatim}

\begin{verbatim}
theorem zero_phase_windows (x : Address → ℤ) :
    let read := Z08.read6 x
    ((read 0).2.2=(x 5-x 7,x 6)) ∧
    ((read 4).2.2=(x 9-x 11,x 10)) ∧
    ((read 8).2.2=(x 1-x 3,x 2)) := by exact ⟨rfl,rfl,rfl⟩
\end{verbatim}

\par\Needspace{12\baselineskip}\section{Character tables and arithmetic functions}\label{supplementary-classical-function-proofs}

\begin{verbatim}
import OHSS17_V22_Complete
import Mathlib.NumberTheory.ArithmeticFunction
set_option autoImplicit false
set_option maxHeartbeats 8000000
namespace OHSS17.Paper

/-- Integer-valued character tables on the twelve residue classes.
The row labels are 0, 3, 4, 12, encoded by Fin 4 in this order. -/
def chi (k : Fin 4) (r : Fin 12) : ℤ :=
  if r.val=1 then 1 else
  if r.val=5 then (if k.val=1 ∨ k.val=3 then -1 else 1) else
  if r.val=7 then (if k.val=2 ∨ k.val=3 then -1 else 1) else
  if r.val=11 then (if k.val=1 ∨ k.val=2 then -1 else 1) else 0
def residueMul (r s : Fin 12) : Fin 12 :=
  ⟨r.val*s.val%12, Nat.mod_lt _ (by decide)⟩
theorem character_multiplicative : ∀ k r s,
    chi k (residueMul r s)=chi k r*chi k s := by
  unfold chi residueMul; decide +kernel
theorem character_support : ∀ k r,
    chi k r≠0 ↔ Nat.Coprime r.val 12 := by
  unfold chi; decide +kernel
theorem character_identity : ∀ k, chi k 1=1 := by
  unfold chi; decide +kernel
theorem character_orthogonality : ∀ k l : Fin 4,
    (∑ r : Fin 12, chi k r * chi l r) = if k=l then 4 else 0 := by
  unfold chi; decide +kernel
theorem character_grid_support : ∀ (k : Fin 4) (p : Fin 12),
    chi k
      ⟨(4+p.val)%12, Nat.mod_lt _ (by decide)⟩ ≠ 0 ↔
    (p.val=1 ∨ p.val=3 ∨ p.val=7 ∨ p.val=9) := by
  unfold chi; decide +kernel

/-- The classical arithmetic function itself, not a same-named proxy. -/
theorem moebius_clock_orders :
    ArithmeticFunction.moebius 1=1 ∧ ArithmeticFunction.moebius 2 = -1 ∧
    ArithmeticFunction.moebius 3 = -1 ∧ ArithmeticFunction.moebius 6=1 ∧
    ArithmeticFunction.moebius 4=0 ∧ ArithmeticFunction.moebius 12=0 := by
  have h2 := ArithmeticFunction.moebius_apply_prime (by decide : Nat.Prime 2)
  have h3 := ArithmeticFunction.moebius_apply_prime (by decide : Nat.Prime 3)
  have h6 : ArithmeticFunction.moebius 6=1 := by
    rw [show 6=2*3 by rfl, ArithmeticFunction.IsMultiplicative.map_mul_of_coprime
      ArithmeticFunction.isMultiplicative_moebius (by decide : Nat.Coprime 2 3),h2,h3]
    norm_num
  have h4 : ArithmeticFunction.moebius 4=0 :=
    ArithmeticFunction.moebius_eq_zero_of_not_squarefree
      (by intro h; have hu := h 2 (by decide : 2*2 ∣ (4:ℕ)); norm_num at hu)
  have h12 : ArithmeticFunction.moebius 12=0 :=
    ArithmeticFunction.moebius_eq_zero_of_not_squarefree
      (by intro h; have hu := h 2 (by decide : 2*2 ∣ (12:ℕ)); norm_num at hu)
  exact ⟨ArithmeticFunction.moebius_apply_one,h2,h3,h6,h4,h12⟩

end OHSS17.Paper
#print axioms OHSS17.Paper.character_multiplicative
#print axioms OHSS17.Paper.character_orthogonality
#print axioms OHSS17.Paper.moebius_clock_orders

#print axioms OHSS17.Paper.character_support
#print axioms OHSS17.Paper.character_identity
#print axioms OHSS17.Paper.character_grid_support
\end{verbatim}

\par\Needspace{12\baselineskip}\section{Address partitions}\label{supplementary-partition-proof}

\begin{verbatim}
import OHSS17.Partial
set_option autoImplicit false
namespace OHSS17.Paper
def contiguous (m : Fin 4) (r : Fin 12) := r.val/3=m.val
def diagonal (d : Fin 4) (r : Fin 12) := r.val%4=d.val
def fibre (u : Fin 3) (r : Fin 12) := r.val%3=u.val
theorem incidences :
    (∀ m : Fin 4, ∀ u : Fin 3, ∃ r : Fin 12, contiguous m r ∧ fibre u r) ∧
    (∀ d : Fin 4, ∀ u : Fin 3, ∃ r : Fin 12, diagonal d r ∧ fibre u r) ∧
    (∀ m d : Fin 4, (∃ r : Fin 12, contiguous m r ∧ diagonal d r) ↔ (m.val+d.val)%4≠3) := by
  unfold contiguous diagonal fibre
  decide +kernel
theorem numerical_square : ∀ r : Fin 12,
    (4+r.val)%3=0 ↔ fibre 2 r := by
  unfold fibre; decide +kernel
end OHSS17.Paper

#print axioms OHSS17.Paper.incidences
#print axioms OHSS17.Paper.numerical_square
\end{verbatim}

\par\Needspace{12\baselineskip}\section{Additional Lean bridges in V2.3}
The files in this section belong to the release root. The two source listings below are independent files. Their proofs include the two counterexamples, the word enumeration, the legal adjacency determinant, the energy identity and the raw column formula. The comparisons across the Millennium tracks concern the limits of finite tests. No equivalence of their open problems follows.
\begin{verbatim}
import OHSS17_V22_Complete
import Mathlib.LinearAlgebra.Matrix.Determinant.Basic
namespace OHSS17.Paper
open V22 Writers
def valid : Bool → List Bool → Prop
| _, [] => True
| b, c::w => (b=true ∨ c=true) ∧ valid c w
def words : ℕ → Bool → Finset (List Bool)
| 0,_ => {[]}
| k+1,b => (words k true).image (List.cons true) ∪
    if b then (words k false).image (List.cons false) else ∅
theorem language (k : ℕ) (b : Bool) (w : List Bool) :
    w ∈ words k b ↔ w.length=k ∧ valid b w := by
  induction k generalizing b w with
  | zero => cases w <;> simp [words,valid]
  | succ k ih =>
    cases w with
    | nil => cases b <;> simp [words]
    | cons c w => cases b <;> cases c <;> simp [words,valid,ih]
theorem counted (k : ℕ) (b : Bool) :
    (words k b).card = admissibleCount k b := by
  induction k generalizing b with
  | zero => simp [words,admissibleCount]
  | succ k ih =>
    have h (c : Bool) : Function.Injective (List.cons c : List Bool → List Bool) :=
      fun _ _ e => (List.cons.inj e).2
    cases b
    · simp [words,admissibleCount,Finset.card_image_of_injective _ (h true),ih]
    · have d : Disjoint ((words k true).image (List.cons true))
          ((words k false).image (List.cons false)) := by
        simp [Finset.disjoint_left]
      simp only [words,if_true,Finset.card_union_of_disjoint d,
        Finset.card_image_of_injective _ (h true),Finset.card_image_of_injective _ (h false),
        ih,admissibleCount]
theorem fib_words (k : ℕ) : (words k true).card = Nat.fib (k+2) :=
  (counted k true).trans (count_fibonacci k).1
def adjacency : Matrix (Fin 3) (Fin 3) ℤ := Matrix.of fun i j =>
  if overlapEdge (diagCode (atIndex i)) (diagCode (atIndex j)) then 1 else 0
theorem edges (s : Record) (i j : Fin 3) :
    adjacency i j = 1 ↔ legal (write s (atIndex i)) (atIndex j) := by
  rw [actual_edge]
  simp [adjacency]
theorem determinant (x : ℤ) :
    (x • (1 : Matrix (Fin 3) (Fin 3) ℤ) - adjacency).det = x*(x*x-x-1) := by
  have a : adjacency = !![1,1,0;0,0,1;1,1,0] := by decide
  rw [a,Matrix.det_fin_three]
  simp only [Matrix.sub_apply,Matrix.smul_apply,Matrix.one_apply,smul_eq_mul]
  change (x*1-1)*(x*1-0)*(x*1-0) - (x*1-1)*(x*0-1)*(x*0-1) - (x*0-1)*(x*0-0)*(x*1-0) + (x*0-1)*(x*0-1)*(x*0-1) + (x*0-0)*(x*0-0)*(x*0-1) - (x*0-0)*(x*1-0)*(x*0-1) = _
  ring
end OHSS17.Paper
#print axioms OHSS17.Paper.determinant
#print axioms OHSS17.Paper.fib_words
namespace OHSS17.Paper
open V22 TrackB.R06 Clay7.NavierStokes
set_option maxHeartbeats 10000000
theorem energy_rotation (u : Address → ℤ) (t : ℕ) :
    dirichlet12 (fun p => u (algAt p t)) = dirichlet12 u := by
  have h : (fun p => algAt p t) = (fun p => algAt p (t%12)) := by
    funext p
    simp [algAt]
  have a : (fun p => u (algAt p t)) = (fun p => u (algAt p (t%12))) :=
    funext fun p => congrArg u (congrFun h p)
  rw [a]
  generalize he : t%12 = r
  have hr : r < 12 := by omega
  interval_cases r
  · change (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 + (u 2 - u 1)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
  · change (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2 + (u 1 - u 0)^2 = (u 1 - u 0)^2 + (u 2 - u 1)^2 + (u 3 - u 2)^2 + (u 4 - u 3)^2 + (u 5 - u 4)^2 + (u 6 - u 5)^2 + (u 7 - u 6)^2 + (u 8 - u 7)^2 + (u 9 - u 8)^2 + (u 10 - u 9)^2 + (u 11 - u 10)^2 + (u 0 - u 11)^2
    ac_rfl
theorem raw_grid (p i : Address) (j : ℕ) :
    let n := rimNumber p j
    let r : Address := ⟨n%12,by omega⟩
    (if n%24<12 then M0 i r else M1 i r) =
      (if i.val = Z02.T n % 12 then 1 else 0) := by
  dsimp only

  simp only [M0,M1,stepMod12,Z02.T]
  split_ifs <;> first | rfl | omega
end OHSS17.Paper
#print axioms OHSS17.Paper.energy_rotation
#print axioms OHSS17.Paper.raw_grid
\end{verbatim}
\Needspace{9\baselineskip}\subsection{Counterchecks}
\nolinkurl{Paper23/Counterchecks.lean} uses the namespace \nolinkurl{OHSS17.PaperAudit}.
\begin{verbatim}
import OHSS17_V22_Complete
set_option autoImplicit false
set_option maxHeartbeats 12000000
namespace OHSS17.PaperAudit
open OHSS17.Clock OHSS17.Z02

theorem zero_parameter_equal (x : Rim) : pairPlus 0 x = pairMinus 0 x := by
  funext i
  simp [pairPlus,pairMinus,sigma]

theorem zero_parameter_not_projector :
    pairPlus 0 (pairPlus 0 (delta 0)) 0 = (1:ℝ)/12 ∧
    pairPlus 0 (delta 0) 0 = (1:ℝ)/6 := by
  norm_num [pairPlus,common,osc,thirdAverage,sigma,turn,delta,Fin.ext_iff]

theorem small_cycle (k n : ℕ) (h : n=1 ∨ n=2 ∨ n=4) :
    run k n=1 ∨ run k n=2 ∨ run k n=4 := by
  induction k generalizing n with
  | zero => exact h
  | succ k ih =>
    apply ih
    rcases h with rfl | rfl | rfl <;> decide

theorem rim_seed_never_gate (k : ℕ) : run k 4 % 8 ≠ 5 := by
  rcases small_cycle k 4 (by simp) with h | h | h <;> rw [h] <;> decide

theorem universal_gate_false : ¬ ∀ n : ℕ, 4 ≤ n → ∃ k, run k n % 8=5 := by
  intro h
  obtain ⟨k,hk⟩ := h 4 (by decide)
  exact rim_seed_never_gate k hk

theorem twenty_eight_reaches_terminal : run 13 28 = 1 := by decide

end OHSS17.PaperAudit
#print axioms OHSS17.PaperAudit.zero_parameter_equal
#print axioms OHSS17.PaperAudit.zero_parameter_not_projector
#print axioms OHSS17.PaperAudit.rim_seed_never_gate
#print axioms OHSS17.PaperAudit.universal_gate_false
#print axioms OHSS17.PaperAudit.twenty_eight_reaches_terminal
\end{verbatim}
\par\Needspace{12\baselineskip}\section{Selected inherited theorem
signatures}\label{selected-inherited-theorem-signatures}

\Needspace{9\baselineskip}\subsection{left h square not
identity}\label{left-h-square-not-identity}

\nolinkurl{OHSS17.Arms.left_h_square_not_identity} in
\nolinkurl{OHSS17/Arms.lean}.

\begin{verbatim}
OHSS17.Arms.left OHSS17.Arms.h (OHSS17.Arms.left OHSS17.Arms.h OHSS17.Arms.axis) ≠ OHSS17.Arms.axis
\end{verbatim}

\Needspace{9\baselineskip}\subsection{nonassociative witness}\label{nonassociative-witness}

\nolinkurl{OHSS17.Arms.nonassociative_witness} in
\nolinkurl{OHSS17/Arms.lean}.

\begin{verbatim}
OHSS17.Arms.mul (OHSS17.Arms.mul OHSS17.Arms.h OHSS17.Arms.h) OHSS17.Arms.axis ≠ OHSS17.Arms.mul OHSS17.Arms.h (OHSS17.Arms.mul OHSS17.Arms.h OHSS17.Arms.axis)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{pure square}\label{pure-square}

\nolinkurl{OHSS17.Arms.pure_square} in \nolinkurl{OHSS17/Arms.lean}.

\begin{verbatim}
∀ {K : Type} [inst : CommRing K] (b a₁ a₂ a₃ : K), OHSS17.Arms.mul { scalar := 0, anchor := b, a := a₁, b := a₂, c := a₃ } { scalar := 0, anchor := b, a := a₁, b := a₂, c := a₃ } = OHSS17.Arms.scale (b * b - a₁ * a₁ - a₂ * a₂ - a₃ * a₃) OHSS17.Arms.one
\end{verbatim}

\Needspace{9\baselineskip}\subsection{NS 01 clock laplacian dirichlet
energy}\label{ns-01-clock-laplacian-dirichlet-energy}

\nolinkurl{OHSS17.Clay7.NavierStokes.NS_01_clock_laplacian_dirichlet_energy}
in \nolinkurl{OHSS17/Clay7_Extensions.lean}.

\begin{verbatim}
∀ (u : Fin 12 → ℤ), (OHSS17.V2.Algebra.sum12 fun i => u i * OHSS17.Clay7.NavierStokes.L12 u i) = OHSS17.Clay7.NavierStokes.dirichlet12 u ∧ 0 ≤ OHSS17.Clay7.NavierStokes.dirichlet12 u ∧ (OHSS17.Clay7.NavierStokes.dirichlet12 u = 0 ↔ ∀ (i : Fin 12), u i = u 0)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{h square}\label{h-square}

\nolinkurl{OHSS17.Closure.h_square} in \nolinkurl{OHSS17/Closure.lean}.

\begin{verbatim}
∀ {K : Type} [inst : CommRing K], OHSS17.Closure.mul OHSS17.Closure.h OHSS17.Closure.h = OHSS17.Closure.one
\end{verbatim}

\Needspace{9\baselineskip}\subsection{Dtau cayley unitary}\label{dtau-cayley-unitary}

\nolinkurl{OHSS17.EventClosure.Dtau_cayley_unitary} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (k m δ : ℝ) (z w : OHSS17.EventClosure.Z), OHSS17.EventClosure.addZ w (OHSS17.EventClosure.sm δ (OHSS17.EventClosure.J (OHSS17.EventClosure.Dtau k m w))) = OHSS17.EventClosure.addZ z (OHSS17.EventClosure.sm (-δ) (OHSS17.EventClosure.J (OHSS17.EventClosure.Dtau k m z))) → OHSS17.EventClosure.energy w = OHSS17.EventClosure.energy z
\end{verbatim}

\Needspace{9\baselineskip}\subsection{Dtau complex linear}\label{dtau-complex-linear}

\nolinkurl{OHSS17.EventClosure.Dtau_complex_linear} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (k m : ℝ) (z : OHSS17.EventClosure.Z), OHSS17.EventClosure.Dtau k m (OHSS17.EventClosure.J z) = OHSS17.EventClosure.J (OHSS17.EventClosure.Dtau k m z)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{Dtau norm conserved}\label{dtau-norm-conserved}

\nolinkurl{OHSS17.EventClosure.Dtau_norm_conserved} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (k m : ℝ) (z : OHSS17.EventClosure.Z), 2 * OHSS17.EventClosure.pairing z (OHSS17.EventClosure.fieldTau k m z) = 0
\end{verbatim}

\Needspace{9\baselineskip}\subsection{Dtau sectorSquare}\label{dtau-sectorsquare}

\nolinkurl{OHSS17.EventClosure.Dtau_sectorSquare} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (k m : ℝ) (z : OHSS17.EventClosure.Z), OHSS17.EventClosure.Dtau k m (OHSS17.EventClosure.Dtau k m z) = OHSS17.EventClosure.addZ (OHSS17.EventClosure.sm (3 * k ^ 2 + m ^ 2) (OHSS17.EventClosure.PT z)) (OHSS17.EventClosure.sm (m ^ 2) (OHSS17.EventClosure.P0 z))
\end{verbatim}

\Needspace{9\baselineskip}\subsection{cayley action}\label{cayley-action}

\nolinkurl{OHSS17.EventClosure.cayley_action} in
\nolinkurl{ClockCayley.lean}.

\begin{verbatim}
∀ (v : OHSS17.EventClosure.Z), OHSS17.EventClosure.lhsG (OHSS17.EventClosure.U v) = OHSS17.EventClosure.diffV v (OHSS17.EventClosure.generator v)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{cayley inverse}\label{cayley-inverse}

\nolinkurl{OHSS17.EventClosure.cayley_inverse} in
\nolinkurl{ClockCayley.lean}.

\begin{verbatim}
∀ (v : OHSS17.EventClosure.Z), OHSS17.EventClosure.halfSum (OHSS17.EventClosure.lhsG v) = v ∧ OHSS17.EventClosure.lhsG (OHSS17.EventClosure.halfSum v) = v
\end{verbatim}

\Needspace{9\baselineskip}\subsection{cayley skew}\label{cayley-skew}

\nolinkurl{OHSS17.EventClosure.cayley_skew} in
\nolinkurl{ClockCayley.lean}.

\begin{verbatim}
∀ (v w : OHSS17.EventClosure.Z), OHSS17.EventClosure.inner (OHSS17.EventClosure.generator v).q w.q + OHSS17.EventClosure.inner (OHSS17.EventClosure.generator v).p w.p = -(OHSS17.EventClosure.inner v.q (OHSS17.EventClosure.generator w).q + OHSS17.EventClosure.inner v.p (OHSS17.EventClosure.generator w).p)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{cayley tick iff}\label{cayley-tick-iff}

\nolinkurl{OHSS17.EventClosure.cayley_tick_iff} in
\nolinkurl{ClockCayley.lean}.

\begin{verbatim}
∀ (v w : OHSS17.EventClosure.Z), OHSS17.EventClosure.lhsG w = OHSS17.EventClosure.diffV v (OHSS17.EventClosure.generator v) ↔ w = OHSS17.EventClosure.U v
\end{verbatim}

\Needspace{9\baselineskip}\subsection{damping chart formula}\label{damping-chart-formula}

\nolinkurl{OHSS17.EventClosure.damping_chart_formula} in
\nolinkurl{PeriodDamping.lean}.

\begin{verbatim}
∀ (x : OHSS17.Clock.Rim), OHSS17.EventClosure.chart (OHSS17.Clock.D x) = OHSS17.EventClosure.Damp6 (OHSS17.EventClosure.chart x)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{damping sector split}\label{damping-sector-split}

\nolinkurl{OHSS17.EventClosure.damping_sector_split} in
\nolinkurl{PeriodDamping.lean}.

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), OHSS17.EventClosure.Damp6 z = OHSS17.EventClosure.addZ (OHSS17.EventClosure.PT z) (OHSS17.EventClosure.sm 4 (OHSS17.EventClosure.P0 z))
\end{verbatim}

\Needspace{9\baselineskip}\subsection{klein4 closure action}\label{klein4-closure-action}

\nolinkurl{OHSS17.EventClosure.klein4_closure_action} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z),   ((OHSS17.EventClosure.prod (OHSS17.EventClosure.U z)).scalar = -(OHSS17.EventClosure.prod z).scalar ∧ (OHSS17.EventClosure.prod (OHSS17.EventClosure.U z)).anchor = (OHSS17.EventClosure.prod z).anchor) ∧     ((OHSS17.EventClosure.prod (OHSS17.EventClosure.Tau5 z)).scalar = (OHSS17.EventClosure.prod z).scalar ∧ (OHSS17.EventClosure.prod (OHSS17.EventClosure.Tau5 z)).anchor = -(OHSS17.EventClosure.prod z).anchor) ∧       ((OHSS17.EventClosure.prod (OHSS17.EventClosure.Q z)).scalar = -(OHSS17.EventClosure.prod z).scalar ∧ (OHSS17.EventClosure.prod (OHSS17.EventClosure.Q z)).anchor = -(OHSS17.EventClosure.prod z).anchor) ∧ OHSS17.EventClosure.energy (OHSS17.EventClosure.Tau5 z) = OHSS17.EventClosure.energy z ∧ OHSS17.EventClosure.mR (OHSS17.EventClosure.Tau5 z) = OHSS17.EventClosure.mR z
\end{verbatim}

\Needspace{9\baselineskip}\subsection{minkowski}\label{minkowski}

\nolinkurl{OHSS17.EventClosure.minkowski} in
\nolinkurl{Coordinates.lean}.

\begin{verbatim}
∀ (t : ℝ) (x : OHSS17.EventClosure.V),   let r := { scalar := 0, anchor := t, a := x.a, b := x.b, c := x.c };   OHSS17.Arms.mul r r = { scalar := t ^ 2 - OHSS17.EventClosure.sq x, anchor := 0, a := 0, b := 0, c := 0 }
\end{verbatim}

\Needspace{9\baselineskip}\subsection{realMoment}\label{realmoment}

\nolinkurl{OHSS17.EventClosure.realMoment} in \nolinkurl{ClockLaw.lean}.

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), OHSS17.EventClosure.meanH z = -2 * (OHSS17.EventClosure.prod z).anchor ∧ (OHSS17.EventClosure.prod z).scalar = -OHSS17.EventClosure.inner z.q z.p ∧ (OHSS17.EventClosure.prod z).a = 0 ∧ (OHSS17.EventClosure.prod z).b = 0 ∧ (OHSS17.EventClosure.prod z).c = 0
\end{verbatim}

\Needspace{9\baselineskip}\subsection{tau5 algebra}\label{tau5-algebra}

\nolinkurl{OHSS17.EventClosure.tau5_algebra} in
\nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (z : OHSS17.EventClosure.Z), OHSS17.EventClosure.Tau5 (OHSS17.EventClosure.Tau5 z) = z ∧ OHSS17.EventClosure.Tau5 (OHSS17.EventClosure.J z) = OHSS17.EventClosure.J (OHSS17.EventClosure.Tau5 z) ∧ OHSS17.EventClosure.Tau5 (OHSS17.EventClosure.H z) = OHSS17.EventClosure.sm (-1) (OHSS17.EventClosure.H (OHSS17.EventClosure.Tau5 z))
\end{verbatim}

\Needspace{9\baselineskip}\subsection{tau5 chart}\label{tau5-chart}

\nolinkurl{OHSS17.EventClosure.tau5_chart} in \nolinkurl{Tau5Mass.lean}.

\begin{verbatim}
∀ (x : OHSS17.Clock.Rim), OHSS17.EventClosure.chart (OHSS17.EventClosure.galois5 x) = OHSS17.EventClosure.Tau5 (OHSS17.EventClosure.chart x)
\end{verbatim}

\Needspace{9\baselineskip}\subsection{bridge}\label{bridge}

\nolinkurl{OHSS17.MomentBridge.bridge} in
\nolinkurl{OHSS17_MomentBridge.lean}.

\begin{verbatim}
∀ (a b c d e f : ℤ),   let x := { re := a, im := d };   let y := { re := b, im := e };   let z := { re := c, im := f };   let u := OHSS17.MomentBridge.moment OHSS17.V2.RelativityQuantumArrow.K1C x y z;   let v := OHSS17.MomentBridge.moment OHSS17.V2.RelativityQuantumArrow.K2C x y z;   let w := OHSS17.MomentBridge.moment OHSS17.V2.RelativityQuantumArrow.K3C x y z;   let H := OHSS17.MomentBridge.moment OHSS17.V2.RelativityQuantumArrow.HU_YV x y z;   let arm := OHSS17.Arms.mul { scalar := 0, anchor := 0, a := a, b := b, c := c } { scalar := 0, anchor := 0, a := d, b := e, c := f };   u = { re := -2 * (b * f - c * e), im := 0 } ∧ v = { re := -2 * (c * d - a * f), im := 0 } ∧ w = { re := -2 * (a * e - b * d), im := 0 } ∧ H = { re := -2 * arm.anchor, im := 0 } ∧ H.re = u.re + v.re + w.re ∧ (a ^ 2 + b ^ 2 + c ^ 2 + d ^ 2 + e ^ 2 + f ^ 2) ^ 2 - (u.re ^ 2 + v.re ^ 2 + w.re ^ 2) = (a ^ 2 + b ^ 2 + c ^ 2 - (d ^ 2 + e ^ 2 + f ^ 2)) ^ 2 + (2 * arm.scalar) ^ 2
\end{verbatim}

\Needspace{9\baselineskip}\subsection{not general}\label{not-general}

\nolinkurl{OHSS17.PrimesRiemann.not_general} in
\nolinkurl{OHSS17/Problems/PrimesRiemann.lean}.

\begin{verbatim}
∀ (A : OHSS17.Address → OHSS17.Address → ℤ) (f : ℕ → ℤ), (∃ n, f (n + 12) ≠ f n) → f ≠ fun n => OHSS17.PrimesRiemann.trTurn n A
\end{verbatim}

\Needspace{9\baselineskip}\subsection{period}\label{period}

\nolinkurl{OHSS17.PrimesRiemann.period} in
\nolinkurl{OHSS17/Problems/PrimesRiemann.lean}.

\begin{verbatim}
∀ (A : OHSS17.Address → OHSS17.Address → ℤ) (n : ℕ), OHSS17.PrimesRiemann.trTurn (n + 12) A = OHSS17.PrimesRiemann.trTurn n A
\end{verbatim}

\Needspace{9\baselineskip}\subsection{R06 06a half turn
intertwining}\label{r06-06a-half-turn-intertwining}

\nolinkurl{OHSS17.TrackB.R06.R06_06a_half_turn_intertwining} in
\nolinkurl{OHSS17/TrackB06_UnifiedPhi.lean}.

\begin{verbatim}
∀ (i j : Fin 12), OHSS17.TrackB.R06.M1 i j = OHSS17.V2.Algebra.mul12 OHSS17.TrackB.R06.U6 OHSS17.TrackB.R06.M0 i j
\end{verbatim}

\Needspace{9\baselineskip}\subsection{R06 06b mobius sector
split}\label{r06-06b-mobius-sector-split}

\nolinkurl{OHSS17.TrackB.R06.R06_06b_mobius_sector_split} in
\nolinkurl{OHSS17/TrackB06_UnifiedPhi.lean}.

\begin{verbatim}
(∀ (i j : Fin 12), OHSS17.TrackB.R06.twoMavg i j = OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.add12 OHSS17.V2.Algebra.I12 OHSS17.TrackB.R06.U6) OHSS17.TrackB.R06.M0 i j) ∧   (∀ (i j : Fin 12), OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.sub12 OHSS17.V2.Algebra.I12 OHSS17.TrackB.R06.U6) OHSS17.TrackB.R06.twoMavg i j = 0) ∧ (∀ (i j : Fin 12), OHSS17.TrackB.R06.twoDeltaM i j = OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.sub12 OHSS17.V2.Algebra.I12 OHSS17.TrackB.R06.U6) OHSS17.TrackB.R06.M0 i j) ∧ ∀ (i j : Fin 12), OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.add12 OHSS17.V2.Algebra.I12 OHSS17.TrackB.R06.U6) OHSS17.TrackB.R06.twoDeltaM i j = 0
\end{verbatim}

\Needspace{9\baselineskip}\subsection{R06 06c annihilating polynomials and
traces}\label{r06-06c-annihilating-polynomials-and-traces}

\nolinkurl{OHSS17.TrackB.R06.R06_06c_annihilating_polynomials_and_traces}
in \nolinkurl{OHSS17/TrackB06_UnifiedPhi.lean}.

\begin{verbatim}
(∀ (i j : Fin 12), OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 2) (OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.sub12 OHSS17.TrackB.R06.twoMavg (OHSS17.V2.Algebra.scale12 2 OHSS17.V2.Algebra.I12)) (OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.sub12 OHSS17.TrackB.R06.twoMavg OHSS17.V2.Algebra.I12) (OHSS17.V2.Algebra.add12 OHSS17.TrackB.R06.twoMavg OHSS17.V2.Algebra.I12))) i j = 0) ∧   (∀ (i j : Fin 12), OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 2) (OHSS17.V2.Algebra.mul12 (OHSS17.V2.Algebra.sub12 OHSS17.TrackB.R06.twoDeltaM OHSS17.V2.Algebra.I12) (OHSS17.V2.Algebra.add12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 3) (OHSS17.V2.Algebra.add12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 2) (OHSS17.V2.Algebra.scale12 2 OHSS17.V2.Algebra.I12)))) i j = 0) ∧     (OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 1) = 2 ∧         OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 2) = 6 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 3) = 8 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 4) = 18 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 5) = 32 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoMavg 6) = 66) ∧       OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 1) = 0 ∧         OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 2) = 2 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 3) = -6 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 4) = 10 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 5) = -10 ∧ OHSS17.TrackB.R06.tr12 (OHSS17.V2.Algebra.pow12 OHSS17.TrackB.R06.twoDeltaM 6) = 26
\end{verbatim}

\end{document}